\documentclass[11pt,twoside]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[inline]{enumitem}
\usepackage{booktabs}
\usepackage{array}

\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,capitalise]{cleveref}

\calclayout

\title[Lie algebras in the Verlinde category]
{Lie algebras in the Verlinde category}

\author{I. Angiono}
\author{A. Czenky}
\author{P. Etingof}
\author{V. Ostrik}
\author{J. Plavnik}
\author{G. Sanmarco}


\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathcal C}
\newcommand{\one}{\mathbf 1}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\nplus}{\mathfrak n^+}
\newcommand{\nminus}{\mathfrak n^-}
\newcommand{\s}{\mathfrak s}
\newcommand{\aLie}{\mathfrak a}
\newcommand{\bLie}{\mathfrak b}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\CE}{\mathrm{CE}}
\newcommand{\Verp}{\operatorname{Ver}_p}
\newcommand{\Verplus}{\operatorname{Ver}_p^+}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Prim}{\operatorname{Prim}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ver}{\operatorname{Ver}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathsf L}
\newcommand{\bplus}{\mathfrak b^+}
\newcommand{\cV}{\mathcal V}
\newcommand{\tori}{\mathfrak t}
\newcommand{\ncl}{\mathfrak n}
\newcommand{\Tor}{\operatorname{Tor}}

\begin{document}

\begin{abstract}
We study finite-dimensional Lie algebras in the Verlinde category
$\Verp$ in characteristic $p\ge5$. Every linearly reductive Lie algebra
lies in $\Verplus$ and has nondegenerate Killing form. We classify the
simple factors for $p=5,7,11,13$. For arbitrary $p\ge7$ we give a
classification when the lower and upper halves of the alcove define
a Lie grading. All simple factors in this case are principal, those
meeting the upper half are orthogonal, and their lengths are at most
$\max\{2,\lfloor(p-3)/4\rfloor\}$.
These results use an equivariant lift of the bracket to characteristic
zero. For restricted representations, the classification acquires a
classical torus factor. We deduce a splitting theorem for infinitesimal
group schemes and a classification of finitely generated semisimple
symmetric tensor categories of moderate growth in the four characteristics
above. We also classify brackets on several families of objects and
determine the irreducible anchored modules and exceptional Verma modules
for the simple Hamiltonian Lie algebra $H_p$. Its anchored Cartan matrix
is singular for every $p\ge7$.

\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=3}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:verlinde-introduction}

Let $k$ be an algebraically closed field of characteristic $p\ge5$.
The Verlinde category $\Verp$ is the semisimplification of the category
of tilting $SL_2$-modules. Its simple objects are $L_1=\one,L_2,\ldots,L_{p-1}$.
The odd-indexed ones span the tensor subcategory $\Verplus$.

The classification of semisimple symmetric tensor categories of moderate
growth leads to a question about Lie algebras in $\Verp$
\cite{CEO,CEOFrobenius}. Which Lie algebras have completely reducible
representations? Principal restriction from simple algebraic groups
provides the examples proposed in \cite[Conjecture~4.1]{CEO}. There is a
known exception at $p=29$. Newton's subregular $E_8(a_1)$ algebra
$L_3\oplus L_{15}\oplus L_{27}$ embeds in the principal $E_7$ algebra
\cite[Theorem~3.7(5) and Remark~3.8]{Newton}, so it is linearly reductive
by \cref{lem:linearly-reductive-subalgebras}. We prove that principal examples exhaust
the simple factors for $p=5,7,11,13$. For arbitrary $p$ we prove the
same conclusion whenever the lower and upper halves of the alcove give
a Lie grading.

Our structural results use the categorical Lie theory developed in
\cite{Companion}, in particular its theorems on invariant forms,
derivations and rigidity. The last part of the paper uses its graded
highest-weight theory to study a simple Lie algebra whose representations
fail to be completely reducible.

\subsection*{Structure and classification}
A Lie algebra is \emph{linearly reductive} if all its finite-dimensional
representations in the ambient tensor category are semisimple.
By \cref{thm:linearly-reductive-positive,thm:linearly-reductive-killing},
every such algebra $\g$ lies in $\Verplus$ and has nondegenerate
Killing form. Thus $\g$ is strongly semisimple in the sense of
\cite[Definition~4.7]{Companion}. It is a direct sum of simple ideals,
and every internal derivation is inner. Each simple ideal contains
$L_3$ with multiplicity one. There is a unique homomorphism
$L_3\to\g$ whose adjoint action realizes the canonical fundamental-group
action. We call it the \emph{anchor}.

For a simple algebraic group $G$, write $\operatorname{Lie}_p(G)$ for
the image of $\operatorname{Lie}(G)$ under principal $SL_2$-restriction
and semisimplification.  For an invariantless Lie algebra $\mathfrak a$,
write $\exp(\mathfrak a)=\operatorname{Spec}(U(\mathfrak a)^*)$;
its enveloping algebra is finite, as explained in \cref{def:exp}.

The positivity assertion extends the quantized Koszul construction of
Etingof--Hu \cite{EtingofHu} from $\Verplus$ to $\Verp$.
A constituent $L_m$ gives a nonzero primitive subobject of
$H_m(\Omega^\bullet(G)^*)$, where $G=\exp(\g)$.  The antipode acts on
this subobject by $-1$.  Averaging identifies this action with the dual
of inversion on de Rham cohomology, which is $(-1)^m$.  Thus $m$ is odd. The Etingof--Hu
cohomology theorem and the Cartan--Koszul map give a normalized invariant
form on each simple ideal.  A contraction of its Cartan three-form shows
that the Killing form is nonzero.

Write $m_i$ for the multiplicity of $L_i$ in a simple linearly reductive
Lie algebra.  Evaluating the bracket on a single copy of $L_i$ gives a system of
quadratic equations on its multiplicity space. A nonzero common zero
would give an abelian subalgebra.  In particular, for $p\ge7$,
\[
 m_{p-2}\le1,\qquad m_5\le1+m_7,
\]
where an absent simple has multiplicity zero.
Equality in the second inequality produces an anchored
$\operatorname{Lie}_p(SL_3)$ subalgebra.
If $p\ge7$ and $m_{p-2}=1$, the two
summands $L_3\oplus L_{p-2}$ form an anchored subalgebra of type
$D_{(p-1)/2}$, with the usual small-rank identifications.
Restriction to this subalgebra, and to subalgebras of types $B_2$ and
$B_3$, reduces the classification to finite character calculations.
Together with Newton's classifications in lengths two and three
\cite{Newton}, this gives \cref{thm:simple-small-p}.
The simple factors are
\begin{equation}\label[equation]{eq:intro-classification}
\begin{array}{c|l}
 p&\text{types of simple linearly reductive Lie algebras}\\\hline
 5&A_1\\
 7&A_1,A_2\\
 11&A_1,A_2,A_3,A_4,B_2,D_4,D_5\\
 13&A_1,A_2,A_3,A_4,A_5,B_2,B_3,D_4,D_5,D_6.
\end{array}
\end{equation}
The restriction tables are computed from Weyl characters. Matrix models
identify the Lie brackets on the resulting extensions.

For arbitrary $p\ge7$, split the underlying object of a simple
$\g$ at $p/2$ and assign degree zero to the lower half and degree one
to the upper half. If the bracket respects these degrees modulo two,
\cref{thm:half-bound} bounds the length in terms of $p$. When the upper
half occurs, $\g$ is an orthogonal algebra
$\mathfrak{so}(\one\oplus L_{p-2n})$. When it is absent, the algebra is principal of Coxeter number
$1+\tfrac12\max_{m_i>0}(i-1)$. In particular every multiplicity is at most two. The proof lifts the Jacobi identity by
using the vanishing of $H^3_{\CE}(\g,\g)$ and then compares with simple
Lie algebras and Lie superalgebras in characteristic zero. For general
brackets the size bound remains open. For $p\equiv1\pmod4$, $p\ge13$,
\cref{prop:first-wall} also allows the first odd index $s=(p+1)/2$ above
the midpoint. If all constituents have index at most $s$, it suffices that
the projection of the brackets of lower-half constituents onto the
$L_s$-isotypic component have cokernel of length at most three.

\subsection*{Restricted Lie algebras and tensor categories}
A classical torus has completely reducible restricted representations.
By \cref{thm:restricted-splitting}, every Lie algebra with this property
has a canonical decomposition
\[
 \g=\g_{\mathrm{cl}}\oplus\g_{\mathrm{nc}},\qquad
 \g_{\mathrm{cl}}\text{ is a torus},\qquad
 [\g_{\mathrm{cl}},\g_{\mathrm{nc}}]=0,
\]
where $\g_{\mathrm{nc}}$ is invariantless and linearly reductive with
respect to all representations. The degree-one change-of-rings map for
$U(\g)\to u(\g)$ shows that the canonical projection onto the classical
part annihilates every bracket.

For a linearly reductive infinitesimal finite group scheme, the result is
\[
 G=G_{\mathrm{cl}}\times\exp(\operatorname{Lie}(G)_{\mathrm{nc}}),
\]
where $G_{\mathrm{cl}}$ is diagonalizable; see
\cref{thm:infinitesimal-group-splitting}.
The ordinary automorphism group of an invariantless linearly reductive
Lie algebra is finite \'etale.  Hence a connected classical group cannot
act nontrivially on the invariantless factor.
Combining this observation with reconstruction and
\eqref{eq:intro-classification} proves the small-characteristic
tensor-category classification in \cref{thm:CEO-conjecture-small-p}.
Its nonclassical factors are the root-lattice Verlinde categories
$\Ver_p^+(G_Q)$ for the types in \eqref{eq:intro-classification}.
The presentation includes the finite-group action with its coherence
isomorphisms and a parity modification of the symmetry.

\subsection*{Other Lie algebras and their representations}
We determine the brackets on $V\otimes L_i$ for odd $i>1$.
For $i=3$, they correspond to commutative associative products on $V$.
For $i>3$, all iterated products $(vw)u$ vanish, and the symmetry of the
product is determined by $i$ modulo $4$ (\cref{thm:Vi-classification}).
We also classify anchored structures on
$L_3\oplus(V\otimes L_{4r+1})$ and on
$L_3\oplus(X\otimes L_7)$.
In the latter family, the characteristic-$11$ identities define a
possibly degenerate commutative symmetric composition algebra on $X$.
For $X\ne0$, a simple anchored structure has $\dim X\le2$ in
characteristic $11$ and $\dim X=1$ in every characteristic $p\ge13$;
see \cref{thm:pure-L7-identities,cor:pure-L7-simple}.
In characteristic $11$, every nonsimple structure with nonzero form is
also explicit: its multiplicity space has the rank-one model
\eqref{eq:p11-rank-one-model}.

The Hamiltonian Lie algebra
\[
 H_p=[S(L_2)/\one,S(L_2)/\one]
     =L_2\oplus\cdots\oplus L_{p-2},\qquad p\ge7,
\]
is simple but has no nonzero invariant form.
Its $p-1$ irreducible anchored modules are indexed by their highest
types $L_i$. The Verma module of highest type $L_i$ is simple for
$3\le i\le p-3$. We determine the submodule structure at the four
remaining indices.
Relative PBW then gives a formula for the graded Cartan matrix, whose
ordinary specialization is singular for every $p\ge7$; see
\cref{thm:classification,thm:loewy,prop:anchored-Cartan-singular}.
For $p=7$ we display the Cartan matrix and deduce its rank, block, and
projective composition multiplicities.

\subsection*{Organization}
Section~\ref{sec:preliminaries-Verp} introduces anchors and the principal
examples. Sections~\ref{sec:linearly-reductive}
and~\ref{sec:multiplicity-classification} prove the structure and
classification results, including the lifting theorem.
Sections~\ref{sec:restricted-linearly-reductive}--\ref{sec:tensor-classification-application}
pass from restricted Lie algebras to group schemes and tensor categories.
Sections~\ref{sec:isotypic} and~\ref{sec:anchored-Hamiltonian} treat
isotypic brackets and Hamiltonian representations, respectively.

\section{Preliminaries and semisimplification}
\label{sec:preliminaries-Verp}

Throughout, $k$ is algebraically closed of characteristic $p\ge5$.
We follow \cite[Sections~2 and~4]{Companion} for Lie algebra objects,
representations, quadratic forms, and strong semisimplicity, and
\cite{EGNO} for tensor categories.
A Lie algebra is required to have the PBW property.  Every simple
operadic Lie algebra in $\Verp$ has this property by
\cite[Proposition~2.3]{Companion}, since $\Verp$ is semisimple and hence
quasi-semisimple.
An object is \emph{invariantless} if it has no copy of $\one$.
The term \emph{linearly reductive}, without the qualifier
\emph{restricted}, refers to all finite-dimensional representations.
We use \emph{classical} for objects in $\operatorname{Vec}_k$,
\emph{unrestricted} for representations of $U(\g)$ rather than $u(\g)$,
and \emph{ungraded} when a grading is forgotten.

We write $\Ind(\Verp)$ for the ind-completion. Objects belonging to
$\Verp$ are called finite-dimensional.  A finite object has the canonical
decomposition $V=V_{\mathrm{cl}}\oplus V_{\mathrm{nc}}$, where
$V_{\mathrm{cl}}=\Hom(\one,V)\otimes\one$ and $V_{\mathrm{nc}}$ is
invariantless.  For a Lie algebra the classical summand is a Lie
subalgebra and preserves the nonclassical summand.

We use $\wedge^nV$ for ordinary exterior powers and
$\Lambda^nV=(\wedge^nV^*)^*$ for divided exterior powers, with the
comparison morphism of \cite[Subsection~2.2]{Companion}.
Element formulas are schematic identities of morphisms, in the precise
sense of \cite[Subsection~2.1]{Companion}.  Elements of a classical
multiplicity space are genuine vectors.  When we use coordinates on an
$SL_2$-module before semisimplification, we specify the surviving fusion
channels on which the calculation is made.

\subsection{The canonical action and anchors}
The simple objects of $\Verp$ are $L_1=\one,\ldots,L_{p-1}$.
They are self-dual and satisfy
\begin{equation}\label[equation]{eq:Verp-fusion}
 L_a\otimes L_b
 =\bigoplus_{r=1}^{\min(a,b,p-a,p-b)}L_{|a-b|+2r-1}.
\end{equation}
Put $\eps=L_{p-1}$ and
$\Verplus=\langle L_1,L_3,\ldots,L_{p-2}\rangle$.
Then $\eps$ is the odd invertible object,
$\eps\otimes L_i\cong L_{p-i}$, and
$\Verp\simeq\Verplus\boxtimes\operatorname{sVec}$.
In comparing formulas with \cite{Newton}, Newton's $L_i$ is our $L_{i+1}$.

Let $\s=L_3$ with its standard Lie bracket.  It is the Lie algebra of
the fundamental group of $\Verplus$
\cite[Theorem~4.9]{Venkatesh}.
Every object of $\Verp$ has a canonical functorial $\s$-action,
compatible with tensor products.

\begin{definition}\label[definition]{def:anchored}
An \emph{anchored Lie algebra} is a pair $(\g,\iota)$, where
$\iota:\s\to\g$ is a Lie algebra homomorphism whose adjoint action is
the canonical $\s$-action on $\g$.
An \emph{anchored module} is a $\g$-module whose restriction along
$\iota$ is the canonical $\s$-action.
Morphisms of anchored Lie algebras commute with the anchors.
\end{definition}
Newton calls such Lie algebras \emph{based}; see
\cite[Subsection~2.8]{Newton}.
We distinguish the full category $\Rep_{\Verp}(\g)$ from the anchored
subcategory $\Rep^{\mathrm{anch}}_{\Verp}(\g)$.

\subsection{An elementary algebra lemma}

\begin{lemma}[An eigenline]\label[lemma]{top:lem:eigenline}
For every finite-dimensional nonzero commutative algebra $Y$ over $k$,
there is $0\ne y\in Y$ with $y^2\in{k} y$. No associativity is assumed.
\end{lemma}
\begin{proof}
If $y^2=0$ for some nonzero $y$, there is nothing to prove. Otherwise
squaring defines an endomorphism of $\mathbb P(Y)$ and it has a fixed
point. For completeness, the graph of an endomorphism
$f:\mathbb P^d\to\mathbb P^d$ with $f^*\mathcal O(1)=\mathcal O(e)$
has intersection number $1+e+\cdots+e^d$ with the diagonal. This is a
nonzero integer in the Chow ring calculation. Thus the graph cannot be
disjoint from the diagonal. Here $e=2$; $d=0$ is immediate.
\end{proof}

\subsection{Semisimplification}
By \cite[Proposition~4.11]{Companion}, additive symmetric monoidal
functors preserve strong semisimplicity.  We apply this result to
semisimplification.

\begin{corollary}\label[corollary]{cor:semisimplification-strong}
	Let $k$ have characteristic $p\geq5$, and let $\g$ be a strongly
	semisimple Lie algebra in $\operatorname{Vec}_k$.
Suppose that either
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\g$ is equipped with a derivation $d$ such that $d^p=0$, or
\item $\g$ is equipped with an automorphism $c$ such that $c^p=1$.
\end{enumerate}
Then its semisimplification $SS(\g)\in\Verp$ is strongly semisimple, and
hence semisimple.
\end{corollary}

\begin{proof}
In case \textup{(i)}, $\g$ is an operadic Lie algebra in
$\Rep(\alpha_p)$; in case \textup{(ii)}, it is an operadic Lie algebra in
$\Rep(\mathbb Z/p)$.  In either case the semisimplification functor to
$\Verp$ is symmetric monoidal; see \cite{EtingofOstrik}.  Apply
\cite[Proposition~4.11 and Theorem~4.10]{Companion}.
\end{proof}

\subsection{An isotypic example}

\begin{lemma}\label[lemma]{lem:A-tensor-s}
Let $A$ be a finite-dimensional vector space.  Lie algebra structures on
$A\otimes\s$ are in bijection with commutative associative algebra
structures on $A$, not necessarily unital.  Under this correspondence,
\[
 [a\otimes x,b\otimes y]=ab\otimes[x,y].
\]
A morphism $\s\to A\otimes\s$ whose adjoint action is the canonical
$\s$-action corresponds to a unit $1_A\in A$, and conversely.  If
$A\otimes\s$ is semisimple as a Lie algebra, then $A$ is a semisimple
commutative algebra.  Hence $A\cong k^r$ and
$A\otimes\s\cong\s^{\oplus r}$.
\end{lemma}

The description of the bracket and the unit also appears, with Newton's
indexing shifted by one, in \cite[Lemma~4.4]{Newton}.

\begin{proof}
The space $\Hom_{\Verp}(\s\otimes\s,\s)$ is one-dimensional.  Thus every
bracket on $A\otimes\s$ has the displayed form for a bilinear product on
$A$.  Since the bracket on $\s$ is skew-symmetric, skew-symmetry of the new
bracket is equivalent to commutativity of the product on $A$.

If the product is associative, Jacobi follows from Jacobi on $\s$.
For the converse, let $T_1,T_2,T_3:\s^{\otimes3}\to\s$ be the cyclic
bracket trees.  In the normalized first-pair basis through $L_1,L_3$,
the corresponding two rows are
\[
 \begin{array}{c|rrr}
   &T_1&T_2&T_3\\\hline
 L_1&0&1&-1\\
 L_3&1&-1/2&-1/2
 \end{array}.
\]
These coefficients are the $r=1$ case of Newton's associator formula
\cite[Proposition~1.5]{Newton}.  Both channels survive for $p\ge5$,
so $T_1,T_2$ are independent.  Jacobi on $\s$ gives
$T_1+T_2+T_3=0$, which is therefore the only relation.
The Jacobi identity on $A\otimes\s$ now says
$(ab)c=(bc)a=(ca)b$.  Together with commutativity, this is associativity.

 Every resulting operadic Lie algebra has the PBW
property: since $\Hom_{\Verp}(L_2,A\otimes\s)=0$, its $p$-Jacobi
obstruction vanishes, and PBW holds by \cite[Theorem~6.4]{EtingofPBW}.

A morphism $\s\to A\otimes\s$ corresponds to an element $u\in A$.  Its
adjoint action on $A\otimes\s$ is multiplication by $u$ on the first
factor, followed by the adjoint action of $\s$.  It is the canonical action
exactly when $ua=a$ for every $a\in A$, i.e., when $u=1_A$.

Now assume that $A\otimes\s$ is semisimple.  It is perfect, so $A^2=A$.
If $J\subset A$ is a nilpotent ideal, then $J\otimes\s$ is a solvable Lie
ideal, since its derived series is contained in
$J^{2^n}\otimes\s$.  A semisimple Lie algebra has no nonzero solvable
ideals, so $J=0$.  To cover the nonunital case, form the unitization $A^+=k\oplus A$.
Its nilradical is contained in $A$ and is a nilpotent ideal of $A$, so it
is zero.  Thus $A^+$ is a finite product of copies of $k$
\cite[Theorem~8.7]{AtiyahMacdonald}.  Its ideal $A$ is a product of some
of those factors.  Hence $A\cong k^r$, as required.

\end{proof}

Let $\widetilde G$ be a split simply connected simple group with dual
Coxeter number $h^\vee$, and put $\widetilde{\g}=\operatorname{Lie}(\widetilde G)$.
On the simply connected Chevalley $\mathbb Z$-form, let $B^{\mathrm{st}}$
be the invariant form normalized by $B^{\mathrm{st}}(e_\alpha,f_\alpha)=1$
for a long root $\alpha$. The integral identity
\[
 K_{\widetilde{\g}}=2h^\vee B^{\mathrm{st}}
\]
holds after base change to $k$ \cite[Section~3]{Garibaldi}. We call
$B^{\mathrm{st}}$ the \emph{standard invariant form}.

\begin{example}\label[example]{ex:G2-subregular}
Let $\g$ be the split simple Lie algebra of type $G_2$ in characteristic
$5$, and let $e\in\g$ be subregular nilpotent.  Under $\ad(e)$ one has
\[
 \g\cong 3J_3\oplus J_5,
\]
where $J_i$ is the indecomposable $\alpha_5$-module of dimension $i$; see
\cite[Section~4]{CEO}.  Hence the underlying object of $SS(\g)$ is
$3L_3$.  The Killing form of $\g$ in characteristic 5 is nonzero: it is $2h^\vee=8$ times the standard invariant form.
Since $\g$ is simple, \cite[Proposition~4.4]{Companion} implies that
$\g$ is strongly semisimple.  By
\cref{cor:semisimplification-strong}, $SS(\g)$ is strongly semisimple and
therefore semisimple.  Applying \cref{lem:A-tensor-s} with $\dim A=3$ gives
\[
 SS(\g)\cong\s^{\oplus3}
\]
as a Lie algebra.  Thus the semisimplification of a simple Lie algebra need
not be simple.
\end{example}

\begin{remark}
More generally, let $G$ be a simple adjoint group over $k$, let
$\g=\operatorname{Lie}(G)$, and let $e\in\g$ satisfy
$(\ad e)^p=0$.  Write $\g_{e,p}:=SS(\g)$ for the semisimplification with
respect to the resulting $\alpha_p$-action.  If $\g$ is strongly
semisimple, then so is $\g_{e,p}$ by
\cref{cor:semisimplification-strong}.  Related restrictions of ordinary Lie
algebras and their simple subalgebras are studied systematically in
\cite[Section~3]{Newton}.

Let $\pi:\widetilde G\to G$ be the simply connected cover and let $c$
be the determinant of the Cartan matrix. If $p\nmid c$, then $d\pi$
identifies the two Lie algebras and transports the standard invariant form
to $\g$. Opposite root spaces pair by units. On the simple coroots
one has $B^{\mathrm{st}}(h_i,h_j)=\alpha_i(h_j)B^{\mathrm{st}}(e_i,f_i)$,
where $B^{\mathrm{st}}(e_i,f_i)\in\{1,2,3\}$ is a unit for $p\ge5$.
The Cartan determinant is a unit as well, so the form is nondegenerate.
Thus $K_{\g}$ is nondegenerate exactly when $p\nmid h^\vee$.

For $p\ge5$, the remaining case is $G=PGL_n$ with $p\mid n$. Here
$\g=\mathfrak{gl}_n/kI$ and $h^\vee=n$. On $\mathfrak{gl}_n$ the Killing
form is $2n\operatorname{tr}(XY)-2\operatorname{tr}(X)\operatorname{tr}(Y)$.
The adjoint action kills $kI$, so taking the trace of
$\ad(X)\ad(Y)$ on the quotient gives
\[
 K_{\mathfrak{pgl}_n}(\bar X,\bar Y)
   =-2\operatorname{tr}(X)\operatorname{tr}(Y).
\]
Trace descends to the quotient because $p\mid n$. The resulting form has
rank one. Hence the criterion $p\nmid h^\vee$ for strong semisimplicity
holds in this case as well.

For regular nilpotent $e$ the condition $(\ad e)^p=0$ is $p\ge h$, where
$h$ is the Coxeter number. It follows that $\g_{e,p}$ is strongly
semisimple, and hence semisimple, whenever $p\ge h$ and $p\nmid h^\vee$.

Assume now that $p$ is very good for $G$ and $e^{[p]}=0$.  Then there is an
optimal homomorphism $\rho_e:SL_2\to G$ associated to $e$; see
\cite[Proposition~33]{McNinch}.  It is called principal only when $e$ is
regular.  We use principal restriction below only in the range where it
induces the tensor functor studied in \cite[Section~3]{CEN}.

\end{remark}

\begin{remark}
Strong semisimplicity is not automatic for invariantless simple Lie
algebras in $\Verp$.  The Hamiltonian algebra of
\cref{ex:Hamiltonian-Hp} is simple but has no nonzero invariant form.
\end{remark}

\section{Linearly reductive Lie algebras}
\label{sec:linearly-reductive}

We prove that a linearly reductive Lie algebra in the full category $\Verp$ belongs to $\Verplus$ and has nondegenerate Killing form.  In particular, it is a direct sum of simple ideals and all its internal derivations are inner.  The first assertion is the new parity step: the primitive classes in the quantized Koszul complex must have odd degree.  Once positivity is known, the cohomology theorem of Etingof--Hu and the Cartan--Koszul map give the invariant form needed for the second assertion.  We first establish the finiteness and subalgebra properties required by this argument.

\subsection{Invariantlessness and subalgebras}

We begin by extending two results of Etingof and Hu from
$\Verplus$ to $\Verp$. The results
\cref{prop:linearly-reductive-invariantless,lem:linearly-reductive-subalgebras}
generalize \cite[Proposition~2.5 and Lemma~2.7]{EtingofHu},
respectively. The proofs use the finiteness of $S(X)$ for every
nontrivial simple $X\in\Verp$.

\begin{proposition}\label[proposition]{prop:linearly-reductive-invariantless}
Every linearly reductive Lie algebra in $\Verp$ is invariantless, i.e., it
has no direct summand isomorphic to $\one$.
\end{proposition}

\begin{proof}
	Write
	\[
	\g=\g_{\mathrm{cl}}\oplus\g_{\mathrm{nc}},
	\qquad
	\g_{\mathrm{cl}}=\Hom_{\Verp}(\one,\g)\otimes\one.
	\]
	The symmetric algebra of $\g_{\mathrm{nc}}$ is finite: this follows from
	\cite[Proposition~5.1]{EtingofPBW} for $L_2,\ldots,L_{p-2}$, while
$S(L_{p-1})\cong\one\oplus L_{p-1}$.  The relative-PBW and Shapiro-lemma argument of
	\cite[Proposition~2.5]{EtingofHu} therefore gives
	$\g_{\mathrm{cl}}=0$.
\end{proof}

\begin{lemma}\label[lemma]{lem:linearly-reductive-subalgebras}
Every Lie subalgebra of a linearly reductive Lie algebra in $\Verp$ is
linearly reductive.
\end{lemma}

\begin{proof}
	Let $\aLie\subseteq\g$ be a Lie subalgebra.  By
\cref{prop:linearly-reductive-invariantless}, $\g$ is invariantless.
Hence its subobject $\aLie$ is invariantless as well.  Since $\C$ is
semisimple, choose a complement to $\aLie$ in $\g$.  PBW and the
corresponding direct-sum decomposition of symmetric algebras show that
\[
 U(\aLie)\longrightarrow U(\g)
\]
is a monomorphism.  Both enveloping algebras are finite by the same
symmetric-algebra argument as above.  The proof of
\cite[Lemma~2.7]{EtingofHu} applies to these finite enveloping algebras.
\end{proof}

\begin{lemma}\label[lemma]{lem:no-abelian-linearly-reductive}
A linearly reductive Lie algebra in $\Verp$ contains no nonzero abelian Lie
subalgebra.  In particular, its center is zero.
\end{lemma}

\begin{proof}
Suppose that $0\ne\aLie\subseteq\g$ is abelian.  By
\cref{lem:linearly-reductive-subalgebras}, $\aLie$ is linearly reductive.
Let $I$ be the augmentation ideal of $U(\aLie)=S(\aLie)$.  The sequence of
$\aLie$-modules
\[
 0\longrightarrow I/I^2
 \longrightarrow S(\aLie)/I^2
 \longrightarrow\one\longrightarrow0
\]
does not split.  Since $I/I^2\cong\aLie$ is invariantless, the unit
section is the only section in the underlying category.  Multiplication
by $\aLie$ on that section is the nonzero inclusion
$\aLie\cong I/I^2\hookrightarrow S(\aLie)/I^2$, so the section is not
$\aLie$-linear.  This contradicts linear reductivity.
The center is an abelian subalgebra, so it is zero.

\end{proof}

\subsection{Reduction to the positive subcategory}

\begin{theorem}\label[theorem]{thm:linearly-reductive-positive}
Every linearly reductive Lie algebra $\g$ in $\Verp$ belongs to $\Verplus$.
Equivalently, no simple constituent $L_m$ with $m$ even occurs in $\g$.
\end{theorem}

We realize $\g$ as the Lie algebra of a finite height-one group scheme
$G$.  The filtered dual de Rham complex gives a canonical nonzero
primitive subobject in degree $m$ for each constituent $L_m$ of $\g$.
Linear reductivity gives bi-invariant representatives of de Rham classes,
so inversion acts in degree $m$ by $(-1)^m$.  Its dual is the antipode,
which acts by $-1$ on the primitive subobject.  Comparing the two actions
forces $m$ to be odd.  The following lemmas construct $G$, the primitive
subobjects, and the required representatives.

Fix a linearly reductive Lie algebra $\g$ in $\Verp$, and put
\[
 M_m:=\Hom_{\Verp}(L_m,\g).
\]

\begin{lemma}\label[lemma]{lem:linearly-reductive-initial-decomposition}
One has
\[
 M_1=M_2=M_{p-1}=0,
\]
and hence
\begin{equation}\label[equation]{eq:linearly-reductive-decomposition}
 \g=\bigoplus_{m=3}^{p-2}M_m\otimes L_m.
\end{equation}
\end{lemma}

\begin{proof}
The equality $M_1=0$ is
\cref{prop:linearly-reductive-invariantless}.  Moreover,
\[
 \wedge^2L_2\cong\one,
 \qquad
 \wedge^2\eps\cong\one.
\]
The restriction of the bracket to any chosen copy of $L_2$ or $\eps$ in
$\g$ therefore factors through $\one\to\g$, and is zero because $M_1=0$.
Such a copy would be a nonzero abelian Lie subalgebra, contrary to
\cref{lem:no-abelian-linearly-reductive}.  Thus
$M_2=M_{p-1}=0$.
\end{proof}

\begin{lemma}\label[lemma]{lem:linearly-reductive-PBW-finite}
The PBW isomorphism gives
\[
 S(\g)\xrightarrow{\sim}\gr U(\g),
\]
and both $S(\g)$ and $U(\g)$ are finite objects of $\Verp$.
\end{lemma}

\begin{proof}
The PBW isomorphism is part of the definition of a Lie algebra.
By \cite[Proposition~5.1]{EtingofPBW},
\begin{equation}\label[equation]{eq:symmetric-truncation-Verp}
 S^rL_i=0\qquad(r>p-i,\quad 2\le i\le p-2).
\end{equation}
Symmetric algebras take finite direct sums to tensor products, so
$S(\g)$ is finite.  Finiteness of $U(\g)$ also follows directly from
\cite[Theorem~6.11]{Companion}, since $\g_{\mathrm{cl}}=0$.
\end{proof}

For an object $X\in\Verp$, let
\[
 \xi_X^n:\wedge^nX\longrightarrow\Lambda^nX
\]
be the natural morphism from ordinary to divided exterior powers.

We will use the following slight extension of
\cite[Lemma~2.2(ii)]{EtingofHu} from $\Verplus$ to $\Verp$.

\begin{lemma}\label[lemma]{lem:exterior-comparison-Verp}
If $X\in\Verp$ has no $L_{p-1}$-constituent, then
\[
 \xi_X:\wedge^\bullet X\xrightarrow{\sim}\Lambda^\bullet X
\]
is an isomorphism of graded Hopf algebras.  In particular,
\[
 \wedge^\bullet\g\cong\Lambda^\bullet\g.
\]
\end{lemma}

\begin{proof}
For $n<p$, the morphism $\xi_X^n$ is an isomorphism: composing it with the
map in the opposite direction, obtained by including alternating invariants
and then passing to alternating coinvariants, gives $n!\,\id$ in either
order.  See \cite[Lemma~2.2(i)]{EtingofHu}.

For every simple $L_i$ with $1\le i\le p-2$,
\[
 \Lambda^nL_i=\wedge^nL_i=0\qquad(n>i).
\]
For $i>1$ this follows from \cite[Proposition~5.1]{EtingofPBW}, and the
case $i=1$ is immediate.  Thus all nonzero exterior powers of each $L_i$,
$i\le p-2$, occur in degrees below $p$, so $\xi_{L_i}$ is an isomorphism in
every degree.  The assertion follows from compatibility with direct sums
and the corresponding graded tensor-product decompositions.
\end{proof}

\begin{remark}The exclusion of $L_{p-1}$ is necessary, since
$\xi_{L_{p-1}}^p=0$; see \cite[Remark~2.3]{EtingofHu}.
\end{remark}

For a Hopf algebra object $H$, write $\Prim(H)\subseteq H$ for its
subobject of primitive elements. That is, 
\[
\Prim(H)
=
\ker\bigl(
\Delta_H-(\id_H\otimes\eta_H)-(\eta_H\otimes\id_H)
\bigr),
\]
where $\eta_H:\one\to H$ is the unit. Clearly, if $H$ is graded as a Hopf
algebra, then $\Prim(H)$ is a graded subobject.

\begin{lemma}\label[lemma]{lem:primitive-elements-Verp}
One has
\[
 \Prim(S(\g))=\g,
 \qquad
 \Prim(U(\g))=\g.
\]
\end{lemma}

\begin{proof}
Choose bases in the multiplicity spaces and write
\[
\g=\bigoplus_{\alpha=1}^N V_\alpha,
\qquad
V_\alpha\cong L_{i_\alpha},
\qquad
3\le i_\alpha\le p-2.
\]
Then
$S(\g)$
is naturally graded by $\mathbb Z_{\ge0}^N$.  By
\eqref{eq:symmetric-truncation-Verp}, every nonzero component of degree
$\mathbf d=(d_1,\ldots,d_N)$ satisfies
\[
0\le d_\alpha\le p-i_\alpha<p.
\]

Since $\Prim(S(\g))$ is graded, it is enough to consider a primitive
subobject $P$ contained in a single component of degree $\mathbf d$. Suppose that $d_1+\dots+d_N>1$, and
choose $\alpha$ with $d_\alpha>0$.
 Project its reduced
coproduct to the component in which the left tensor factor has degree one in
$V_\alpha$ and degree zero in every other $V_\beta$.  Multiplying the
$V_\alpha$-factor back into the right tensor factor gives multiplication by
$d_\alpha$ on $P$.  Since $P$ is primitive, this is zero.  But
$0<d_\alpha<p$, so $P=0$.  Thus all positive-degree primitives occur in
total degree one.  This component is $\g$, and every element of $\g$ is
primitive.  Hence
$\Prim(S(\g))=\g.$

Now let a primitive subobject of $U(\g)$ have PBW filtration degree $d$.
Its top symbol is primitive in $\gr_dU(\g)\cong S^d(\g)$, so the first part
gives $d\le1$.  Since $F_1U(\g)=\one\oplus\g$, and a primitive has zero
scalar component, it lies in $\g$.  Conversely, every element of $\g$ is
primitive.
\end{proof}

Define the finite affine group scheme in $\Verp$
\[
 G:=\operatorname{Spec}(U(\g)^*),
 \qquad
 \mathcal O(G)^*=U(\g).
\]
The Lie algebra of a finite group scheme is the primitive subobject of its
distribution algebra.  Hence
\begin{equation}\label[equation]{eq:Lie-exp-g}
 \operatorname{Lie}(G)=\Prim(U(\g))=\g.
\end{equation}
The algebra $U(\g)$ is generated by $\g$, so $G$ has height one.  Moreover,
$\Rep(G)=\Rep(\g)$, and therefore $G$ is linearly reductive.

\subsection{The Etingof--Hu complex and the parity obstruction}

The proof of \cref{thm:linearly-reductive-positive} is the quantized Koszul
argument of \cite[Section~3]{EtingofHu}, with the parity bookkeeping needed
in the full category $\Verp$.  We record the changes.

Consider the dual de Rham complex
\[
 D_\bullet:=\Omega^\bullet(G)^*.
\]
Left trivialization of differential forms and
\eqref{eq:Lie-exp-g} give
\[
 \Omega^n(G)\cong\mathcal O(G)\otimes\wedge^n\g^*.
\]
After dualizing and applying
\cref{lem:exterior-comparison-Verp}, we obtain
\begin{equation}\label[equation]{eq:dual-de-Rham-trivialization}
 D_n\cong U(\g)\otimes\Lambda^n\g
 \cong U(\g)\otimes\wedge^n\g.
\end{equation}
This is the quantized Koszul complex of $\g$; it is a differential graded
cocommutative Hopf algebra.  Its boundary is the sum of an action term and a
bracket term.  The action term multiplies the $U(\g)$-factor by one element
of $\g$, while the bracket term replaces two exterior factors by their
bracket.

Give $D_\bullet$ the diagonal PBW filtration
\[
 F_sD_n:=F^{\mathrm{PBW}}_{s-n}U(\g)\otimes\wedge^n\g,
 \qquad
 F^{\mathrm{PBW}}_aU(\g)=0\quad(a<0).
\]
The action term preserves the diagonal filtration degree, while the bracket
term lowers it by one.  Therefore
\begin{equation}\label[equation]{eq:associated-graded-dual-de-Rham}
 \gr_FD_\bullet
 \cong S(\g)\otimes\wedge^\bullet\g
 =:\mathcal K_\bullet(\g),
\end{equation}
where $\mathcal K_\bullet(\g)$ is the Koszul complex of the underlying
object of $\g$.  This finite filtration is compatible with the product and
coproduct.

The multiplication in $D_\bullet$ is the semidirect multiplication.
If $x,y\in\g$ and $\bar y$ denotes the degree-one copy of $y$, the cross
relation is
\[
 x\bar y-\bar yx=\overline{[x,y]}.
\]
The degree-one generators satisfy the exterior relations.  The notation
$U(\g)\otimes\wedge\g$ describes the underlying object, not an ordinary
tensor-product algebra.  In every bidegree below, the first entry is the
diagonal filtration degree and the second is the homological degree.

\subsection{Koszul generators and degeneration}

For $3\le m\le p-2$, the Koszul homology calculation in $\Verp$ gives a
fundamental generator
\begin{equation}\label[equation]{eq:Pm-definition}
 P_m:=M_m^{(1)}\otimes\eps^{\otimes(m+1)}
\end{equation}
in homological degree $m$ and diagonal degree $p$; see
\cite[Proposition~5.1 and Corollary~5.2]{EtingofPBW} and compare
\cite[Proposition~3.1]{EtingofHu}.  Since
$\eps^{\otimes2}\cong\one$,
\begin{equation}\label[equation]{eq:Pm-parity}
 P_m\cong
 \begin{cases}
  M_m^{(1)},&m\text{ odd},\\
  M_m^{(1)}\otimes\eps,&m\text{ even}.
 \end{cases}
\end{equation}
These classes generate the Koszul homology algebra:
\begin{equation}\label[equation]{eq:Koszul-homology-Verp}
\begin{split}
 H_\bullet(\mathcal K_\bullet(\g))
 \cong{}&
 S\left(
 \bigoplus_{\substack{3\le m\le p-2\\m\text{ even}}}
 M_m^{(1)}\otimes\eps[m]
 \right)\\
 &\otimes
 \wedge^\bullet\left(
 \bigoplus_{\substack{3\le m\le p-2\\m\text{ odd}}}
 M_m^{(1)}[m]
 \right).
\end{split}
\end{equation}
In particular, every positive-homological-degree class has diagonal degree
at least $p$.

The filtration on $D_\bullet$ yields a multiplicative Hopf spectral sequence
\begin{equation}\label[equation]{eq:Verp-spectral-sequence}
 E_2^{s,n}=H_n(\mathcal K_\bullet(\g))_s
 \Longrightarrow H_n(D_\bullet),
 \qquad
 d_r:E_r^{s,n}\longrightarrow E_r^{s-r+1,n-1}.
\end{equation}

\begin{proposition}\label[proposition]{prop:Verp-spectral-sequence-degenerates}
The spectral sequence \eqref{eq:Verp-spectral-sequence} degenerates at
$E_2$.
\end{proposition}

\begin{proof}
This is the same diagonal-degree argument as
\cite[Proposition~3.3]{EtingofHu}.  We include it because the generators of
even homological degree now carry the factor $\eps$.
We prove inductively that $E_r=E_2$ as bigraded algebras for every $r\ge2$.
Assume this at the $r$-th page.  Each algebra generator $P_m$ has bidegree
$(p,m)$, and
\[
 d_r(P_m)\in E_r^{p-r+1,m-1}.
\]
For $2\le r\le p$, the target filtration degree lies strictly between
$0$ and $p$, where $E_2$ has no term of positive homological degree.  For
$r=p+1$, the target has filtration degree zero and homological degree
$m-1>0$, so it is again zero.  For $r>p+1$, the target filtration degree is
negative.  Thus $d_r$ vanishes on every generator.  Since it is a
derivation and $E_r$ is generated by these classes, it vanishes identically.
Hence $E_{r+1}=E_r=E_2$, which proves the assertion.
\end{proof}

For every $n>0$, degeneration gives
\[
 E_\infty^{s,n}=0\qquad(0\le s<p).
\]
Since every positive-degree generator has diagonal degree $p$,
\[
 E_\infty^{p,m}=P_m.
\]
Consequently,
\begin{equation}\label[equation]{eq:canonical-primitive-lift}
 F_{p-1}H_m(D_\bullet)=0,
 \qquad
 F_pH_m(D_\bullet)\cong P_m.
\end{equation}
Set
\[
 \widetilde P_m:=F_pH_m(D_\bullet).
\]
Then $\widetilde P_m\ne0$ exactly when $M_m\ne0$, and no choice of a
splitting or lift is involved.

\begin{lemma}\label[lemma]{lem:Ptilde-primitive}
The subobject $\widetilde P_m$ is primitive in the graded Hopf algebra
$H_\bullet(D_\bullet)$.
\end{lemma}

\begin{proof}
One has $H_0(D_\bullet)=\one$, and every positive homology group begins in
filtration degree at least $p$.  Hence the reduced coproduct satisfies
\[
 \overline\Delta(\widetilde P_m)
 \subseteq
 \bigoplus_{\substack{a+b=m\\a,b>0}}
 H_a(D_\bullet)\otimes H_b(D_\bullet),
\]
whose right-hand side begins in tensor-product filtration degree $2p$.
Filteredness of the coproduct places the left-hand side in filtration degree
at most $p$.  Therefore it is zero.
\end{proof}

\subsection{Averaging and the antipode}

\begin{lemma}\label[lemma]{lem:antipode-on-dual-de-Rham}
The antipode of $H_\bullet(D_\bullet)$ acts on $H_n(D_\bullet)$ by
$(-1)^n$.
\end{lemma}

\begin{proof}
The antipode of $D_\bullet=\Omega^\bullet(G)^*$ is dual to pullback by
inversion
\[
 \iota:G\longrightarrow G,
 \qquad g\longmapsto g^{-1}.
\]
Cartan's formula shows that every infinitesimal left- or right-translation
operator on $\Omega^\bullet(G)$ is chain homotopic to zero.  Thus the left
and right actions of $\operatorname{Lie}(G)=\g$ on
$H^\bullet_{\mathrm{dR}}(G)$ vanish.  Since $U(\g)$ is generated by $\g$,
both $G$-actions on de Rham cohomology are trivial.

The group scheme $G$ is linearly reductive, so taking invariants is exact.
As in \cite[Proposition~2.8]{EtingofHu}, averaging first under left
translations and then under right translations
shows that every de Rham cohomology class has a bi-invariant representative.
If $\omega$ is a bi-invariant $n$-form, then $\iota^*\omega$ is determined
by its value at the identity.  Since
\[
 d\iota_e=-\id_\g,
\]
one has $\iota^*\omega=(-1)^n\omega$.  Thus inversion acts on
$H^n_{\mathrm{dR}}(G)$ by $(-1)^n$, and duality gives the asserted action of
the antipode on $H_n(D_\bullet)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:linearly-reductive-positive}]
The antipode acts as $-\id$ on every primitive subobject of a Hopf algebra.
By \cref{lem:Ptilde-primitive}, this applies to every nonzero
$\widetilde P_m$.  On the other hand,
\cref{lem:antipode-on-dual-de-Rham} shows that the antipode acts on it by
$(-1)^m$.  Hence
\[
 (-1)^m=-1.
\]
Since $p\ne2$, this forces $m$ to be odd.  Therefore $M_m=0$ for every even
$m$, and \eqref{eq:linearly-reductive-decomposition} gives
$\g\in\Verplus$.
\end{proof}

\begin{remark}\label[remark]{rem:finiteness-does-not-detect-parity}
Finiteness of $H_\bullet(D_\bullet)$ alone does not exclude even $m$.  If
$m$ is even, then $P_m\cong M_m^{(1)}\otimes\eps$; since $\eps$ is the odd
invertible object, the corresponding symmetric algebra is an exterior
algebra and is finite.  Triviality of the translation action of $G$ only
says that these homology objects are trivial $G$-modules; it does not force
their underlying objects in $\Verp$ to be sums of $\one$.  In particular,
$\eps$ with trivial $G$-action is still possible.  The canonical $L_3$-action
is likewise trivial on both $\one$ and $\eps$.  The inversion--antipode
comparison is therefore the step that detects the homological parity of
$m$.
\end{remark}

\subsection{Cohomology and the canonical map from \texorpdfstring{$L_3$}{L3}}

For the rest of this section, let $\g$ be a linearly reductive Lie algebra
in $\Verp$.  By \cref{thm:linearly-reductive-positive}, it belongs to
$\Verplus$.  Put $\s:=L_3$, equipped with its nonzero Lie bracket.  Every
object of $\Verplus$ carries a canonical functorial $\s$-action, compatible
with tensor products; see \cite[Section~2]{EtingofHu}.  The only objects on
which this action is trivial are direct sums of $\one$.

Put $M_m=\Hom_{\Verplus}(L_m,\g)$ and define graded vector spaces
$E_\g,V_\g$ by
\[
 E_\g^m=M_m^{(1)},\qquad V_\g^m=(M_m^{(1)})^*
 \quad(3\le m\le p-2,\ m\text{ odd}),
\]
with all other components zero.  We place each multiplicity space and its dual in the same positive
degree $m$.
The Etingof--Hu theorem \cite[Theorem~1.1]{EtingofHu} gives, for every
finite-dimensional $\g$-module $V$,
\begin{equation}\label[equation]{eq:EH-cohomology}
 H^\bullet_{\CE}(\g,V)\cong\wedge^\bullet V_\g\otimes V^\g.
\end{equation}
Moreover, inclusion of invariant chains and cochains induces
\begin{equation}\label[equation]{eq:EH-invariants}
 (\wedge^\bullet\g)^\g\cong H_\bullet^{\CE}(\g)
       \cong\wedge^\bullet E_\g,\qquad
 (\wedge^\bullet\g^*)^\g\cong H^\bullet_{\CE}(\g)
       \cong\wedge^\bullet V_\g.
\end{equation}
The cited theorem is stated in $\Verplus$.  To obtain
\eqref{eq:EH-cohomology} for coefficients in $\Verp$, decompose
$V=V_+\oplus(\eps\otimes V_-)$ with $V_\pm\in\Verplus$.
Since $\g\in\Verplus$, its action preserves this decomposition.
Give $\eps$ the trivial $\g$-action and apply the theorem to $V_+$ and
$V_-$.  The Chevalley--Eilenberg complex commutes with these direct sums
and with tensoring by $\eps$.
The formulas are identities of internal objects.  External cohomology is
obtained by applying $\Hom_{\Verp}(\one,-)$, as in
\cite[Section~5]{Companion}.

In the terminology of \cite[Subsection~2.8]{Newton}, a Lie algebra equipped
with the map below is anchored; see also \cite[Proposition~2.10]{Newton} for the
canonical-action criterion.  The uniqueness statement is contained in
\cite[Proposition~2.11]{Newton}.

\begin{proposition}\label[proposition]{prop:canonical-s-map}
Let $\g$ be linearly reductive in $\Verp$.  There is a unique Lie algebra
morphism
\[
 \phi_{\g}:\s\longrightarrow\g
\]
whose adjoint action on $\g$ is the canonical $\s$-action.
\end{proposition}

\begin{proof}
The canonical action $\s\otimes\g\to\g$ is by derivations because it
is compatible with tensor products and the bracket is a morphism in $\Verp$.  By adjunction,
it is an external Chevalley--Eilenberg $1$-cocycle with coefficients
in $\g\otimes\s^*$.  Here $\g$ acts adjointly on the first factor and
trivially on $\s^*$; this is a coefficient module in the full module
category, not an anchored module.  Linear reductivity splits the
extension defined by this cocycle, as in the proof of
\cite[Corollary~5.2]{Companion}.  Thus the cocycle is a coboundary.
By adjunction the corresponding morphism $\one\to\g\otimes\s^*$ is
a map $\phi:\s\to\g$, and the canonical action is $\ad\circ\phi$.

The defect
\[
 \phi\circ[\ ,\ ]_{\s}
 -[\ ,\ ]_{\g}\circ(\phi\otimes\phi)
 :\wedge^2\s\cong\s\longrightarrow\g
\]
takes values in the center of $\g$.  The center is zero by
\cref{lem:no-abelian-linearly-reductive}, so $\phi$ is a Lie algebra
morphism.  Two choices differ by a map to the center, which also proves
uniqueness.
\end{proof}

For a morphism $f:\aLie\to\bLie$ of linearly reductive Lie algebras, let
\[
 f_{\s}:\Hom_{\Verplus}(\s,\aLie)
 \longrightarrow\Hom_{\Verplus}(\s,\bLie),
 \qquad u\longmapsto f\circ u.
\]

\begin{lemma}\label[lemma]{lem:H3-naturality}
Under the canonical identifications
\[
 H^3_{\CE}(\mathfrak c,k)
 \cong\Hom_{\Verplus}(\s,\mathfrak c)^{(1)*},
 \qquad \mathfrak c\in\{\aLie,\bLie\},
\]
the pullback $f^*$ is the dual of $f_{\s}^{(1)}$.
\end{lemma}

\begin{proof}
The quantized Koszul complex used to prove
\eqref{eq:EH-cohomology} is functorial in the Lie algebra.  In bidegree
$(p,3)$, the induced map on Koszul homology is $f_{\s}^{(1)}$.  The primitive
lift from this homology group to Chevalley--Eilenberg homology is also
functorial.  Dualizing gives the statement.  More precisely, the map in
bidegree $(p,3)$ is described in \cite[Proposition~3.1]{EtingofHu};
degeneration and the functorial primitive lifts are given by
\cite[Proposition~3.3, Lemma~3.4, and Proposition~3.5]{EtingofHu}.
\end{proof}

\subsection{The Cartan--Koszul map}

For a Lie algebra $\aLie$ in $\Verplus$, define
\begin{equation}\label[equation]{eq:cartan-koszul-map}
 \operatorname{CK}_{\aLie}:
 (S^2\aLie^*)^{\aLie}
 \longrightarrow
 (\Lambda^3\aLie^*)^{\aLie},
 \qquad
 B\longmapsto\omega_B,
\end{equation}
where, schematically,
\[
 \omega_B(x,y,z)=B(x,[y,z]).
\]

\begin{lemma}\label[lemma]{lem:cartan-koszul-isomorphism}
Let $\aLie$ be perfect.  Assume that
\[
 H^2_{\CE}(\aLie,\aLie^*)=0
\]
and that the natural map
\[
 (\Lambda^3\aLie^*)^{\aLie}
 \longrightarrow H^3_{\CE}(\aLie,k)
\]
is injective.  Then $\operatorname{CK}_{\aLie}$ is an isomorphism.
\end{lemma}

\begin{proof}
If $\omega_B=0$, then $B(x,[y,z])=0$.  Since $\aLie$ is perfect, $B=0$.
Thus the map is injective.

Let $\omega\in(\Lambda^3\aLie^*)^{\aLie}$.  Define
$c_\omega:\wedge^2\aLie\to\aLie^*$ schematically by
$c_\omega(x,y)(z)=\omega(x,y,z)$.  Invariance of $\omega$ and the Jacobi
identity imply that $c_\omega$ is a $2$-cocycle.  Hence
$c_\omega=d_{\CE}\beta$ for some $\beta:\aLie\to\aLie^*$.  Write
$b(x,y)=\beta(x)(y)=s(x,y)+a(x,y)$, with $s$ symmetric and $a$ alternating.
The identity $c_\omega=d_{\CE}\beta$ is
\[
 \omega(x,y,z)
 =-b(y,[x,z])+b(x,[y,z])-b([x,y],z).
\]
Adding this formula to the formula with $y$ and $z$ interchanged shows that
$s$ is invariant.  Substitution then gives
\[
 \omega-\omega_s=d_{\CE}a.
\]
The left side is an invariant three-form with zero cohomology class.  The
assumed injectivity gives $\omega=\omega_s$.  Thus
$\operatorname{CK}_{\aLie}$ is surjective.
\end{proof}

Let $B_{\s}$ be the Killing form of $\s$.  The Lie algebra $\s$ is the
semisimplification of the ordinary Lie algebra $\mathfrak{sl}_2$ with its
regular unipotent action.  Since $\mathfrak{sl}_2$ is strongly semisimple for
$p\ge5$, \cite[Proposition~4.11]{Companion} shows that $\s$ is
strongly semisimple.  Thus $B_{\s}$ is nondegenerate.  Rescaling the nonzero
bracket rescales $B_{\s}$ by a nonzero square.

\begin{proposition}\label[proposition]{prop:simple-linearly-reductive-quadratic}
Let $\g$ be a simple linearly reductive Lie algebra in $\Verp$.  Then
$\phi_{\g}\ne0$,
\[
 \dim_k\Hom_{\Verplus}(\s,\g)=1,
\]
and there is a unique invariant form $B_{\g}$ on $\g$ such that
\begin{equation}\label[equation]{eq:normalized-form}
 \phi_{\g}^*B_{\g}=B_{\s}.
\end{equation}
The form $B_{\g}$ is symmetric and nondegenerate.  Thus $\g$ is quadratic.
\end{proposition}

\begin{proof}
If $\phi_{\g}=0$, then the canonical $\s$-action on $\g$ is trivial.  The
underlying object of $\g$ would then be a direct sum of copies of $\one$,
contrary to \cref{prop:linearly-reductive-invariantless}.  Hence
$\phi_{\g}\ne0$.

The simple Lie algebra $\g$ is perfect.  Formula
\eqref{eq:EH-cohomology} gives $H^2_{\CE}(\g,\g^*)=0$.  By
\cref{lem:exterior-comparison-Verp}, the natural map
$\wedge^3\g^*\to\Lambda^3\g^*$ is an isomorphism, so
\eqref{eq:EH-invariants} identifies invariant divided three-forms with
$H^3_{\CE}(\g,k)$.  Thus \cref{lem:cartan-koszul-isomorphism} applies.

By \cref{lem:H3-naturality}, pullback along $\phi_{\g}$ in degree three is
dual to
\[
 \Hom_{\Verplus}(\s,\s)^{(1)}
 \longrightarrow\Hom_{\Verplus}(\s,\g)^{(1)},
 \qquad u\longmapsto\phi_{\g}\circ u.
\]
This map sends $\id_{\s}$ to the nonzero morphism $\phi_{\g}$.  Hence
\[
 \phi_{\g}^*:H^3_{\CE}(\g,k)\longrightarrow H^3_{\CE}(\s,k)
\]
is nonzero and therefore surjective.  Choose a class mapping to the Cartan
class of $B_{\s}$.  The Cartan--Koszul isomorphism and its naturality give an
invariant symmetric form $B_{\g}$ whose pullback has the same Cartan
three-form as $B_{\s}$.  Since $\s$ is perfect, the Cartan--Koszul map for
$\s$ is injective.  Hence $B_{\g}$ satisfies
\eqref{eq:normalized-form}.

The radical of $B_{\g}$ is an ideal.  It is not all of $\g$, because its
pullback is nonzero.  Simplicity gives a zero radical.  Schur's lemma shows
that the space of invariant forms on $\g$ is one-dimensional, so the
normalization makes $B_{\g}$ unique.  In particular,
$\dim_k\Hom_{\Rep(\g)}(\g,\g^*)=1$.
The Cartan--Koszul isomorphism and \eqref{eq:EH-invariants} identify
$(S^2\g^*)^\g$ with the classical object
$H^3_{\CE}(\g,k)=\Hom_{\Verplus}(\s,\g)^{(1)*}\otimes\one$.
Taking multiplicities of $\one$, rather than categorical dimensions,
gives
\[
 1=\dim_k\Hom_{\Verp}\bigl(\one,(S^2\g^*)^\g\bigr)
   =\dim_k\Hom_{\Verplus}(\s,\g),
\]
as required.
\end{proof}

\begin{theorem}\label[theorem]{thm:linearly-reductive-killing}
Every linearly reductive Lie algebra in $\Verp$ is strongly semisimple.
\end{theorem}

\begin{proof}
By \cref{thm:linearly-reductive-positive}, $\g$ belongs to $\Verplus$.
The adjoint $\g$-module is semisimple.  Its simple summands are ideals, and
distinct summands commute.  An abelian summand would be an abelian Lie
subalgebra, which is impossible by
\cref{lem:no-abelian-linearly-reductive}.  Thus every summand is a
nonabelian simple ideal.  The Killing form is their orthogonal direct sum,
so it is enough to treat simple $\g$.

Let $B=B_{\g}$ be the quadratic form from
\cref{prop:simple-linearly-reductive-quadratic}.  By Schur's lemma,
\[
 K_{\g}=cB
\]
for some $c\in k$.  The Cartan three-form
$\omega_B(x,y,z)=B(x,[y,z])$ is nonzero, because its pullback along
$\phi_{\g}$ is the Cartan three-form of $B_{\s}$.

Use $B$ to identify $\omega_B$ with an invariant tensor
$\psi_B:\one\to\Lambda^3\g$.  By
\cref{lem:exterior-comparison-Verp}, we also view it as a tensor in
$\wedge^3\g$.  By \eqref{eq:EH-invariants} and
\cref{prop:simple-linearly-reductive-quadratic}, the trivial $\g$-module occurs
with multiplicity one in $\wedge^3\g$.  The pairing induced by $B$ between
$\wedge^3\g$ and $\Lambda^3\g$ is nondegenerate and invariant.  Since the
category of $\g$-modules is semisimple, its restriction to the unique
trivial summand is nondegenerate.  Therefore the full contraction
\[
 \Theta_B
 :=\operatorname{contr}_{B^{-1}}^{\otimes3}
 (\omega_B\otimes\omega_B)
\]
is nonzero.

Use the full contraction of alternating tensors, without dividing by
$3!$.  In schematic index notation, write
$f_{abc}=B([e_a,e_b],e_c)$ and raise indices with $B^{-1}$.
Invariance makes $f_{abc}$ alternating.  The tensor-contraction identity
\[
 B^{ab}K_{ab}=B^{ab}f_{ad}{}^c f_{bc}{}^d=-f_{abc}f^{abc}
\]
therefore gives
\begin{equation}\label[equation]{eq:theta-killing-contraction}
 \Theta_B=-\operatorname{contr}_{B^{-1}}(K_\g)
          =-c\,\dim(\g).
\end{equation}
Since $\Theta_B\ne0$, we have $c\ne0$.  Thus $\g$ is strongly
semisimple.  Using the normalized exterior pairing multiplies the
contraction by an invertible scalar and gives the same conclusion.
\end{proof}

\begin{corollary}\label[corollary]{cor:linearly-reductive-consequences}
Every linearly reductive Lie algebra $\g$ in $\Verp$ is semisimple and
satisfies
\[
 \ad:\g\xrightarrow{\sim}\Der(\g).
\]
\end{corollary}

\begin{proof}
Apply \cite[Theorem~4.10 and Theorem~4.12]{Companion} to
\cref{thm:linearly-reductive-killing}.
\end{proof}

\section{Multiplicity bounds and small-characteristic classification}
\label{sec:multiplicity-classification}

We prove general multiplicity inequalities and classify linearly
reductive Lie algebras in characteristics $5,7,11,13$.
First we give bounds from the bracket of a single simple subobject and
a characteristic-zero lifting theorem. For the small-prime classification
we restrict to anchored subalgebras and use their representation categories.

\subsection{Set-up and structural input}

Fix a nonzero simple linearly reductive Lie algebra $\g$ in $\Verp$.
By \cref{thm:linearly-reductive-positive,prop:simple-linearly-reductive-quadratic},
we may write
\begin{equation}\label[equation]{eq:decomposition}
 \g=\bigoplus_{\substack{3\le i\le p-2\\ i\ \mathrm{odd}}}
       M_i\otimes L_i,\qquad m_i=\dim_kM_i,\qquad m_3=1.
\end{equation}
We fix its canonical anchor and normalized invariant form.
Every Lie subalgebra is linearly reductive and no nonzero abelian
subalgebra exists, by
\cref{lem:linearly-reductive-subalgebras,lem:no-abelian-linearly-reductive}.
These hypotheses remain in force throughout this section.

We use $\operatorname{Lie}_p(G)$ for principal restriction and
semisimplification, as in the introduction.  The principal examples used
below are linearly reductive for \emph{all} representations in
$\Verplus$ by \cite[Section~4]{EtingofHu}, and hence also in $\Verp$
by parity decomposition.  Separately, their anchored representation
categories are identified by \cite[Proposition~3.3.9]{CEN}.
The group notation records the Lie type; we use the adjoint form for this
anchored-category equivalence.

\subsection{General quadratic-channel bounds}

For an odd integer $i$, $3\leq i\leq p-2$, put
\begin{equation}\label[equation]{eq:di-Ai}
 d_i:=\min(2i-1,2p-2i-1),
 \qquad
 \mathcal A_i:=
 \{j:3\leq j\leq d_i,\ j\equiv3\pmod4\}.
\end{equation}

\begin{lemma}[Alternating channels]\label[lemma]{lem:alternating-channels}
One has
\begin{equation}\label[equation]{eq:wedge-square}
 \wedge^2L_i\cong\bigoplus_{j\in\mathcal A_i}L_j,
\end{equation}
and every summand occurs with multiplicity one.
\end{lemma}

\begin{proof}
The fusion rule gives
\[
 L_i\otimes L_i\cong
 \bigoplus_{\substack{1\leq j\leq d_i\\j\ \mathrm{odd}}}L_j.
\]
On the $L_j$-channel the symmetry acts by
\[
 (-1)^{(2(i-1)-(j-1))/2}=(-1)^{i-(j+1)/2};
\]
see \cite[Equation~(1.1)]{Newton}.  Since $i$ is odd, this sign is $-1$
exactly for $j\equiv3\pmod4$.
\end{proof}

Fix $i$ and choose nonzero channel maps
$\mu_{ij}:\wedge^2L_i\to L_j$ for $j\in\mathcal A_i$.  The restriction of
the bracket to a single multiplicity vector has the form
\begin{equation}\label[equation]{eq:diagonal-bracket}
 [v\otimes x,v\otimes y]
 =\sum_{j\in\mathcal A_i}q_{ij}(v,v)\otimes\mu_{ij}(x,y),
\end{equation}
where
\[
 q_{ij}:S^2M_i\longrightarrow M_j
\]
is symmetric.  Put
\begin{equation}\label[equation]{eq:qi}
 q_i:M_i\longrightarrow\bigoplus_{j\in\mathcal A_i}M_j,
 \qquad
 q_i(v):=(q_{ij}(v,v))_{j\in\mathcal A_i}.
\end{equation}
The $L_3$-component
\[
 Q_i:=q_{i3}:S^2M_i\longrightarrow M_3=k
\]
is nondegenerate.

Indeed, invariance identifies $B([v\otimes x,w\otimes y],z)$ with
$B(v\otimes x,[w\otimes y,z])$ for $z\in L_3$. The second expression
uses the nonzero canonical action of $L_3$ on $L_i$. By multiplicity one
in both channels this identifies $Q_i$, up to a nonzero scalar, with
the form on $M_i$ induced by $B$.

\begin{theorem}[Quadratic-channel bound]\label[theorem]{thm:quadratic-channel}
For every odd $i$, $3\leq i\leq p-2$,
\begin{equation}\label[equation]{eq:main-bound}
 \boxed{
 m_i\leq\sum_{j\in\mathcal A_i}m_j
 =1+\sum_{\substack{7\leq j\leq d_i\\j\equiv3\pmod4}}m_j.}
\end{equation}
\end{theorem}

\begin{proof}
If $0\ne v\in M_i$ and $q_i(v)=0$, then the copy
$k v\otimes L_i$ has zero self-bracket, hence is a nonzero abelian Lie
subalgebra of $\g$.  This is impossible.  Thus $q_i^{-1}(0)=\{0\}$.  If a
homogeneous polynomial map $V\to W$ has only the origin in its zero fiber,
Krull's height theorem gives $\dim V\leq\dim W$.  Applying this to
\eqref{eq:qi} proves the result.
\end{proof}

\begin{corollary}\label[corollary]{cor:top-bound}
One has
\[
 \boxed{m_{p-2}\leq1.}
\]
More generally, if $m_j=0$ for every
$j\in\mathcal A_i\setminus\{3\}$, then $m_i\leq1$.
\end{corollary}

\begin{proof}
For $i=p-2$, one has $d_i=3$ and $\mathcal A_i=\{3\}$.
\end{proof}

For odd $i>3$ there is a useful refinement.  Remove the $L_3$-coordinate and set
\[
 q_i':M_i\longrightarrow
 \bigoplus_{j\in\mathcal A_i\setminus\{3\}}M_j.
\]
If $q_i'(v)=0$ for $v\ne0$, then either $Q_i(v)=0$, giving an abelian copy
of $L_i$, or $Q_i(v)\ne0$, in which case
\[
 L_3\oplus(k v\otimes L_i)
\]
is a simple anchored Lie subalgebra.  Newton's rank-two classification
therefore gives the following statement.

\begin{proposition}[Rank-two refinement]\label[proposition]{prop:rank-two-refinement}
Let $i$ be odd with $5\le i\le p-2$.  Suppose that $L_3\oplus L_i$
is not one of the simple anchored rank-two
objects in Newton's list.  Then
\begin{equation}\label[equation]{eq:refined-bound}
 \boxed{
 m_i\leq
 \sum_{j\in\mathcal A_i\setminus\{3\}}m_j.}
\end{equation}
\end{proposition}

For $i=5$, the alternating channels are $L_3$ and, when $p\geq11$, $L_7$.
Thus
\begin{equation}\label[equation]{eq:m5-bound}
 \boxed{
 m_5\leq
 \begin{cases}
  1,&p=7,\\
  1+m_7,&p\geq11.
 \end{cases}}
\end{equation}
More is true in the equality case.

\begin{proposition}[The equality case for $m_5$]\label[proposition]{prop:m5-equality}
Assume $p\geq11$.  If
\[
 m_5=m_7+1,
\]
then $\g$ contains an anchored subalgebra
\[
 \operatorname{Lie}_p(SL_3)=L_3\oplus L_5.
\]
If $\g$ contains no such subalgebra, then $m_5\leq m_7$.
\end{proposition}

\begin{proof}
Write the diagonal self-bracket on $M_5\otimes L_5$ as
\[
 [v\otimes x,v\otimes y]
 =Q(v)\mu_{53}(x,y)+R(v)\otimes\mu_{57}(x,y),
\]
where $Q$ is nondegenerate and $R:M_5\to M_7$ is quadratic.  If
$m_5=m_7+1$, then the $m_7$ coordinates of $R$ have a common zero in
$\mathbb P(M_5)$ by Krull's height theorem.  Such a zero cannot lie on
$Q=0$, since that would give an abelian copy of $L_5$.  Hence it gives a
simple anchored subalgebra $L_3\oplus L_5$, which Newton identifies with
$\operatorname{Lie}_p(SL_3)$.  If no such subalgebra exists, the zero fiber of $R$ is
only the origin, so $m_5\leq m_7$.
\end{proof}

Finally, strong semisimplicity gives a useful necessary congruence.  For
the canonical action of $L_3$ on $L_i$,
\[
 \operatorname{tr}_{L_i}(\rho(x)\rho(y))
 =\frac{i(i^2-1)}{24}K_{L_3}(x,y).
\]
Since the restriction of $K_{\g}$ to the anchored $L_3$ is nonzero,
\begin{equation}\label[equation]{eq:Killing-congruence-general}
 \boxed{
 \sum_{\substack{3\leq i\leq p-2\\i\ \mathrm{odd}}}
 m_i\frac{i(i^2-1)}{24}\ne0\quad\text{in }\mathbb F_p.}
\end{equation}

\subsection{Lifting to characteristic zero}
\label{sec:ordinary-lift}

We classify a simple linearly reductive algebra $\g$ whenever the
splitting of its constituents at $p/2$ gives a Lie grading. In
particular, this settles the classification for every object supported
in the lower half of the alcove, with no multiplicity hypothesis.

Assume $p\ge7$. For each odd index in \eqref{eq:decomposition} set
\[
 a_i=\min(i,p-i)-1,\qquad
 e_i=\begin{cases}0&i<p/2,\\1&i>p/2.\end{cases}
\]
Thus $L_i=\eps^{e_i}\otimes L_{a_i+1}$ and $2a_i\le p-3$.
Let $D=\max_{m_i>0} a_i$ and $\ell(\g)=\sum_i m_i$.
Write $\g_0$ and $\g_1$ for the sums of the isotypic components with
$e_i=0$ and $e_i=1$, respectively. Both belong to $\Verplus$.
The additional hypothesis we shall use is
\begin{equation}\label[equation]{eq:fold-grading}
 [\g_u,\g_v]\subseteq\g_{u+v\bmod2}\qquad(u,v\in\{0,1\}).
\end{equation}
This is a condition on the bracket, distinct from the parity of $\Verp$.

\begin{theorem}\label[theorem]{thm:half-bound}
Let $\g$ be simple and linearly reductive. Assume \eqref{eq:fold-grading}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\g_1\ne0$, there is an integer $n\ge1$ with $4n-2\le(p-3)/2$
such that
\begin{equation}\label[equation]{eq:fold-orthogonal}
 \g\cong\mathfrak{so}(\one\oplus L_{p-2n})
 \cong\operatorname{Lie}_p(SO_{p-2n+1}).
\end{equation}
The lower-half constituents are $L_3,L_7,\ldots,L_{4n-1}$,
each once, and the sole upper-half constituent is $L_{p-2n}$, also once.
\item If $\g_1=0$, then $\g\cong\operatorname{Lie}_p(G)$ for a simple
group $G$ with Coxeter number $h_G$ satisfying $2h_G-2=D$.
In particular,
\begin{equation}\label[equation]{eq:half-length}
 \ell(\g)=\operatorname{rank}(G)\le D/2,\qquad m_i\le2
 \quad\text{for every }i.
\end{equation}
\end{enumerate}
Conversely, all the orthogonal models in \textup{(i)} and all principal
models with $2h_G-2\le(p-3)/2$ in \textup{(ii)} occur.
\end{theorem}

\begin{corollary}\label[corollary]{cor:ends-of-alcove}
If $3D<p-2$, condition \eqref{eq:fold-grading} holds automatically.
For every bracket satisfying \eqref{eq:fold-grading},
\[
 \ell(\g)\le\max\{2,\lfloor(p-3)/4\rfloor\},\qquad
 \operatorname{FPdim}(\g)\le
 \frac{\max\{2,\lfloor(p-3)/4\rfloor\}}{\sin(\pi/p)}.
\]
\end{corollary}
\begin{proof}
A bracket component violating \eqref{eq:fold-grading} requires
$L_{p-1-a_k}$ in $L_{a_i+1}\otimes L_{a_j+1}$.
By \eqref{eq:Verp-fusion} this implies $a_i+a_j+a_k\ge p-2$.
The length estimates follow from \cref{thm:half-bound}, using
$\ell(\g)=n+1$ in \textup{(i)} and $2D\le p-3$.
For $p\ge11$ the length bound is attained by
$\operatorname{Lie}_p(SL_{r+1})$, with $r=\lfloor(p-3)/4\rfloor$:
its largest constituent is $L_{2r+1}$. At $p=7$ the upper-half example
in \eqref{eq:fold-orthogonal} has length two.
The Frobenius--Perron dimension of $L_i$ is
$\sin(\pi i/p)/\sin(\pi/p)$.
\end{proof}

\subsubsection{The lifting argument}
Put $R=W(k)$ and $V_a=\Sym^a(R^2)$. Write $\Pi$ for the odd
superline. Work on the fixed $SL_2$-supermodule
\[
 A_R=\bigoplus_i R^{m_i}\otimes\Pi^{e_i}V_{a_i}.
\]
On reduction, the symmetric functor $F$ on tilting $SL_2$-supermodules
semisimplifies the $SL_2$-factor and sends $\Pi$ to $\eps$.
Thus $F(A_k)=\g$ as an object.

Two facts about cochains explain the choice of $a_i$.
Every $V_a\otimes V_b$ in $A_R^{\otimes2}$ splits integrally by
Clebsch--Gordan, since $a+b\le p-3$. For example, the usual highest
weight vectors and the projections onto their strings involve only
factorials through $(a+b+1)!$, which is a unit in $R$.
Consequently all the even equivariant binary cochains reduce
surjectively onto the binary cochains in $\Verp$ respecting
\eqref{eq:fold-grading}. Indeed, on each parity-compatible triple the
ordinary and fusion Hom spaces agree. Also, $F$ is injective on
even equivariant maps $A_k^{\otimes3}\to A_k$. By rigidity these are
maps between tensor squares (with duals), all of whose simple summands
before applying $F$ have highest weight at most $p-3$. Each has
nonzero image. Maps on the two parity blocks remain distinguishable
by their source and target summands, even if some of their images are
isomorphic. These assertions pass to alternating cochains since $2$
and $3!$ are units.

Choose an equivariant skew lift $b$ of the bracket. Its reduction
satisfies ordinary super Jacobi by the injectivity just proved. Suppose
the Jacobiator $J_b$ is divisible by $p^r$, $r\ge1$. The reduction of
$p^{-r}J_b$ is a $3$-cocycle for the reduced bracket. Indeed,
$[b,J_b]=0$ for the insertion bracket on alternating cochains, by the
graded Jacobi identity (here $p>3$). Apply $F$ to this cocycle.
By \eqref{eq:EH-cohomology},
\[
 H^3_{\CE}(\g,\g)=0,
\]
since $\g^\g=0$. Taking external cochains is exact in $\Verp$.
The differential preserves the $\mathbb Z/2$-degree induced by
\eqref{eq:fold-grading}, so a primitive can be chosen in degree zero.
Lift that binary cochain over $R$. Subtracting $p^r$ times its lift,
with the sign fixed by the linearization of the Jacobiator, kills
$J_b$ modulo $p^{r+1}$: equality after $F$ suffices by ternary
injectivity. Completeness gives an $SL_2$-equivariant Lie superbracket
on $A_R$.

Its Killing form is perfect over $R$. In fact $F$ carries its reduction
to $K_{\g}$ and detects invertibility on $A_k\to A_k^*$, by the simple
decomposition above. Over an algebraic closure of $\operatorname{Frac}(R)$
the resulting Lie superalgebra $A$ is therefore a direct sum of simple
ideals, by \cite[Theorem~4.10]{Companion} in supervector spaces.
The connected group $SL_2$ preserves each ideal. Its differential acts
by inner derivations on each ideal, by \cite[Theorem~4.12]{Companion}.
The action on each is nontrivial, since $A$ contains no trivial
$SL_2$-constituent. Thus each ideal contains an even $V_2$. There is
only one, since $m_3=1$. This proves that $A$ is simple.

We record how to identify a reduction when a standard integral model
for this characteristic-zero pair is available. Suppose two
$SL_2$-equivariant brackets on sums of the above $R$-lattices become
equivariantly isomorphic in characteristic zero, and both special fibers
under $F$ contain no nonzero abelian subalgebra. Make a finite extension
of discrete valuation rings over which an isomorphism $f$ is defined,
and let $\pi$ be its uniformizer. If $f$ has a pole, let $t>0$ be
minimal with $u=\pi^t f$ integral. Then $u$ has nonzero reduction, and
\[
 [u(x),u(y)]=\pi^t u([x,y]).
\]
The reduction still has nonzero image under $F$ by faithfulness on the
simple summands of the underlying lattices. This image is abelian, a
contradiction. Applying the same argument to $f^{-1}$ proves that the
two reductions are isomorphic. We will use this observation with the
principal models, which are linearly reductive by
\cite[Section~4]{EtingofHu}.

\subsubsection{The possible characteristic-zero pairs}
First suppose $A$ is ordinary. In type $A$, write $A=\mathfrak{sl}(W)$.
The centralizer of $SL_2$ in $A$ is zero, so $W$ is irreducible.
For an orthogonal or symplectic $W$, decompose $W$ into $SL_2$-isotypic
summands with their induced forms. A symplectic multiplicity space has
a nonzero symplectic Lie algebra, and an orthogonal multiplicity space
of dimension at least two has a nonzero orthogonal Lie algebra.
Both contradict the zero centralizer. Thus the summands have multiplicity
one and are individually nondegenerate. Each nontrivial summand
contributes a copy of $V_2$ to $A$ by its infinitesimal action. Hence
$W$ is irreducible or, in the orthogonal case, the sum of an irreducible
and a trivial line. These are the principal embeddings in types
$A,B,C,D$. Their adjoint lengths are the ranks, at most $D/2$,
and each exponent has multiplicity at most two.

If $A$ has a nonzero odd part, use Kac's list of simple Lie
superalgebras with nondegenerate Killing form \cite[Section~2.3]{KacSuper}.
The even part cannot have a center: in the listed cases its center has
dimension at most one and would be fixed by $SL_2$. Each nonzero simple
factor of the even part must carry a nontrivial $SL_2$-action and hence
contributes an even $V_2$. The list leaves only
$\mathfrak{osp}(1|2n)$: type $A$ with nonzero Killing form has an even
center, the exceptional types with nonzero Killing form have several
even factors, and the orthosymplectic series with both an orthogonal
and a symplectic factor is excluded in the same way (an $\mathfrak{so}_2$
factor is central in the even part). Its even part is $\mathfrak{sp}_{2n}$,
so the preceding argument makes its natural module $V_{2n-1}$.
The standard integral model is the orthosymplectic algebra of the
superspace $\one\oplus\Pi V_{2n-1}$. Its even summand is
$\Sym^2 V_{2n-1}$, of largest weight $4n-2$.
Applying $F$ gives $\mathfrak{so}(\one\oplus L_{p-2n})$.
The natural module for $SO_{p-2n+1}$ restricts principally as a line
plus the $(p-2n)$-dimensional simple. The integral comparison proves
\eqref{eq:fold-orthogonal}.

For an ordinary principal pair the corresponding integral model is
the Chevalley algebra with its principal triple. To see that its
lattice has the required form, take $h=2\rho^\vee$, $e=\sum e_j$
and $f=\sum c_j f_j$, with $h=\sum c_j h_j$. The root-space grading
is integral and the generic weights lie in $[-D,D]$. The $SL_2$
Casimir, normalized to act on $V_a$ by $a(a+2)$, separates the
distinct highest weights modulo $p$: their differences factor as
$(a-b)(a+b+2)$ and $2D+2<p$. Its spectral projectors therefore
split the lattice. On each isotypic block, the raising and lowering
operators identify the weight lattices along the strings up to units,
by the usual $\mathfrak{sl}_2$ formulas. This gives copies of the
standard $V_a$ over $R$ and the integral $SL_2$-action. Its reduction
is the principal restriction used to define $\operatorname{Lie}_p(G)$
(the principal triple has regular $e$ and here $D=2h_G-2$, where
$h_G$ is the Coxeter number). The integral comparison now identifies
the brackets, including in the exceptional principal cases.

It remains to determine the ordinary exceptional pairs. Choose a dominant
diagonal element $h$ of the triple; its simple-root labels are even.
None exceeds two. Indeed, if $\alpha_j(h)>2$, both $e$ and $f$ belong
to the Levi obtained by deleting node $j$, since their weights are
$2$ and $-2$. The center of this Levi then centralizes the triple.
Hence $\alpha_j(h)=2s_j$ with $s_j\in\{0,1\}$. For $t\ge0$ put
\[
 b_t=\#\{\alpha=\textstyle\sum n_j\alpha_j\in\Phi^+:
                         \textstyle\sum n_js_j=t\}.
\]
If the rank is $r$, absence of $V_0$ and multiplicity one of $V_2$
give, respectively,
\begin{equation}\label[equation]{eq:diagram-test}
 r+2b_0=b_1,\qquad b_1-b_2=1.
\end{equation}
Each $V_{2t}$ for $t>0$ has multiplicity $b_t-b_{t+1}$.
The all-ones vector is principal. The remaining candidates are in
Table~\ref{tab:nonprincipal}. Here $d$ is the smallest index $i>3$
with $m_i>0$. These conditions on the $SL_2$-character precede the use of linear
reductivity that excludes the six rows.

\begin{table}[ht]
\centering
\caption{Nonprincipal exceptional diagrams surviving \eqref{eq:diagram-test}.}
\label{tab:nonprincipal}
\begin{tabular}{@{}lcrrrr@{}}
\toprule
Type & $s_1\cdots s_r$ & $D$ & $d$ & $\ell(\g)$ & $\max m_i$\\
\midrule
$F_4$ & 1011 &14&5&6&2\\
$E_6$ & 110111 &16&5&8&2\\
$E_7$ & 1101111 &26&7&9&2\\
$E_8$ & 10101010 &28&5&16&3\\
$E_8$ & 11010111 &38&7&12&2\\
$E_8$ & 11011111 &46&11&10&1\\
\bottomrule
\end{tabular}
\end{table}

Here is a direct verification of the table. For $E_r$ take the chain
$1,\ldots,r-1$ with node $r$ attached to node $3$. For $F_4$ take
the chain with Cartan entries $C_{23}=-2$, $C_{32}=-1$.
For $G_2$ take $C_{12}=-3$, $C_{21}=-1$. Start with the simple root
vectors in simple-root coordinates and close under
$x\mapsto x-(Cx)_j\alpha_j$ for every $j$. Retain the nonnegative
vectors. There are respectively $6,24,36,63,120$ of them in
$G_2,F_4,E_6,E_7,E_8$. For each binary vector $s$ count their dot
products with $s$, and retain the vectors satisfying
\eqref{eq:diagram-test}. In addition to the principal vector, the
numbers retained are $0,1,1,1,3$. The length is $r+2b_0$ and $D$ is
twice the largest dot product. For a principal exceptional diagram the length is the rank and all
exponents are distinct.

\subsubsection{Excluding the six nonprincipal diagrams}
Suppose that a row of Table~\ref{tab:nonprincipal} occurs.
Let $\mathfrak d=A_k$ be the ordinary Lie algebra obtained before
semisimplification. Its Killing form is nondegenerate by the lifting
argument. It is simple: its simple ideals are preserved by the
connected $SL_2$, and the differential acts nontrivially on each.
Indeed all constituents have highest weights strictly between zero
and $p$. The action is inner, so each ideal contains a $V_2$ and
there is only one such summand.

Here $p\ge2D+3\ge31$. Block's trace-form theorem
\cite[Corollary~6.1]{BlockTrace} implies that $\mathfrak d$ has classical
Lie type, including the exceptional Chevalley types, and excludes
$\mathfrak{psl}_n$ with $p\mid n$. Its dimension is the dimension of
its characteristic-zero lift. The dimensions $52,78,133,248$ therefore
leave, respectively,
\[
 F_4;\qquad E_6,B_6,C_6;\qquad E_7;\qquad E_8 .
\]
This follows from $\dim A_r=r(r+2)$, $\dim B_r=\dim C_r=r(2r+1)$,
and $\dim D_r=r(2r-1)$. Let $G$ be simply connected of the resulting
type. In every case $p$ is very good and $\mathfrak d=\operatorname{Lie}(G)$.
The given $SL_2$ acts through $G_{\mathrm{ad}}$. Indeed the latter
is a connected subgroup of $\operatorname{Aut}(\mathfrak d)$ with
Lie algebra $\ad(\mathfrak d)=\Der(\mathfrak d)$, so it is the full
reduced identity component.

Put $W=\wedge^d\mathfrak d$. We claim that the adjoint action defines
a split injection of $G$-modules
\begin{equation}\label[equation]{eq:exterior-injection}
 W\longrightarrow \mathfrak d^*\otimes W .
\end{equation}
Let $\theta$ be the highest root and $\beta$ the highest coroot.
In these types $\langle\theta,\beta\rangle=2$ and
$\langle\rho,\beta\rangle=h_G-1$. Since $\beta$ is dominant, every
dominant weight $\lambda$ in either module satisfies
\[
 \langle\lambda+\rho,\beta\rangle\le 2(d+1)+h_G-1<p .
\]
For the rows in the table the successive upper bounds are
$23,23,33,41,45,53$, all smaller than $2D+3$.
Thus the adjoint module and all dominant constituents of its tensor
powers through degree $d+1$ lie in the bottom alcove.
The adjoint is tilting, as are its tensor powers and their direct
summands. Since $d!$ is a unit, this applies to $W$ and
$\mathfrak d^*\otimes W$. Their simple summands have the ordinary
Weyl characters, with the same multiplicities as in characteristic
zero, by the bottom-alcove linkage principle. Moreover these simples
are $p$-restricted, so they remain simple on restriction to the
first Frobenius kernel, or equivalently to the restricted Lie algebra;
see \cite[Part~II, Chapters~3 and~6]{Jantzen}.

In characteristic zero the invariant alternating forms on a simple
Lie algebra form an exterior algebra with primitive degrees twice the
exponents plus one \cite{KostantPrincipal}. The second primitive degrees
for $F_4,E_6,B_6,C_6,E_7,E_8$ are $11,9,7,7,11,15$, respectively.
In every row the indicated $d$ lies strictly between three and that
second degree. Thus $W$ has no trivial constituent, and the preceding
paragraph gives $W^{\mathfrak d}=0$. This proves injectivity in
\eqref{eq:exterior-injection}. Its target is semisimple as a $G$-module,
so it splits $G$-equivariantly. The splitting is therefore
$SL_2$-equivariant and survives semisimplification. Now $F(W)=\wedge^d\g$,
and the kernel of the resulting map is $(\wedge^d\g)^\g$.
This contradicts \eqref{eq:EH-invariants}, since $m_d>0$.
Thus the exceptional lift too is principal. Conversely, the models
constructed above are linearly reductive by \cite[Section~4]{EtingofHu}.
Their given bounds put their constituents in exactly the stated halves
of the alcove, and the orthosymplectic model respects
\eqref{eq:fold-grading} by construction. This proves \cref{thm:half-bound}.

\subsubsection{The first constituent above the midpoint}
When $p\equiv1\pmod4$, the first odd index above $p/2$ is
$s=(p+1)/2$. One can allow this constituent without imposing the
grading \eqref{eq:fold-grading}.

\begin{proposition}\label[proposition]{prop:first-wall}
Assume $p\equiv1\pmod4$, $p\ge13$, and $m_i=0$ for $i>s$.
Write $\g=U\oplus(M\otimes L_s)$, where $U$ is the sum of the
lower-half components. Define $M'\subseteq M$ by
\[
 M'\otimes L_s=\operatorname{im}\bigl(\wedge^2U
             \xrightarrow{[\ ,\ ]}\g\longrightarrow M\otimes L_s\bigr).
\]
If $\dim(M/M')\le3$, then $\g$ is principal. In particular this
holds whenever $m_s\le3$. In this range
$\ell(\g)\le(p-1)/4$ and $m_i\le2$ for every $i$.
\end{proposition}

\begin{proof}
Use ordinary modules $V_{i-1}$ for every summand, including $V_t$ for
$L_s$, where $t=s-1=(p-1)/2$. Denote their sum over $R=W(k)$ by
$A_R$. Tensor squares now have highest weight at most $p-1$. They still
split integrally. Indeed the highest weights $a$ in each tensor product
have the same parity, and for two distinct such weights $a,b$ the
Casimir eigenvalues differ by $(a-b)(a+b+2)$, a unit: $a+b+2$ is even
and lies strictly between zero and $2p$. The weight-string argument
above gives the integral summands. Only $V_{p-1}$, the Steinberg
module, is killed by semisimplification. It occurs only in
$V_t\otimes V_t$, once, in the symmetric square. In particular invariant
trilinear forms on $\g$ lift over $R$; the target of a binary pairing
with a third factor has weight at most $t$.

Identify invariant four-linear forms with pairings of tensor squares.
On four copies of $V_t$ the kernel of semisimplification is a line
spanned by the pairing through $V_{p-1}$. This line is stable under
$S_4$ and the first transposition fixes it, so every permutation fixes
it. For any other four simple summands the kernel is zero. It follows
that the kernel on alternating scalar four-cochains on $A_k$ consists
of this fixed four-linear form times $\wedge^4 M^*$. In particular
every element of the kernel vanishes if any argument belongs to $U$
(where $U$ also denotes its ordinary lift on the special fiber).

Lift the invariant metric of $\g$ to an $SL_2$-invariant perfect
symmetric form on $A_R$. This can be done on each multiplicity space,
using the standard perfect pairing on $V_{i-1}$. Lift the Cartan
three-form to an invariant alternating three-form $\omega$. Raising
one index gives a skew bracket $b$ with invariant metric.
Its Jacobiator paired with a fourth argument is an alternating
four-form $K$. We use two identities valid for every $\omega$, even
before imposing Jacobi. One has $d_b K=0$, and the linearization of
$K$ on varying $\omega$ by a three-form $\eta$ is $d_b\eta$, up to
a common sign convention. Indeed on $\wedge^\bullet A_R^*$ take the
degree $-2$ Poisson bracket extending the inverse metric on linear
forms by the graded Leibniz rule. Then $K=\tfrac12\{\omega,\omega\}$
and $d_b=\{\omega,-\}$ with compatible signs. The two identities
follow from graded Jacobi and bilinearity.

If a four-form $T$ in the kernel above satisfies $d_bT=0$ on the
special fiber, evaluate this equation on two arguments from $U$ and
three from $M\otimes V_t$. Its sole surviving term is
$T(b(u,v),x,y,z)$. The $V_t$-isotypic image of $b(U,U)$ equals
$M'\otimes V_t$, since the tensor products of the two lower inputs
have highest weight strictly below the Steinberg weight.
Consequently the multiplicity tensor of $T$ belongs to
$\wedge^4(M/M')^*$. Our assumption forces $T=0$.

Apply this first to the reduction of $K$. It vanishes after
semisimplification by Jacobi in $\g$, so the ordinary reduced bracket
already satisfies Jacobi. If $K$ is divisible by $p^r$, the reduction
of $p^{-r}K$ is a closed scalar four-cochain. Its image after
semisimplification is exact since $H^4_{\CE}(\g,k)=0$ by
\eqref{eq:EH-cohomology}. Lift a three-cochain primitive and correct
$\omega$ by $p^r$ times this lift with the appropriate sign. The new
residual four-cochain is closed and belongs to the kernel, so the
preceding paragraph kills it. Induction gives an ordinary integral
Lie bracket.

The remainder of the proof of \cref{thm:half-bound}\textup{(ii)}
applies with the largest ordinary weight $D_0=\max_{m_i>0}(i-1)\le t$.
In the integral principal model the Casimir eigenvalues for distinct
even weights $a,b\le D_0$ are still distinct modulo $p$.
In the six exceptional rows the bottom-alcove bounds
$23,23,33,41,45,53$ are already strictly below $2D_0+1\le p$.
Thus the lift is principal and $\ell(\g)\le D_0/2$.
\end{proof}

\begin{example}
For $p=19$, if $\g$ is supported on $L_3,L_5,L_7,L_9$, the complete
list is $A_1,A_2,A_3,A_4,B_2$. Indeed $D\le8$, so the Coxeter number is at most five. The principal
exponents give exactly these five algebras, and their underlying
objects distinguish them. If upper-half constituents are allowed and
\eqref{eq:fold-grading} is imposed, the list gains precisely $D_8$
and $D_9$, with underlying objects $L_3\oplus L_7\oplus L_{15}$ and
$L_3\oplus L_{17}$, respectively.
\end{example}

\begin{remark}
Condition \eqref{eq:fold-grading} can fail even for a principal example.
At $p=13$, take $\mathfrak{sl}(L_4)=L_3\oplus L_5\oplus L_7$.
In the principal four-dimensional representation, $e^2$ and $e^3$ are
highest weight vectors in $L_5$ and $L_7$, respectively. For $[e,f]=h$
one has $[e^2,[f,e^2]]=8e^3\ne0$. Since the tensor square of the
five-dimensional $SL_2$-module has highest weight eight, this component
survives semisimplification. Thus the self-bracket of the lower-half
summand $L_5$ has a nonzero projection onto the upper-half summand $L_7$.
Newton's nonprincipal example $L_3\oplus L_{15}\oplus L_{27}$ at $p=29$
also violates \eqref{eq:fold-grading}, by \cref{thm:half-bound}:
there are two upper-half constituents. More generally, any example
outside the principal list must have a nonzero bracket component with
$e_i+e_j+e_k$ odd and $a_i+a_j+a_k\ge p-2$.
At the first index above the midpoint, \cref{prop:first-wall} shows
that a nonprincipal example supported through that index would require
at least four multiplicity directions modulo brackets of lower
constituents. Bounding the multiplicities for unrestricted support
remains open.
\end{remark}

\begin{proposition}\label[proposition]{prop:bounded-finite}
For fixed $p$ and $N$, there are finitely many isomorphism classes of
simple linearly reductive Lie algebras in $\Verp$ of length at most $N$.
Thus the existence of a bound depending only on $p$ is equivalent to
finiteness of the full simple list in that characteristic.
\end{proposition}
\begin{proof}
There are finitely many underlying objects $V$ of length at most $N$.
Fix one of them in $\Verplus$. The Jacobi equations cut out a scheme of
finite type in $\Hom(\wedge^2V,V)$. At a linearly reductive simple
bracket its tangent space consists of external adjoint $2$-cocycles.
The differential of the change-of-basis action of $\operatorname{Aut}(V)$
has image the $2$-coboundaries. They coincide by
\eqref{eq:EH-cohomology}, since the center vanishes. The group
$\operatorname{Aut}(V)$ is a product of general linear groups. Hence the
dimension of its orbit is at least the tangent-space dimension of the
bracket scheme and at most its local dimension. Equality follows, the
point is smooth, and its locally closed orbit is open in the unique
irreducible component through the point. Distinct such orbits require
distinct components. This proves finiteness. Conversely, for a finite
list one can take the largest length.
\end{proof}

\subsection{Classification in characteristics 5, 7, 11, and 13}
\label{sec:small-prime-classification}

We classify simple linearly reductive Lie algebras by restriction to small
anchored subalgebras.  Throughout the proof $p\ge7$ and $\g$ is simple
and linearly reductive.  The structural inputs are
\cref{prop:simple-linearly-reductive-quadratic,thm:linearly-reductive-killing,lem:linearly-reductive-subalgebras,lem:no-abelian-linearly-reductive}.
The case $p=5$ is included in the concluding classification.

\begin{theorem}\label[theorem]{top:thm:classification}
The simple linearly
reductive Lie algebras in $\Ver_{13}^{+}$ are exactly the following ten
pairwise nonisomorphic algebras:
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{c l l}
\toprule
Type & Lie algebra & Underlying object\\
\midrule
$A_1$ & $\operatorname{Lie}_{13}(SL_2)$ & $L_3$\\
$A_2$ & $\operatorname{Lie}_{13}(SL_3)$ & $L_3\oplus L_5$\\
$A_3$ & $\operatorname{Lie}_{13}(SL_4)$ & $L_3\oplus L_5\oplus L_7$\\
$A_4$ & $\operatorname{Lie}_{13}(SL_5)$ & $L_3\oplus L_5\oplus L_7\oplus L_9$\\
$A_5$ & $\operatorname{Lie}_{13}(SL_6)$ & $L_3\oplus L_5\oplus L_7\oplus L_9\oplus L_{11}$\\
$B_2$ & $\operatorname{Lie}_{13}(SO_5)$ & $L_3\oplus L_7$\\
$B_3$ & $\operatorname{Lie}_{13}(SO_7)$ & $L_3\oplus L_7\oplus L_{11}$\\
$D_4$ & $\operatorname{Lie}_{13}(SO_8)$ & $L_3\oplus2L_7\oplus L_{11}$\\
$D_5$ & $\operatorname{Lie}_{13}(SO_{10})$ & $L_3\oplus L_7\oplus L_9$\\
$D_6$ & $\operatorname{Lie}_{13}(SO_{12})$ & $L_3\oplus L_{11}$\\
\bottomrule
\end{tabular}
\end{center}
Consequently,
\begin{equation}\label[equation]{top:eq:p13-bounds}
 m_5\le1,\qquad m_7\le2,\qquad m_9\le1,\qquad m_{11}\le1.
\end{equation}
If $m_{11}=0$, then $m_7\le1$. If $m_{11}=1$, the only possibilities are
$D_6,B_3,D_4,A_5$. Equality $m_7=2$ occurs only for $D_4$.
Every finite-dimensional linearly reductive Lie algebra is a finite direct
sum of these simple factors, with uniquely determined multiplicities.
\end{theorem}

The $B_3$ entry is also $\operatorname{Lie}_{13}(Sp_6)$; these are isomorphic at
$p=13$, not two entries. This is recorded in
\cite[Proposition~4.3.2]{CEN} and in the discussion after Newton's
length-three theorem \cite[Section~5]{Newton}.
The existence and linear reductivity of the listed principal examples
follow from \cite[Section~4]{EtingofHu}.

The proof for $p=13$ divides according to the top constituent.
If $m_{11}=1$, the subalgebra $D_6=L_3\oplus L_{11}$ either equals
$\g$ or produces a $B_3$ subalgebra; this leaves four types.
If $m_{11}=0$, an $L_7$ constituent produces $B_2$; together with the
cases without $L_7$, this leaves six types.  The restriction tables below
supply the finite representation-theoretic input for both reductions.
The same tools then give shorter arguments for $p=7,11$.

\subsection{Subalgebras and elementary tools}

\begin{lemma}\label[lemma]{top:lem:subalg-simple}
Every nonzero Lie subalgebra of a simple linearly reductive $\g$ is simple
and contains the canonical copy of $L_3$. Its categorical dimension is
nonzero in $k$.
\end{lemma}
\begin{proof}
A subalgebra $\mathfrak a$ is linearly reductive, hence a direct sum of
simple ideals. Each ideal contains an $L_3$. Since $m_3(\g)=1$, there is
only one ideal. Its nonzero anchor has image the unique $L_3$ in $\g$.

The adjoint $\mathfrak a$-module is simple in the semisimple symmetric
category $\Rep(\mathfrak a)$. For a simple object $V$ in a semisimple
rigid symmetric category, the unit occurs once in $V\otimes V^*$.
Evaluation, after the symmetry, and coevaluation are nonzero maps to and
from that unique unit summand. Their composite, $\dim(V)$, is nonzero.
Apply this to the adjoint module.
\end{proof}

\begin{lemma}[The top subalgebra]\label[lemma]{top:lem:top}
Assume $p\ge7$.  One has $m_{p-2}\le1$. If $m_{p-2}=1$, then
\begin{equation}\label[equation]{top:eq:top-h}
 \mathfrak t_p:=L_3\oplus L_{p-2}\subseteq\g
\end{equation}
is an anchored simple subalgebra, and
\begin{equation}\label[equation]{top:eq:top-model}
 \mathfrak t_p\cong\mathfrak{so}(\one\oplus L_{p-2})
 \cong\operatorname{Lie}_p(SO_{p-1}).
\end{equation}
\end{lemma}
\begin{proof}
Since $\wedge^2L_{p-2}=L_3$, the bracket on a single multiplicity vector
is specified by a quadratic form on $M_{p-2}$, with values in
$M_3=k$. This form has no nonzero zero: a zero would give an abelian
copy of $L_{p-2}$. Over an algebraically closed field this implies
$\dim M_{p-2}\le1$.

If the multiplicity is one, the bracket of this copy with itself is
nonzero and has image $L_3$. Together with the anchor this gives
\eqref{top:eq:top-h}. Its bracket is unique up to rescaling $L_{p-2}$.
The displayed orthogonal algebra provides a model. Indeed, its underlying
object is
$\wedge^2(\one\oplus L_{p-2})=L_{p-2}\oplus L_3$.
The standard module of $SO_{p-1}$ restricts along a principal $SL_2$ as
$\one\oplus S^{p-3}(k^2)$, proving the last identification.
\end{proof}

\begin{remark}
Put $\varepsilon=L_{p-1}$. Since $L_{p-2}=\varepsilon\otimes L_2$,
the model is $\mathfrak{so}(\one\oplus\varepsilon\otimes L_2)$. This is the
$\mathfrak{osp}(1|2)$-type construction: its even $SL_2$-part is $L_3$
and its two-dimensional odd module is replaced by $\varepsilon\otimes L_2$.
The ordinary representation theory of $\mathfrak{osp}(1|2)$ should not
simply be substituted for its representation theory here. We use the
precise anchored category in \eqref{top:eq:restriction-equivalence} below.
\end{remark}

In the next two lemmas, constituents and multiplicities refer to the
semisimple category $\Rep^{\mathrm{anch}}_{\Verplus}(\h)$, not to
simple objects $L_i$ of the ambient Verlinde category.  The adjoint
$\h$-module occurs exactly once in $\g$: another copy would contain
another $L_3$.

\begin{lemma}[Extracting a subalgebra]\label[lemma]{top:lem:extract}
Let $\h\subseteq\g$ be simple and anchored, and let $E$ be a simple
anchored $\h$-module occurring in $\g/\h$. Suppose that every simple
constituent of $\wedge^2E$ which occurs in $\g$ is $\h$ or $E$, and
that $E$ occurs at most once in $\wedge^2E$. Then $\g$ contains a
subalgebra with underlying $\h$-module $\h\oplus E$.
\end{lemma}
\begin{proof}
Write the $E$-isotypic component as $Y\otimes E$. The $E$-valued part
of the bracket on one copy $k y\otimes E$ is $y^2\otimes\mu$ for a
commutative product on $Y$ and a fixed alternating map
$\mu:\wedge^2E\to E$. If this map is absent, take the product to be
zero. Choose an eigenline by \cref{top:lem:eigenline}. The hypotheses imply
that $\h\oplus(k y\otimes E)$ is closed under the bracket.
It is simple by \cref{top:lem:subalg-simple}.
\end{proof}

\begin{lemma}[A single alternating channel]\label[lemma]{top:lem:one-channel}
Let $\h\subseteq\g$ be a simple anchored subalgebra, and let
$E\not\cong\h$ be a simple anchored $\h$-module.  Suppose that the only
constituent of $\wedge^2E$ occurring in $\g$ is the adjoint module
$\h$, with multiplicity one in $\wedge^2E$.  Then $E$ occurs at most
once in $\g$.  If it occurs, $\h\oplus E$ is a simple subalgebra.
\end{lemma}

\begin{proof}
For a multiplicity vector $y$, its self-bracket is $q(y,y)\mu$, with
$q$ scalar-valued and $\mu:\wedge^2E\to\h$ fixed. A nonzero zero
of $q$ would give an abelian subalgebra. Hence the multiplicity is at
most one. The resulting $\h\oplus E$ is closed and is simple by
\cref{top:lem:subalg-simple}.
\end{proof}

\begin{remark}\label[remark]{top:rem:unique-extension}
If $\wedge^2E$ has one adjoint constituent and no $E$-constituent, then
any bracket on $\h\oplus E$ with its fixed $\h$-action has
$[E,E]=c\mu$. For a simple extension $c\ne0$. Rescaling $E$ normalizes
$c$, so there is at most one such simple extension up to isomorphism.
We will identify several extensions by the usual matrix models.
\end{remark}

\subsubsection{Producing a \texorpdfstring{$B_2$}{B2} subalgebra}

\begin{lemma}\label[lemma]{top:lem:B2}
Let $p\ge11$.  If $m_7>0$ and the $L_{11}$-component of the diagonal
$L_7$ self-bracket is zero, then $\g$ contains an anchored
$\operatorname{Lie}_p(SO_5)=L_3\oplus L_7$.
In particular this holds for $p=11$, and whenever $m_{11}=0$.
\end{lemma}
\begin{proof}
On a single multiplicity vector the bracket has the form
\[
 [x\otimes u,x\otimes v]
 =q(x,x)\nu(u,v)+x^2\otimes\mu(u,v).
\]
The $L_7$-valued coefficient defines a commutative product on $M_7$.
By \cref{top:lem:eigenline}, some nonzero $x$ satisfies $x^2\in kx$.
Then $L_3\oplus(kx\otimes L_7)$ is closed under brackets.
It is simple by \cref{top:lem:subalg-simple}, and Newton's length-two
classification identifies it with $\operatorname{Lie}_p(SO_5)$.
Neither a multiplicity bound nor a cubic identity is needed here.
\end{proof}

\subsection{The required restriction calculations}\label{top:sec:tables}

For an adjoint group $G$ with Coxeter number less than $p$, let
$\h=\operatorname{Lie}_p(G)$. Principal restriction gives
\begin{equation}\label[equation]{top:eq:restriction-equivalence}
 \Rep^{\mathrm{anch}}_{\Ver_p^+}(\h)\simeq\Ver_p(G)
\end{equation}
by \cite[Proposition~3.3.9]{CEN}. If $\h\subseteq\g$, the adjoint
representation splits as $\g=\h\oplus M$.
 No simple constituent of
$M$ can contain $L_1$ or $L_3$ in its underlying object. The first is
excluded by invariantlessness; the second is already used by $\h$.
We list precisely the simple modules satisfying this condition.

For a bottom-alcove dominant weight $\lambda$, let $L(\lambda)$
denote the corresponding simple object in the indicated adjoint-group
Verlinde category.  An underline denotes its image under principal
restriction to $\Verplus$.  Thus $L(\lambda)$ and the ambient simples
$L_i$ belong to different categories.
Highest weights use Bourbaki numbering. In type $B_r$, $\varpi_1$ is
the vector weight; in type $D_r$, $\varpi_{r-1},\varpi_r$ are the
spinor weights. All modules below belong to the adjoint weight lattice.

\begin{proposition}[Restriction data]\label[proposition]{top:prop:restriction-data}
The following lists and identities hold in the indicated anchored
representation categories.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The tables in \cref{top:subsec:D5-data,top:subsec:D6-data}
are the complete lists of simple modules for the top subalgebras at
$p=11$ and $p=13$, respectively, with their principal restrictions.
Their exterior-square identities are
\eqref{top:eq:D5-exterior}, \eqref{top:eq:D6-W}, and
\eqref{top:eq:D6-V}.
\item The $B_2$ and $B_3$ lists in \cref{top:subsec:B-data} contain
exactly the simple modules whose underlying objects contain neither
$L_1$ nor $L_3$.  Their indicated exterior squares are
\eqref{top:eq:B2-exterior} and \eqref{top:eq:B3-exterior}.
\item The lists for $A_3,A_4,D_4$ in
\cref{top:subsec:saturation-data} contain exactly the simple modules
whose underlying objects contain neither $L_1$ nor $L_3$.
The indicated duality in the $A_3$, $p=11$ case holds.
\end{enumerate}
The alcove sizes and underlying multiplicities recorded below are part
of these statements.  The verification is given in
\cref{top:subsec:verification}.
\end{proposition}

\subsubsection{The top subalgebra in characteristic \texorpdfstring{$11$}{11}}
\label{top:subsec:D5-data}

For $G=PSO_{10}$ the full table has seven entries:
\begin{center}
\begin{tabular}{c l l}
\toprule
Notation & Highest weight & Underlying object\\
\midrule
$\one$ & $0$ & $L_1$\\
$H$ & $\varpi_2$ & $L_3\oplus L_9$\\
$U$ & $\varpi_4+\varpi_5$ & $L_5\oplus L_7$\\
$P_+$ & $\varpi_1+2\varpi_5$ & $L_5$\\
$P_-$ & $\varpi_1+2\varpi_4$ & $L_5$\\
$K$ & $\varpi_1+\varpi_3$ & $L_3\oplus L_7$\\
$J$ & $2\varpi_1$ & $L_1\oplus L_9$\\
\bottomrule
\end{tabular}
\end{center}
Thus only $U,P_+,P_-$ can occur in a complement. The exterior squares
needed here are
\begin{equation}\label[equation]{top:eq:D5-exterior}
 \wedge^2P_+=\wedge^2P_-=K.
\end{equation}
Since $K$ cannot occur in $\g$, each copy of $P_+$ or $P_-$ would be
an abelian subalgebra. Therefore, when $m_9=1$,
\begin{equation}\label[equation]{top:eq:D5-decomp}
 \g\cong H\oplus U^{\oplus u}
 \quad\text{as an anchored $H$-module}.
\end{equation}
In particular, $m_5=m_7=u$. 

\subsubsection{The top subalgebra in characteristic \texorpdfstring{$13$}{13}}
\label{top:subsec:D6-data}

For $G=PSO_{12}$ the full table has eight entries:
\begin{center}
\begin{tabular}{c l l}
\toprule
Notation & Highest weight & Underlying object\\
\midrule
$\one$ & $0$ & $L_1$\\
$H$ & $\varpi_2$ & $L_3\oplus L_{11}$\\
$W_+$ & $2\varpi_6$ & $L_7$\\
$W_-$ & $2\varpi_5$ & $L_7$\\
$U$ & $\varpi_4$ & $L_5\oplus L_9$\\
$V$ & $\varpi_1+\varpi_5+\varpi_6$ & $L_5\oplus L_7$\\
$K$ & $\varpi_1+\varpi_3$ & $L_3\oplus L_9$\\
$J$ & $2\varpi_1$ & $L_1\oplus L_{11}$\\
\bottomrule
\end{tabular}
\end{center}
Consequently, if $m_{11}=1$, then
\begin{equation}\label[equation]{top:eq:D6-decomp}
 \g\cong H\oplus U^{\oplus u}\oplus V^{\oplus v}
       \oplus W_+^{\oplus r_+}\oplus W_-^{\oplus r_-}.
\end{equation}
The following are identities in $\Ver_{13}(PSO_{12})$, not merely
identities after forgetting to $\Ver_{13}^+$:
\begin{align}
 \wedge^2W_+&=H\oplus W_+, &
 \wedge^2W_-&=H\oplus W_-,\label[equation]{top:eq:D6-W}\\
 \wedge^2V&=H^{\oplus2}\oplus W_+\oplus W_-\oplus V\oplus K.
 \label[equation]{top:eq:D6-V}
\end{align}
The distinction between $W_+$ and $W_-$ is essential even though both
have underlying object $L_7$.

\subsubsection{Restriction to \texorpdfstring{$B_2$}{B2} and \texorpdfstring{$B_3$}{B3}}
\label{top:subsec:B-data}

For $\h=\operatorname{Lie}_p(SO_5)$, the simple modules containing neither $L_1$
nor $L_3$ are exactly
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{c c l l}
\toprule
$p$ & Notation & Highest weight & Underlying object\\
\midrule
11 & $E$ & $\varpi_1$ & $L_5$\\
11 & $F$ & $2\varpi_1$ & $L_5\oplus L_9$\\
11 & $T$ & $6\varpi_2$ & $L_7$\\
\midrule
13 & $E$ & $\varpi_1$ & $L_5$\\
13 & $F$ & $2\varpi_1$ & $L_5\oplus L_9$\\
13 & $T$ & $8\varpi_2$ & $L_9$\\
13 & $R_1$ & $\varpi_1+6\varpi_2$ & $L_5\oplus L_7\oplus L_{11}$\\
13 & $R_2$ & $4\varpi_1$ & $L_5\oplus L_{11}$\\
\bottomrule
\end{tabular}
\end{center}
The full adjoint alcoves have respectively ten and fifteen weights.
The modules $R_1,R_2$ are absent if $m_{11}=0$.
In both characteristics,
\begin{equation}\label[equation]{top:eq:B2-exterior}
 \wedge^2 E=\h,\qquad \wedge^2T=\h,
 \qquad \wedge^2F=\h\oplus L(2\varpi_1+2\varpi_2).
\end{equation}
The last constituent is simple and has underlying object
\[
 \begin{cases}
 L_3\oplus L_5\oplus L_7,&p=11,\\
 L_3\oplus L_5\oplus2L_7\oplus L_9\oplus L_{11},&p=13.
 \end{cases}
\]
It cannot occur in $\g$, since it contains $L_3$ and is not the adjoint
module $\h$.

For $\h=\operatorname{Lie}_{13}(SO_7)$ the full adjoint alcove has twenty weights.
Only two simple modules contain neither $L_1$ nor $L_3$:
\begin{equation}\label[equation]{top:eq:B3-table}
 E=L(\varpi_1),\quad\underline E=L_7;
 \qquad
 F=L(2\varpi_1),\quad\underline F=L_5\oplus L_9.
\end{equation}
Here
\begin{equation}\label[equation]{top:eq:B3-exterior}
 \wedge^2E=\h,\qquad
 \wedge^2F=\h\oplus L(2\varpi_1+\varpi_2),
\end{equation}
where the second constituent has underlying object
$L_3\oplus L_5\oplus2L_7\oplus L_9$ and is again excluded.

The formulas involving $F$ have a familiar explanation. In both types,
$E$ is the vector representation and $F=\Sym^2_0E$. The ordinary
identity for $\wedge^2(\Sym^2_0E)$ is the adjoint representation plus the
indicated highest-weight module. Both weights lie in the bottom alcove
in the cases used here, so the identity passes directly to the Verlinde
category. For the exceptional $B_2$-module $T$, its underlying exterior square
is $L_3\oplus L_7$.  In each of the two full $B_2$ tables, among the
simple modules supported on $\{L_3,L_7\}$, the only one containing
$L_3$ is $L(2\varpi_2)=\h$.  It already accounts for the entire
underlying exterior square, so $\wedge^2T=\h$.

\subsubsection{Three saturation calculations}\label{top:subsec:saturation-data}

The relevant calculations for $A_3,A_4,D_4$ are as follows. Each row lists
\emph{all} simples containing neither $L_1$ nor $L_3$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{c c c p{6.3cm}}
\toprule
Type & $p$ & Alcove size & Highest weights and underlying objects\\
\midrule
$A_3$ & 11 & 30 &
$6\varpi_1+\varpi_2$, $\varpi_2+6\varpi_3$: both $L_7$; distinct and dual.\\
$A_3$ & 13 & 55 &
$8\varpi_1$, $8\varpi_3$: both $L_9$.
Also $7\varpi_1+\varpi_2+\varpi_3$, $\varpi_1+\varpi_2+7\varpi_3$:
both $L_5\oplus L_7\oplus L_9\oplus L_{11}$.\\
$A_4$ & 11 & 42 &
$5\varpi_1$, $5\varpi_4$: both $L_5$.\\
$A_4$ & 13 & 99 &
$\varpi_1+7\varpi_2$, $7\varpi_3+\varpi_4$: both $L_5$.\\
$D_4$ & 13 & 50 & None.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The $D_4$ saturation certificate.}

For reference, the fifty adjoint $D_4$ weights at $p=13$ form twenty-one
triality orbits. The following table gives one representative, its orbit
size, and the multiplicities of $L_1,L_3$ after principal restriction.
At least one of these two multiplicities is positive in every row.
This is the only part of the full $D_4$ table used in the proof.

\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{c r rr@{\qquad}c r rr}
\toprule
$(a_1,a_2,a_3,a_4)$ & orbit & $L_1$ & $L_3$ &
$(a_1,a_2,a_3,a_4)$ & orbit & $L_1$ & $L_3$\\
\midrule
(0,0,0,0)&1&1&0 &(0,0,0,2)&3&1&0\\
(0,0,0,4)&3&1&1 &(0,0,0,6)&3&1&0\\
(0,0,2,2)&3&2&3 &(0,0,2,4)&6&1&2\\
(0,1,0,0)&1&0&1 &(0,1,0,2)&3&0&4\\
(0,1,0,4)&3&0&2 &(0,1,2,2)&3&2&7\\
(0,2,0,0)&1&1&1 &(0,2,0,2)&3&2&4\\
(0,3,0,0)&1&1&4 &(1,0,1,1)&1&1&4\\
(1,0,1,3)&3&2&6 &(1,0,1,5)&3&1&1\\
(1,0,3,3)&3&1&3 &(1,1,1,1)&1&4&10\\
(1,1,1,3)&3&1&5 &(1,2,1,1)&1&3&7\\
(2,0,2,2)&1&4&7 &&&&\\
\bottomrule
\end{tabular}
\end{center}

\subsubsection{Verification of the tables}\label{top:subsec:verification}

\begin{proof}[Proof of \cref{top:prop:restriction-data}]
These are finite character calculations, separate from Newton's
classification of Lie brackets.  We give the inputs and exact rules.
Let $\lambda=\sum a_i\varpi_i$ be in the root lattice and dominant.
The alcove inequalities are
\begin{equation}\label[equation]{top:eq:alcoves}
\begin{array}{ll}
 A_r:&\sum a_i\le p-r-1,
       \quad \sum i a_i\equiv0\pmod{r+1},\\
 B_r:&2a_1+\cdots+2a_{r-1}+a_r\le p-2r,
       \quad a_r\equiv0\pmod2,\\
 D_r:&a_1+2a_2+\cdots+2a_{r-2}+a_{r-1}+a_r\le p-2r+2,
       \quad\lambda\in\mathbb Z\Phi.
\end{array}
\end{equation}
For $D_r$, the last condition says that its coordinates in the standard
$e_i$-basis are integers with even sum.

Set
\[
 n_\alpha=\langle\lambda+\rho,\alpha^\vee\rangle,
 \quad d_\alpha=\langle\rho,\alpha^\vee\rangle,
 \quad D=\sum_{\alpha>0}(n_\alpha-d_\alpha).
\]
The principal character is
\begin{equation}\label[equation]{top:eq:principal-char}
 \chi_\lambda^{\mathrm{pr}}(t)
 =\prod_{\alpha>0}\frac{[n_\alpha]_t}{[d_\alpha]_t}
 =t^{-D}\prod_{\alpha>0}
     \frac{1-(t^2)^{n_\alpha}}{1-(t^2)^{d_\alpha}},
 \qquad [n]_t=t^{n-1}+\cdots+t^{1-n}.
\end{equation}
Expand as a Laurent polynomial and write
$\chi_\lambda^{\mathrm{pr}}=\sum b_j[V_j]$, where $V_j$ is the $SL_2$ Weyl
character of highest weight $j$. If $c_j$ is the coefficient of $t^j$,
then $b_j=c_j-c_{j+2}$. To pass to $\Ver_p$, reduce $j+1$ modulo $2p$:
if $r$ is the residue of $j+1$, then $r=0,p$ gives zero,
$1\le r\le p-1$ gives $L_r$, and $p+1\le r\le2p-1$ gives
$-L_{2p-r}$.
This is the quotient by $[V_{p-1}]=0$.

One can evaluate \eqref{top:eq:principal-char} by integer arithmetic.
Expand $\prod(1-z^{n_\alpha})/(1-z^{d_\alpha})$
through degree $D$. Multiplication by $1-z^n$ and division by $1-z^d$
are integer recurrences. Enumerating \eqref{top:eq:alcoves} gives the stated
alcove sizes and the complete lists above.

The $D$-type exterior-square identities require the full fusion ring,
since $W_+$ and $W_-$ have the same principal restriction. They are
checked using
\begin{equation}\label[equation]{top:eq:adams}
 \chi_{\wedge^2 E}(t)
 =\tfrac12\bigl(\chi_E(t)^2-\chi_E(t^2)\bigr)
\end{equation}
and the Weyl character formula at the regular $p$-torsion points of the
alcove. For $D_r$, write $\ell=\lambda+\rho$ in $e_i$-coordinates and
$z=e^{2\pi\sqrt{-1}/p}$. The Weyl numerator at a point $\mu+\rho=y$ is
\begin{equation}\label[equation]{top:eq:D-numerator}
 \mathcal A_\ell(y)=\tfrac12\left(
 \det(z^{\ell_i y_j}+z^{-\ell_i y_j})+
 \det(z^{\ell_i y_j}-z^{-\ell_i y_j})\right).
\end{equation}
Divide by $\mathcal A_\rho(y)$ and apply \eqref{top:eq:adams}.
Calculations take place exactly in
$\mathbb Q[z]/(1+z+\cdots+z^{p-1})$.
The evaluation matrices on the seven and eight adjoint alcove weights have
ranks seven and eight, respectively. Thus equality at all these points
checks equality in the fusion ring. This is the usual character
realization of the Verlinde ring; see the affine-Weyl fusion formula in
\cite[Section~3.3]{CEN}.

The programs and exact outputs in \cite{RestrictionChecks} reproduce
these tables, the $D_4$ triality calculation, and the exterior-square
identities \eqref{top:eq:D5-exterior}, \eqref{top:eq:D6-W},
\eqref{top:eq:D6-V}. The entry point is \texttt{run\_all.py}.

All arithmetic is integer, rational, finite-field, or exact cyclotomic
arithmetic.  Duality of the two $A_3$ weights at $p=11$ follows from
$L(\lambda)^*=L(-w_0\lambda)$.  This proves all three parts.
\end{proof}

\subsection{Saturation and matrix extensions}

We say here that a subalgebra is \emph{saturating} if its occurrence in a
simple linearly reductive $\g$ forces it to equal $\g$.

\begin{lemma}\label[lemma]{top:lem:A4-saturation}
For $p=11$ or $13$, $\operatorname{Lie}_p(SL_5)$ is saturating.
\end{lemma}
\begin{proof}
Write $\g=\h\oplus M$ as anchored $\h$-modules. By
\cref{top:prop:restriction-data}\textup{(c)}, every simple constituent $E$ of $M$ has
underlying object $L_5$. But $\wedge^2L_5=L_3\oplus L_7$.
Thus $\wedge^2E$ cannot contain the adjoint $\h$, whose underlying
object includes $L_5,L_9$, or any possible constituent of $M$, whose
underlying object is $L_5$. The self-bracket of $E$ is therefore zero.
This is impossible, so $M=0$.
\end{proof}

\begin{lemma}\label[lemma]{top:lem:D4-saturation}
In characteristic $13$, $\operatorname{Lie}_{13}(SO_8)$ is saturating.
\end{lemma}
\begin{proof}
The $D_4$ case of \cref{top:prop:restriction-data}\textup{(c)} says that every
simple anchored module contains $L_1$ or $L_3$. A complement to the
adjoint module contains neither. Hence it is zero.
\end{proof}

\begin{lemma}\label[lemma]{top:lem:A3-p13-saturation}
If $p=13$, $m_{11}=0$, and $\operatorname{Lie}_{13}(SL_4)\subseteq\g$ is anchored,
then $\g=\operatorname{Lie}_{13}(SL_4)$.
\end{lemma}
\begin{proof}
By \cref{top:prop:restriction-data}\textup{(c)}, the two allowed
$A_3$-modules involving $L_{11}$ are excluded.  Every
remaining simple constituent $E$ of a complement has underlying object
$L_9$. Since $\wedge^2L_9=L_3\oplus L_7$, it can map neither to the
adjoint module $L_3\oplus L_5\oplus L_7$ nor to any such complement.
Thus $E$ would be an abelian subalgebra.
\end{proof}

The extensions supplied by \cref{top:lem:one-channel} have explicit matrix
models. For $B_2$, $E$ is the vector module and
\begin{equation}\label[equation]{top:eq:B2-extensions}
 \h\oplus E=\mathfrak{so}(\one\oplus E)\cong\operatorname{Lie}_p(SL_4),
 \qquad
 \h\oplus F=\mathfrak{sl}(E)\cong\operatorname{Lie}_p(SL_5).
\end{equation}
These hold for $p=11,13$. The second equality uses
$\mathfrak{sl}(E)=\mathfrak{so}(E)\oplus\Sym^2_0E$.
For $B_3$ in characteristic $13$,
\begin{equation}\label[equation]{top:eq:B3-extensions}
 \h\oplus E=\mathfrak{so}(\one\oplus E)\cong\operatorname{Lie}_{13}(SO_8),
 \qquad
 \h\oplus F=\mathfrak{sl}(E)\cong\operatorname{Lie}_{13}(SL_6).
\end{equation}
Indeed, $\underline E=L_7=\varepsilon\otimes L_6$, so
$\mathfrak{sl}(L_7)\cong\mathfrak{sl}(L_6)$.
The brackets in these extensions are unique by
\cref{top:rem:unique-extension}. In particular, identifying these
length-four and length-five objects does not require a computational
classification of all brackets on those objects.

\subsection{Characteristic \texorpdfstring{$13$}{13}: the top constituent is present}

Assume $m_{11}=1$, and put $H=\mathfrak t_{13}$.
Part~\textup{(a)} of \cref{top:prop:restriction-data} gives the
decomposition \eqref{top:eq:D6-decomp}.

\begin{proposition}\label[proposition]{top:prop:top-dichotomy}
Either $\g=H$, or $\g$ contains an anchored
$\operatorname{Lie}_{13}(SO_7)=L_3\oplus L_7\oplus L_{11}$.
\end{proposition}
\begin{proof}
If $r_++r_->0$, choose a sign with nonzero multiplicity. By
\eqref{top:eq:D6-W} and \cref{top:lem:extract}, there is a simple subalgebra
$H\oplus W_\pm$, with underlying object $L_3\oplus L_7\oplus L_{11}$.
Newton's length-three theorem identifies it with $\operatorname{Lie}_{13}(SO_7)$.

Suppose now $r_+=r_-=0$. If $v>0$, then \eqref{top:eq:D6-V} and
\cref{top:lem:extract} produce a simple linearly reductive subalgebra
$H\oplus V$. Its categorical dimension is
\[
 (3+11)+(5+7)=26=0\quad\text{in characteristic }13,
\]
contradicting \cref{top:lem:subalg-simple}. Hence $v=0$.

It remains to consider $\g=H\oplus U^{\oplus u}$. Here $m_7=0$.
If $u>0$, choose a copy of $L_9$ in $\g$. Since
$\wedge^2L_9=L_3\oplus L_7$ and $m_7=0$, its self-bracket lies in
$L_3$. Thus $L_3$ together with this copy is a subalgebra and is simple
by \cref{top:lem:subalg-simple}. Newton's length-two list in characteristic
$13$ has no $L_3\oplus L_9$. This is a contradiction, so $u=0$.
\end{proof}

\begin{proposition}\label[proposition]{top:prop:p13-top}
If $m_{11}=1$, then $\g$ is exactly one of
\[
 \operatorname{Lie}_{13}(SO_{12}),\qquad \operatorname{Lie}_{13}(SO_7),\qquad
 \operatorname{Lie}_{13}(SO_8),\qquad \operatorname{Lie}_{13}(SL_6).
\]
\end{proposition}
\begin{proof}
The first possibility is $H$ itself. Otherwise take the $B_3$ subalgebra
$\h$ from \cref{top:prop:top-dichotomy}.  By
\cref{top:prop:restriction-data}\textup{(b)} and \eqref{top:eq:B3-table},
\[
 \g=\h\oplus E^{\oplus r}\oplus F^{\oplus t}
\]
as an anchored $\h$-module. In \eqref{top:eq:B3-exterior}, the additional
constituent is excluded because it contains $L_3$ and is not $\h$.
Thus \cref{top:lem:one-channel} gives $r,t\le1$.

If $r=1$, then \eqref{top:eq:B3-extensions} produces
$\operatorname{Lie}_{13}(SO_8)$, which is saturating. Hence $t=0$ and $\g$ is this
$D_4$ algebra. If $r=0,t=1$, the second matrix extension identifies
$\g$ with $\operatorname{Lie}_{13}(SL_6)$. If $r=t=0$, it is $\h$.
\end{proof}

\begin{remark}
The object $L_3\oplus L_5\oplus L_7\oplus L_{11}$ supports the
nonprincipal $E_6(a_1)$ example reported in \cite[Section~6]{Newton}.
It cannot be linearly reductive, since its categorical dimension is zero.
The zero-dimension step above excludes its occurrence as a subalgebra,
without classifying brackets on that object.
\end{remark}

\subsection{Characteristic \texorpdfstring{$13$}{13}: the top constituent is absent}

Assume $m_{11}=0$.

\begin{proposition}\label[proposition]{top:prop:p13-no-top}
The possibilities are exactly
\[
 A_1,\quad A_2,\quad A_3,\quad A_4,\quad B_2,\quad D_5
\]
from the table in \cref{top:thm:classification}. In particular $m_7\le1$.
\end{proposition}
\begin{proof}
First suppose $m_7=0$. If $m_9>0$, the same argument as in
\cref{top:prop:top-dichotomy} gives a forbidden simple $L_3\oplus L_9$.
Hence $m_9=0$. The bracket on a single copy of $L_5$ now takes values
only in $L_3$, so its scalar quadratic multiplicity form has no nonzero
zero. Thus $m_5\le1$, giving $A_1$ or $A_2$.

If $m_7>0$, \cref{top:lem:B2} gives $\h=\operatorname{Lie}_{13}(SO_5)\subseteq\g$.
By \cref{top:prop:restriction-data}\textup{(b)}, the only candidate
complement modules are those in the $B_2$ table.  Since $R_1,R_2$ contain
$L_{11}$, they are excluded.
Therefore
\[
 \g=\h\oplus E^{\oplus r}\oplus F^{\oplus t}\oplus T^{\oplus u}.
\]
None of these three complement modules contains $L_7$. Consequently
$m_7=1$, before imposing any multiplicity bounds.
By \eqref{top:eq:B2-exterior} and \cref{top:lem:one-channel}, $r,t,u\le1$.

If $r=1$, the first extension in \eqref{top:eq:B2-extensions} produces an
$A_3$ subalgebra, and \cref{top:lem:A3-p13-saturation} gives $\g=A_3$.
If $t=1$, the second extension produces $A_4$, and
\cref{top:lem:A4-saturation} gives $\g=A_4$.
The remaining possibilities are $\h$ and $\h\oplus T$.
The latter has underlying object $L_3\oplus L_7\oplus L_9$ and is
$\operatorname{Lie}_{13}(SO_{10})$ by Newton's length-three theorem. Its bracket is
also unique by \cref{top:rem:unique-extension}, since $\wedge^2T=\h$.
\end{proof}

\begin{proof}[Proof of \cref{top:thm:classification}]
Combine \cref{top:prop:p13-top,top:prop:p13-no-top} with the top bound.
The identified models have pairwise distinct underlying objects.
They are principal examples and are linearly reductive. Newton's
length-two and length-three results give the required identifications
in those lengths. The remaining identifications and uniqueness follow
from the matrix extensions \eqref{top:eq:B2-extensions}--\eqref{top:eq:B3-extensions}.
This proves the isomorphism classification, not only a list of possible
multiplicity vectors. The direct-sum statement follows from the
structural decomposition theorem. Finite direct sums of linearly
reductive Lie algebras are linearly reductive, by taking invariants
successively.
\end{proof}

\subsection{Shorter arguments for characteristics \texorpdfstring{$7$}{7} and \texorpdfstring{$11$}{11}}

For $p=7$, the underlying object of a simple linearly reductive algebra is
$L_3\oplus M_5\otimes L_5$. The top bound gives $m_5\le1$.
The two possibilities are $A_1$ and $A_2$. Equivalently,
$\mathfrak t_7=\operatorname{Lie}_7(SO_6)\cong\operatorname{Lie}_7(SL_3)$.

Now let $p=11$. If $m_7>0$, \cref{top:lem:B2} supplies
$\h=\operatorname{Lie}_{11}(SO_5)$.  The $B_2$ case of
\cref{top:prop:restriction-data}\textup{(b)} gives
\begin{equation}\label[equation]{top:eq:p11-B2-decomp}
 \g=\h\oplus E^{\oplus r}\oplus F^{\oplus t}\oplus T^{\oplus u}.
\end{equation}
By \eqref{top:eq:B2-exterior} and \cref{top:lem:one-channel},
\begin{equation}\label[equation]{top:eq:p11-short-bounds}
 r,t,u\le1,\qquad m_7=1+u\le2.
\end{equation}

\begin{lemma}\label[lemma]{top:lem:A3-p11}
In characteristic $11$, $\operatorname{Lie}_{11}(SL_4)$ is saturating.
\end{lemma}
\begin{proof}
A complement to its adjoint module is a sum of the two distinct dual
$A_3$-modules in \cref{top:prop:restriction-data}\textup{(c)}, both with underlying
object $L_7$. The restriction of the quadratic form on $\g$ to the
subalgebra is nonzero on the anchor, hence nondegenerate. Its orthogonal
complement is therefore self-dual, so the two multiplicities are equal.
By \eqref{top:eq:p11-short-bounds}, there is room for at most one additional
$L_7$. Thus both multiplicities are zero.
\end{proof}

If $r=1$ in \eqref{top:eq:p11-B2-decomp}, the vector extension produces
$A_3$, which is saturating. If $t=1$, the symmetric-matrix extension
produces $A_4$, which is saturating by \cref{top:lem:A4-saturation}.
Otherwise one has $B_2$ or $B_2\oplus T$. The latter is the unique
$D_4$ algebra on $L_3\oplus2L_7$, by Newton's length-three theorem.

It remains to treat $m_7=0$. If $m_9=0$ as well, the scalar quadratic
argument gives $m_5\le1$, hence $A_1$ or $A_2$. If $m_9=1$, the top
subalgebra is present and \eqref{top:eq:D5-decomp} applies. Since $U$
contains $L_7$, it cannot occur. Therefore $\g=\mathfrak t_{11}$,
the $D_5$ algebra. We recover exactly
\begin{equation}\label[equation]{top:eq:p11-list}
 A_1,\quad A_2,\quad A_3,\quad A_4,\quad B_2,\quad D_4,\quad D_5.
\end{equation}
In the top case specifically, the possibilities are just $D_5$ and $A_4$.
The matrix-extension argument proves uniqueness of the $A_4$ bracket here,
so this proof does not use the length-four computation reported by Newton.

\begin{corollary}\label[corollary]{thm:p11-configurations}\label[corollary]{thm:p11-m7-bound}
In characteristic $11$, the complete simple list, with underlying objects,
is
\begin{center}
\begin{tabular}{c l@{\qquad}c l}
\toprule
Type & Object & Type & Object\\\midrule
$A_1$ & $L_3$ & $B_2$ & $L_3\oplus L_7$\\
$A_2$ & $L_3\oplus L_5$ & $D_4$ & $L_3\oplus2L_7$\\
$A_3$ & $L_3\oplus L_5\oplus L_7$ & $D_5$ & $L_3\oplus L_9$\\
$A_4$ & $L_3\oplus L_5\oplus L_7\oplus L_9$ & &\\
\bottomrule
\end{tabular}
\end{center}
In particular $m_5\le1$, $m_7\le2$, and $m_9\le1$.
\end{corollary}

\begin{corollary}[All simple factors and their direct sums]
\label[corollary]{thm:simple-small-p}\label[corollary]{thm:all-small-p}
For $p=5,7,11,13$, every finite-dimensional linearly reductive Lie algebra
in $\Ver_p$ is a finite direct sum of the simple factors below:
\[
\begin{array}{c|l}
p&\text{simple factors}\\\hline
5&A_1\\
7&A_1,A_2\\
11&A_1,A_2,A_3,A_4,B_2,D_4,D_5\\
13&A_1,A_2,A_3,A_4,A_5,B_2,B_3,D_4,D_5,D_6.
\end{array}
\]
The statement for the full $\Ver_p$ uses the structural theorem that
linearly reductive Lie algebras belong to $\Ver_p^+$. The zero algebra is
the empty direct sum.
\end{corollary}
\begin{proof}
For $p=5$, invariantlessness and $m_3=1$ leave only $L_3$.
The other simple lists were proved above.  Every linearly reductive
algebra is a direct sum of simple ideals.  Conversely, finite direct
sums of the listed factors are linearly reductive, since invariants can
be taken successively.  The multiplicities are unique up to permutation
of isomorphic simple ideals.
\end{proof}

\section{Restricted linearly reductive Lie algebras}
\label{sec:restricted-linearly-reductive}

A torus is linearly reductive for restricted representations. We show
that every restricted linearly reductive Lie algebra is the direct sum
of its classical torus and its invariantless derived algebra.

\subsection{Set-up and statement}

Put $\cV=\Verp$. Recall the canonical decomposition defined by
\[
 X_{\mathrm{cl}}:=\Hom_{\cV}(\one,X)\otimes\one,
 \qquad
 X_{\mathrm{nc}}:=\bigoplus_{m=2}^{p-1}
 \Hom_{\cV}(L_m,X)\otimes L_m.
\]
This gives a canonical decomposition $X=X_{\mathrm{cl}}\oplus
X_{\mathrm{nc}}$, and
\begin{equation}\label[equation]{eq:no-cross-hom}
 \Hom_{\cV}(X_{\mathrm{nc}},Y_{\mathrm{cl}})=
 \Hom_{\cV}(Y_{\mathrm{cl}},X_{\mathrm{nc}})=0.
\end{equation}

We use the notion of restricted Lie algebra in $\Ver_p$ from
\cite[Definition~3.7]{Kannan}.  Thus, if $\g$ is a Lie algebra in $\cV$,
then its classical part
\[
 \tori:=\g_{\mathrm{cl}}=\Hom_{\cV}(\one,\g)\otimes\one
\]
is a classical restricted Lie algebra, and the adjoint action of $\tori$
on $\g_{\mathrm{nc}}$ is restricted.  The restricted enveloping algebra is
\begin{equation}\label[equation]{eq:restricted-envelope}
 u(\g):=U(\g)\Big/\bigl(x^p-x^{[p]}\mid x\in\tori\bigr).
\end{equation}
The restricted PBW filtration and semisimplicity of the underlying
category give a noncanonical object isomorphism
\begin{equation}\label[equation]{eq:restricted-pbw-object}
 u(\g)\cong u(\tori)\otimes S(\g_{\mathrm{nc}})
\end{equation}
as an object of $\cV$.  Since the symmetric algebra of an invariantless
object of $\Ver_p$ is finite \cite[Section~2.3]{Kannan}, $u(\g)$ is a
finite Hopf algebra object.

\begin{definition}
A restricted Lie algebra $\g$ in $\cV$ is \emph{restricted linearly
reductive} if the category of finite $u(\g)$-modules in $\cV$ is
semisimple.  We denote this category by
\[
 \Rep^{[p]}(\g):=u(\g)\text{-}\operatorname{mod}_{\cV}^{\mathrm{fin}}.
\]
\end{definition}

Set $\ncl:=\g_{\mathrm{nc}}$.  Purely from the isotypic decomposition, one
has
\begin{equation}\label[equation]{eq:automatic-brackets}
 [\tori,\tori]\subseteq\tori,
 \qquad
 [\tori,\ncl]\subseteq\ncl.
\end{equation}
Thus there are exactly two possible kinds of mixing:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item the component
\begin{equation}\label[equation]{eq:beta}
 \beta:=\operatorname{pr}_{\tori}\circ[-,-]:
 \wedge^2\ncl\longrightarrow\tori;
\end{equation}
\item the action
\begin{equation}\label[equation]{eq:rho}
 \rho:\tori\longrightarrow\Der(\ncl),
 \qquad d\longmapsto[d,-],
\end{equation}
once $\beta=0$ and hence $\ncl$ is a Lie algebra ideal.
\end{enumerate}
The main theorem says that both vanish.

\begin{theorem}[Splitting theorem]\label[theorem]{thm:restricted-splitting}
Let $\g$ be a restricted linearly reductive Lie algebra in $\Ver_p$.
Then the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $\tori=\g_{\mathrm{cl}}$ is a torus.  In particular, for some $r$
there is a basis $d_1,\ldots,d_r$ such that
\[
 [d_i,d_j]=0,
 \qquad d_i^{[p]}=d_i.
\]
\item The canonical invariantless summand $\ncl=\g_{\mathrm{nc}}$ is a
Lie algebra ideal of $\g$.
\item One has $[\tori,\ncl]=0$.
\item The Lie algebra $\ncl$ is linearly reductive with respect to all representations;
its universal and restricted enveloping algebras coincide:
$U(\ncl)=u(\ncl)$.
\end{enumerate}
Consequently, as a restricted Lie algebra,
\begin{equation}\label[equation]{eq:main-splitting}
 \g=\tori\oplus\ncl
\end{equation}
is a direct sum of a classical torus and an invariantless unrestricted
linearly reductive Lie algebra.

Conversely, every direct sum of this form is restricted linearly
reductive.
\end{theorem}

Proposition~\ref{prop:edge-map} identifies the cohomology class of the
projection $\g\to\tori$. Its cocycle identity will give
$[\ncl,\ncl]\subseteq\ncl$.

\subsection{Preliminaries}\label{sec:preliminaries}

\subsubsection{Restricted subalgebras}

\begin{lemma}\label[lemma]{lem:subalgebra}
Let $\h\subseteq\g$ be a restricted Lie subalgebra.  Then $u(\g)$ is a
faithfully projective left and right $u(\h)$-module, and restriction
\[
 \Rep^{[p]}(\g)\longrightarrow\Rep^{[p]}(\h)
\]
is a dominant tensor functor.  In particular, every restricted Lie
subalgebra of a restricted linearly reductive Lie algebra in $\Ver_p$
is restricted linearly reductive.
\end{lemma}

\begin{proof}
The inclusion $\h\hookrightarrow\g$ respects the isotypic
decompositions.  Choose complements in $\cV$,
\[
 \g_{\mathrm{cl}}=\h_{\mathrm{cl}}\oplus C_{\mathrm{cl}},
 \qquad
 \g_{\mathrm{nc}}=\h_{\mathrm{nc}}\oplus C_{\mathrm{nc}}.
\]
Choose a basis $c_1,\ldots,c_s$ of the ordinary vector space
$C_{\mathrm{cl}}$, and let
\[
 Q:=S^{<p}(C_{\mathrm{cl}})\otimes S(C_{\mathrm{nc}}),
 \qquad
 S^{<p}(C_{\mathrm{cl}})
 :=\bigoplus_{0\leq a_1,\ldots,a_s<p}
   k c_1^{a_1}\cdots c_s^{a_s}.
\]
The object $Q$ is finite because the symmetric algebra of an
invariantless object of $\Ver_p$ is finite
\cite[Section~2.3]{Kannan}.  The relative restricted
PBW filtration, obtained by placing the
complementary generators before the generators of $\h$, is a finite
filtration by right $u(\h)$-submodules with
\[
 \operatorname{gr}u(\g)\cong Q\otimes u(\h)
\]
as a graded right $u(\h)$-module.  More precisely, if
$Q=\bigoplus_m Q_m$ is graded by complementary PBW degree, then
\[
 F_m u(\g)/F_{m-1}u(\g)\cong Q_m\otimes u(\h).
\]
Each quotient is a free right module and hence projective: the free
module functor $X\mapsto X\otimes u(\h)$ is left adjoint to the exact
forgetful functor, and every object of the fusion category $\cV$ is
projective.  The successive short exact sequences therefore split in
the category of right $u(\h)$-modules.  Since $F_0u(\g)=u(\h)$, this
gives a noncanonical right-module isomorphism
\[
 u(\g)\cong Q\otimes u(\h)
\]
under which the inclusion of $u(\h)$ is a direct summand.  In particular,
$u(\g)$ is faithfully projective as a right $u(\h)$-module.  Reversing
the PBW ordering gives the analogous assertion on the left.  This also
proves that $u(\h)\to u(\g)$ is a monomorphism of finite Hopf algebra
objects.

For a finite $u(\h)$-module $M$, the unit of the
induction--restriction adjunction is
\[
 \eta_M:M\longrightarrow
 \operatorname{Res}^{\g}_{\h}
 \bigl(u(\g)\otimes_{u(\h)}M\bigr),
 \qquad m\longmapsto1\otimes m.
\]
It is $u(\h)$-linear and is a monomorphism on underlying objects,
because the right-module inclusion $u(\h)\hookrightarrow u(\g)$ is
split.  Hence every finite $u(\h)$-module is a subobject of the
restriction of a finite $u(\g)$-module, so restriction is dominant.

It remains to prove semisimplicity of the target without assuming it.
Since $u(\g)$ is projective as a left $u(\h)$-module, coinduction
\[
 \operatorname{Coind}_{\h}^{\g}(N)
 :=\underline{\Hom}_{u(\h)}(u(\g),N),
\]
the right adjoint of restriction, is exact.  Therefore restriction sends
projective objects to projective objects.  If $\Rep^{[p]}(\g)$ is
semisimple, its unit is projective, and hence the unit of
$\Rep^{[p]}(\h)$ is projective.  In a finite tensor category,
projectivity of the unit implies projectivity of every object, since
tensoring with any object has an exact right adjoint.  Thus
$\Rep^{[p]}(\h)$ is semisimple.  This is also the restricted analogue of
\cite[Lemma~2.7]{EtingofHu}.
\end{proof}

\begin{proposition}\label[proposition]{prop:torus}
If $\g$ is restricted linearly reductive, then
$\tori=\g_{\mathrm{cl}}$ is a torus.
\end{proposition}

\begin{proof}
The classical part $\tori$ is a restricted Lie subalgebra, so
Lemma~\ref{lem:subalgebra} implies that its restricted module category
in $\cV$ is semisimple.  In particular, the full subcategory consisting
of modules whose underlying objects are sums of $\one$ is semisimple;
this is the ordinary module category of the ordinary algebra
$u(\tori)$.  Hochschild's theorem for ordinary restricted Lie algebras
says that a finite-dimensional restricted Lie algebra has semisimple
restricted enveloping algebra if and only if it is a torus; see
\cite[Proposition~1.3]{Masuoka}.  Thus $\tori$ is abelian and the
Frobenius-semilinear map
\begin{equation}\label[equation]{eq:p-map-linearized}
 P:\tori^{(1)}\longrightarrow\tori,
 \qquad P(x^{(1)})=x^{[p]},
\end{equation}
is an isomorphism.  Since $k$ is algebraically closed, $\tori$ descends
to its $\mathbb F_p$-space of toral elements; hence it has a basis
$d_1,\ldots,d_r$ with $d_i^{[p]}=d_i$.
\end{proof}

\subsubsection{Degree one for \texorpdfstring{$U(\g)\twoheadrightarrow u(\g)$}{U(g) to u(g)}}

We now isolate the low-degree calculation which removes the component
\eqref{eq:beta}.  It is the version in $\Ver_p$ of Hochschild's
six-term exact sequence relating unrestricted and restricted cohomology
\cite[p.~575]{Hochschild}.  The following direct change-of-rings
formulation makes clear that only the classical summand contributes a
$p$-curvature term.

Assume in this calculation that $\tori=\g_{\mathrm{cl}}$ is a torus;
we do not yet require restricted linear reductivity.  Let
\[
 A:=U(\g),\qquad B:=u(\g),\qquad I:=\ker(A\twoheadrightarrow B),
 \qquad A_+:=\ker(\varepsilon: A\to\one).
\]
For $x\in\tori$, put
\[
 z_x:=x^p-x^{[p]}\in A.
\]
The restricted identity $\operatorname{ad}(x)^p=
\operatorname{ad}(x^{[p]})$ implies that $z_x$ is central.  The assignment
$x^{(1)}\mapsto z_x$ is linear on $\tori^{(1)}$.

\begin{lemma}[The $p$-center]\label[lemma]{lem:p-center}
Let $d_1,\ldots,d_r$ be a toral basis of $\tori$, put
$z_i=d_i^p-d_i$, and set
\[
 R:=\operatorname{Sym}(\tori^{(1)})
   =k[z_1,\ldots,z_r].
\]
The central algebra morphism $R\to A$ is injective, $A$ is free as an
$R$-module, and
\[
 B\cong A/R_+A.
\]
Thus $I=R_+A$, and multiplication induces an isomorphism of
$B$-bimodules
\begin{equation}\label[equation]{eq:conormal}
 \tori^{(1)}\otimes B
 \cong (R_+/R_+^2)\otimes B
 \xrightarrow{\ \sim\ } I/I^2,
 \qquad x^{(1)}\otimes\overline a\longmapsto z_xa\bmod I^2.
\end{equation}
The left and right $B$-actions on the left-hand side are the regular
actions on the factor $B$.
\end{lemma}

\begin{proof}
Equip $A$ with its PBW filtration, and equip $R$ with the filtration in
which every generator $z_i$ has degree $p$.  PBW gives
\[
 \operatorname{gr}A
 \cong k[d_1,\ldots,d_r]\otimes S(\ncl).
\]
The associated-graded morphism induced by $R\to A$ sends the leading
term of $z_i$ to $d_i^p$ and therefore identifies
\[
 \operatorname{gr}R
 =k[d_1^p,\ldots,d_r^p]
 \subseteq \operatorname{gr}A.
\]
Moreover,
\begin{equation}\label[equation]{eq:p-center-pbw}
 \operatorname{gr}A
 \cong
 k[d_1^p,\ldots,d_r^p]\otimes
 \left(
   \bigoplus_{0\leq a_1,\ldots,a_r<p}
   k d_1^{a_1}\cdots d_r^{a_r}
 \right)\otimes S(\ncl)
\end{equation}
as a module over $\operatorname{gr}R$.
Denote the object in the last two factors by
\[
 Q:=
 \left(
   \bigoplus_{0\leq a_1,\ldots,a_r<p}
   k d_1^{a_1}\cdots d_r^{a_r}
 \right)\otimes S(\ncl).
\]
It is finite.  Since $\cV$ is semisimple, we may choose filtered lifts
in $A$ of its homogeneous summands.  Multiplication then gives a
filtered $R$-linear morphism $R\otimes Q\to A$ whose associated graded
is the isomorphism
\eqref{eq:p-center-pbw}.  Degree-by-degree induction on the filtration
shows that this morphism is an isomorphism.  In particular, $R\to A$ is
injective and $A$ is $R$-free.

By the definition of the restricted enveloping algebra, the ideal
killed in $A\twoheadrightarrow B$ is generated by the $z_x$, equivalently
by $z_1,\ldots,z_r$.  Hence $I=R_+A$ and $B=A/R_+A$.  Since $R$ is central
and $A$ is $R$-free,
\[
 I/I^2
 =R_+A/R_+^2A
 \cong (R_+/R_+^2)\otimes_R A/R_+A
 \cong \tori^{(1)}\otimes B,
\]
compatibly with both $B$-actions.  This is \eqref{eq:conormal}.
\end{proof}

\begin{lemma}\label[lemma]{lem:tor1}
There is a canonical isomorphism of left $B$-modules
\begin{equation}\label[equation]{eq:tor1}
 \Tor_1^A(B,\one)\cong I/IA_+\cong\tori^{(1)},
\end{equation}
and the $B$-action on $\tori^{(1)}$ is trivial.  Under this
identification, $x^{(1)}$ corresponds to the class of $z_x$.
\end{lemma}

\begin{proof}
Apply $-\otimes_A\one$ to $0\to I\to A\to B\to0$.  Since
$B\otimes_A\one\cong\one$ and the morphism
$A\otimes_A\one\to B\otimes_A\one$ is the identity, the resulting long
exact sequence gives
\[
 \Tor_1^A(B,\one)\cong I\otimes_A\one=I/IA_+.
\]
As $I\subseteq A_+$ and $A_+/I=B_+$, one has
\[
 IA_+/I^2=(I/I^2)B_+.
\]
Using Lemma~\ref{lem:p-center}, we therefore obtain
\[
 I/IA_+
 \cong (I/I^2)\otimes_B\one
 \cong (\tori^{(1)}\otimes B)\otimes_B\one
 \cong\tori^{(1)}.
\]
Finally, for $a\in A$, centrality of $z_x$ gives
\[
 az_x-z_x\varepsilon(a)=z_x(a-\varepsilon(a))\in IA_+.
\]
Thus the induced left $B$-action on $I/IA_+$ factors through the counit.
\end{proof}

\begin{lemma}\label[lemma]{lem:ind-modules}
Let $C$ be a finite algebra object of the fusion category $\cV$.  Then
there is a natural equivalence
\[
 C\text{-}\operatorname{Mod}(\operatorname{Ind}(\cV))
 \simeq
 \operatorname{Ind}\bigl(
 C\text{-}\operatorname{mod}^{\mathrm{fin}}_{\cV}
 \bigr).
\]
Consequently, if the category of finite $C$-modules is semisimple, then
$C\text{-}\operatorname{Mod}(\operatorname{Ind}(\cV))$ is semisimple and
\[
 \Ext_C^i(X,Y)=0\qquad(i>0)
\]
for all finite $C$-modules $X,Y$.
\end{lemma}

\begin{proof}
Let $M$ be a $C$-module in $\operatorname{Ind}(\cV)$.  For every finite
subobject $X\subseteq M$, let
\[
 C X:=\operatorname{im}(C\otimes X\longrightarrow M).
\]
This is finite, contains $X$ by the unit axiom, and is $C$-stable by
associativity.  The finite $C$-submodules of $M$ are therefore filtered
under sums and have union $M$.  Thus every $C$-module is an ind-object of
finite $C$-modules.  Conversely, filtered colimits of finite
$C$-modules carry the evident $C$-action.  Since finite objects are
compact, these constructions also identify morphisms, proving the
equivalence.

The ind-completion of a finite semisimple category is the category of
arbitrary direct sums of its finitely many simple objects, hence is
semisimple.  The asserted Ext vanishing follows.
\end{proof}

We take Ext and Tor in the module categories inside
$\operatorname{Ind}(\cV)$.  Free modules give enough projectives, and the
standard change-of-rings construction for $A\twoheadrightarrow B$ gives
the first-quadrant spectral sequence
\begin{equation}\label[equation]{eq:change-rings-spectral-sequence}
 E_2^{a,b}
 =\Ext_B^a\bigl(\Tor_b^A(B,\one),M\bigr)
 \Longrightarrow \Ext_A^{a+b}(\one,M).
\end{equation}
Its five-term edge sequence is
\begin{equation}
 0\longrightarrow \Ext_B^1(\one,M)
 \longrightarrow \Ext_A^1(\one,M)
 \overset{\partial}{\longrightarrow}
 \Hom_B\bigl(\Tor_1^A(B,\one),M\bigr)
 \longrightarrow \Ext_B^2(\one,M).
 \label[equation]{eq:change-rings-five-term}
\end{equation}
All groups here are external Yoneda Ext groups.  In degree one, Ext
between finite modules agrees with Yoneda Ext in the finite module
category, since the middle term of an extension of finite objects is
finite.

We write $H^1_{\CE,\mathrm{ext}}(\g,M)$ for the degree-one cohomology of
the external Chevalley--Eilenberg complex
$\Hom_{\cV}(\one,C^\bullet_{\CE}(\g,M))$.  There is a canonical
identification
\begin{equation}\label[equation]{eq:ext1-ce1}
 \Ext_A^1(\one,M)\cong H^1_{\CE,\mathrm{ext}}(\g,M).
\end{equation}
This is the extension--cocycle identification used in
\cite[Section~5, proof of Corollary~5.2]{Companion}.
Our cocycle convention is
\begin{equation}\label[equation]{eq:cocycle}
 f([x,y])=x\cdot f(y)-y\cdot f(x).
\end{equation}
Only this degree-one identification is used; the full
Chevalley--Eilenberg complex need not resolve the trivial module.

\begin{proposition}[The $p$-curvature edge map]\label[proposition]{prop:edge-map}
Let $\g$ be restricted linearly reductive, and let $M$ be a finite
restricted $\g$-module.  Then the edge map gives an isomorphism
\begin{equation}\label[equation]{eq:h1-edge-iso}
 H^1_{\CE,\mathrm{ext}}(\g,M)
 \xrightarrow{\ \sim\ }
 \Hom_B(\tori^{(1)},M)
 =\Hom_{\cV}(\tori^{(1)},M^{\g}).
\end{equation}
With the normalization in which the edge class is measured by the
action of $z_x$ on a lift of $1$, the image of a $1$-cocycle
$f:\g\to M$ is
\begin{equation}\label[equation]{eq:edge-formula}
 \partial(f)(x^{(1)})
 =x^{p-1}\cdot f(x)-f(x^{[p]}),
 \qquad x\in\tori.
\end{equation}
In particular, every $B$-linear map
$\theta:\tori^{(1)}\to M$ is represented by an unrestricted
$1$-cocycle satisfying
\begin{equation}\label[equation]{eq:prescribed-p-curvature}
 x^{p-1}\cdot f(x)-f(x^{[p]})=\theta(x^{(1)}).
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:ind-modules}, semisimplicity of the finite
$B$-module category implies
\[
 \Ext_B^1(\one,M)=\Ext_B^2(\one,M)=0
\]
in the ambient ind-module category.  Equations
\eqref{eq:change-rings-five-term}, \eqref{eq:tor1}, and
\eqref{eq:ext1-ce1} therefore give \eqref{eq:h1-edge-iso}.

For completeness, choose an underlying splitting of an extension and a
lift $e$ of the generator of its quotient $\one$.  Then $xe=f(x)$, and
$z_x$ acts trivially on both the submodule $M$ and the quotient.  Hence
\[
 z_xe=(x^p-x^{[p]})e
 =x^{p-1}\cdot f(x)-f(x^{[p]}),
\]
which is exactly the edge morphism.  This proves
\eqref{eq:edge-formula}.
\end{proof}

\begin{remark}\label[remark]{rem:surjectivity-only}
Only surjectivity of the edge map is needed for the trivial coefficient
module $\tori$.  Thus $\Ext^2_{u(\g)}(\one,\tori)=0$ suffices for
this step.  The following criterion separates it from the vanishing of
derivations used to eliminate the action of $\tori$.
\end{remark}

\begin{proposition}\label[proposition]{prop:criterion}
Let $\g$ be a restricted Lie algebra in $\Ver_p$ such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\Ext^2_{u(\g)}(\one,M)=0$ for the trivial module
$M=\g_{\mathrm{cl}}$;
\item $\g_{\mathrm{cl}}$ is a torus.
\end{enumerate}
Then $\g_{\mathrm{nc}}$ is an ideal.  If, in addition,
$\Ext^1_{U(\g_{\mathrm{nc}})}(\one,\g_{\mathrm{nc}})=0$, then
$\g_{\mathrm{cl}}$ centralizes $\g_{\mathrm{nc}}$.
\end{proposition}

\begin{proof}
Put $\tori=\g_{\mathrm{cl}}$, $\ncl=\g_{\mathrm{nc}}$, and let
$P:\tori^{(1)}\to\tori$ be the linearization of the $p$-map.
The coefficient module $M=\tori$ has trivial $\g$-action.
The vanishing of $\Ext^2_{u(\g)}(\one,M)$ makes the edge map in
\eqref{eq:change-rings-five-term} surjective.  Lift $-P$ to a
$1$-cocycle $f:\g\to\tori$.  Formula \eqref{eq:edge-formula} gives
$f(x^{[p]})=x^{[p]}$ for $x\in\tori$.  The $p$-map of a torus is
bijective, so $f|_\tori=\id_\tori$.  Also $f|_\ncl=0$, since
$\Hom(\ncl,\tori)=0$.  Thus $f$ is the canonical projection
$\pi:\g\to\tori$.  Its cocycle identity is
$\pi([\g,\g])=0$, and therefore $\ncl=\ker\pi$ is an ideal.

For the last assertion, each classical $d\in\tori$ acts on $\ncl$ by
an external derivation.  The stated $\Ext^1$-vanishing makes it inner,
whereas invariantlessness makes every external inner derivation zero.
Hence $[\tori,\ncl]=0$.
\end{proof}

\subsection{Proof of the splitting theorem}\label{sec:proof}

\begin{proof}[Proof of \cref{thm:restricted-splitting}]
By \cref{prop:torus}, $\tori$ is a torus.  Semisimplicity gives
$\Ext^2_{u(\g)}(\one,\tori)=0$ by \cref{lem:ind-modules}.
The first assertion of \cref{prop:criterion} therefore makes $\ncl$
an ideal.  Since $\ncl$ has no classical part, its restricted and
universal enveloping algebras coincide.  Restricted subalgebra
inheritance now makes $\ncl$ unrestricted linearly reductive.  In
particular $\Ext^1_{U(\ncl)}(\one,\ncl)=0$, so the second assertion
of \cref{prop:criterion} gives $[\tori,\ncl]=0$.
This proves the direct-sum decomposition.

Finally, suppose $\tori=\bigoplus_{i=1}^r{k} d_i$ is a classical
torus and $\ncl$ is an invariantless unrestricted linearly reductive Lie
algebra.  Then
\[
 u(\tori\oplus\ncl)=u(\tori)\otimes U(\ncl),
 \qquad
 u(\tori)=k[d_1,\ldots,d_r]/(d_i^p-d_i).
\]
The algebra $u(\tori)$ is the product of copies of $k$ indexed by
$(\mathbb F_p)^r$.  Hence every restricted $(\tori\oplus\ncl)$-module
has a canonical weight decomposition
\[
 V=\bigoplus_{\lambda\in(\mathbb F_p)^r}V_\lambda,
\]
and, because the two Lie summands commute, every $V_\lambda$ is an
$U(\ncl)$-submodule.  Each $V_\lambda$ is semisimple by linear
reductivity of $\ncl$, so $V$ is semisimple.  This proves the converse
and completes the proof of Theorem~\ref{thm:restricted-splitting}.
\end{proof}

\subsection{Classification consequences}

\begin{corollary}[Reduction of the restricted classification]
\label[corollary]{cor:classification}
Isomorphism classes of restricted linearly reductive Lie algebras in
$\Ver_p$ are in bijection with pairs
\[
 (r,\mathfrak a),
 \qquad r\in\mathbb Z_{\geq0},
\]
where $\mathfrak a$ is an invariantless unrestricted linearly reductive Lie
algebra in $\Ver_p$.  The corresponding restricted Lie algebra is
\[
 \tori_r\oplus\mathfrak a,
 \qquad
 \tori_r=\bigoplus_{i=1}^r{k} d_i,
 \quad d_i^{[p]}=d_i.
\]

\end{corollary}

\begin{proposition}\label[proposition]{prop:nc-semisimple}
The invariantless factor $\mathfrak a$ in
Corollary~\ref{cor:classification} is a direct sum of nonabelian simple
Lie ideals.  In particular, it is perfect and has zero center.
\end{proposition}

\begin{proof}
The invariantless factor is unrestricted linearly reductive by
\cref{thm:restricted-splitting}.  Apply
\cref{thm:linearly-reductive-killing,cor:linearly-reductive-consequences}.
A direct sum of nonabelian simple ideals is perfect and has zero center.
\end{proof}

\begin{corollary}[Canonical intrinsic description]
For every restricted linearly reductive $\g$ one has
\begin{equation}\label[equation]{eq:center-derived}
 Z(\g)=\g_{\mathrm{cl}},
 \qquad
 [\g,\g]=\g_{\mathrm{nc}}.
\end{equation}
Thus the two summands are intrinsic even as Lie ideals: the classical
part is the center and the nonclassical part is the derived algebra.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:restricted-splitting} and
Proposition~\ref{prop:nc-semisimple}.
\end{proof}

\begin{remark}
The indecomposable direct factors of a restricted linearly reductive
Lie algebra are one-dimensional tori and nonabelian simple invariantless
linearly reductive Lie algebras.  We do not call a torus simple:
our convention reserves that term for nonabelian Lie algebras.
\end{remark}

\begin{corollary}[Representation category]
For $\g=\tori_r\oplus\mathfrak a$ as above,
\begin{equation}\label[equation]{eq:rep-factorization}
 \Rep^{[p]}(\g)
 \simeq
 \operatorname{Vec}_{(\mathbb Z/p)^r}\boxtimes\Rep(\mathfrak a).
\end{equation}
Equivalently, every simple restricted $\g$-module is uniquely of the form
$k_\lambda\boxtimes V$, where
$\lambda\in(\mathbb F_p)^r$ is a torus weight and $V$ is a simple
$\mathfrak a$-module.
\end{corollary}

\begin{proof}
The commuting torus operators are simultaneously diagonalizable with
weights in $(\mathbb F_p)^r$, and every weight space is an
$\mathfrak a$-submodule.  This identifies the module category with the
stated Deligne product, including its tensor structure.
\end{proof}

\begin{corollary}[Automorphisms]
For $\g=\tori_r\oplus\mathfrak a$, the ordinary groups of
$k$-valued restricted Lie automorphisms satisfy
\begin{equation}\label[equation]{eq:automorphisms}
 \operatorname{Aut}_{\mathrm{res}}(\g)
 \cong
 \operatorname{GL}_r(\mathbb F_p)\times\operatorname{Aut}(\mathfrak a).
\end{equation}
\end{corollary}

\begin{proof}
The decomposition into the unit-isotypic and invariantless parts is
canonical, and there are no morphisms between the two parts.  A linear
automorphism of $\tori_r$ preserves the $p$-mapping precisely when its
matrix has entries in $\mathbb F_p$.
\end{proof}

\section{Linearly reductive affine group schemes}\label{sec:group-schemes}

The splitting theorem for restricted Lie algebras determines the
connected factors of a linearly reductive affine group scheme of finite
type. We use the Harish--Chandra-pair equivalence of
\cite[Theorem~1.2]{VenkateshHC}, with the proof in
\cite[Theorem~6.5]{MasuokaHC}, and the comodule-algebra decomposition
of \cite[Theorem~5.1]{MasuokaHC}.

For $B=\mathcal O(G)$, the \emph{classical subgroup} $G_{\mathrm{cl}}$
is defined by
\begin{equation}\label[equation]{eq:classical-group-quotient}
 \mathcal O(G_{\mathrm{cl}})=B/(B_{\mathrm{nc}}),
\end{equation}
where $(B_{\mathrm{nc}})$ is the ideal generated by the nonclassical
isotypic summand of $B$; see \cite[Section~3.2]{MasuokaHC}.
This classical quotient Hopf algebra is generally not the
unit-isotypic subalgebra $B_{\mathrm{cl}}$.
Put $\g=\operatorname{Lie}(G)$ and $\mathfrak a=\g_{\mathrm{nc}}$.
The Harish--Chandra-pair equivalence identifies
\begin{equation}\label[equation]{eq:classical-group-Lie}
 \operatorname{Lie}(G_{\mathrm{cl}})=\g_{\mathrm{cl}}.
\end{equation}
The pair of $G$ consists of the ordinary group scheme $G_{\mathrm{cl}}$,
the Lie algebra $\g$, and the compatible $G_{\mathrm{cl}}$-action on
$\g$.  We write $G_{(r)}$ for the $r$-th Frobenius kernel and $G_{(1)}$
for the first one.  A group scheme is \emph{linearly reductive} when its
full category of finite-dimensional representations is semisimple.

\subsection{Infinitesimal finite groups}

Recall that a finite group scheme in $\Ver_p$ is called
\emph{infinitesimal} if its augmentation ideal is nilpotent, or,
equivalently, if $G=G_{(r)}$ for all sufficiently large $r$.

\begin{lemma}[Subgroups and quotients]\label[lemma]{lem:group-subquotients}
Let $G$ be a finite linearly reductive group scheme in $\Ver_p$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item Every closed subgroup scheme $K\subseteq G$ is linearly reductive.
\item If $N\triangleleft G$ is a closed normal subgroup scheme, then
$G/N$ is linearly reductive.
\end{enumerate}
Both assertions preserve infinitesimality.
\end{lemma}

\begin{proof}
The closed embedding $K\hookrightarrow G$ is represented by a
surjective morphism of finite Hopf algebra objects
\[
 \mathcal O(G)\twoheadrightarrow\mathcal O(K).
\]
Restriction $\Rep(G)\to\Rep(K)$ is the corresponding corestriction
functor on comodules.  If $M$ is a finite $K$-comodule, its coaction
embeds it into the cofree comodule $\underline M\otimes\mathcal O(K)$.
The latter is a quotient of the restriction of
$\underline M\otimes\mathcal O(G)$, where $\underline M$ carries the
trivial $G$-action.  Thus every finite $K$-comodule is a subquotient of
a restricted finite $G$-comodule.  This is dominance in the sense of
\cite[Definition~2.4]{EtingofOstrikFTC}.  By
\cite[Theorem~2.5]{EtingofOstrikFTC}, a dominant tensor functor between finite tensor
categories sends projectives to projectives.  Since the
unit of $\Rep(G)$ is projective, so is the unit of $\Rep(K)$.  Tensoring
a projective unit by any object shows that every object of $\Rep(K)$ is
projective, so $\Rep(K)$ is semisimple.  This proves~(i).

For~(ii), inflation identifies $\Rep(G/N)$ with the full subcategory of
$\Rep(G)$ consisting of representations on which $N$ acts trivially.
This subcategory is closed under direct summands, hence is semisimple.
Finally, if the augmentation ideal of $\mathcal O(G)$ is nilpotent, then
so are its image in $\mathcal O(K)$ and its intersection with the Hopf
subalgebra $\mathcal O(G/N)\subseteq\mathcal O(G)$.  Thus both closed
subgroups and quotients preserve infinitesimality.
\end{proof}

\begin{definition}\label[definition]{def:exp}
Let $\mathfrak a$ be an invariantless Lie algebra in $\Ver_p$.  Its
universal enveloping algebra is finite, since
$\operatorname{gr}U(\mathfrak a)=S(\mathfrak a)$ is finite.  We write
\[
 \exp(\mathfrak a):=\operatorname{Spec}\bigl(U(\mathfrak a)^*\bigr).
\]
Equivalently, $\exp(\mathfrak a)$ is the group scheme corresponding to
the Harish--Chandra pair $(1,\mathfrak a)$.  It is infinitesimal of
height one, has trivial classical part, and
\[
 \operatorname{Dist}\bigl(\exp(\mathfrak a)\bigr)=U(\mathfrak a).
\]
Thus $\exp(\mathfrak a)$ is linearly reductive exactly when
$\mathfrak a$ is linearly reductive.
\end{definition}

\begin{lemma}\label[lemma]{lem:ordinary-aut-finite}
If $\mathfrak a$ is invariantless and linearly reductive in $\Verp$,
its ordinary affine group scheme of bracket-preserving automorphisms
$\operatorname{Aut}_{\mathrm{cl}}(\mathfrak a)$ is finite \'etale.
Every action of an ordinary connected group scheme on $\mathfrak a$
by Lie algebra automorphisms is therefore trivial.
\end{lemma}
\begin{proof}
By \cite[Proposition~5.1 and the proof of Corollary~5.2]{Companion},
the ordinary scheme $\underline{\Hom}_{\mathrm{Lie}}(\mathfrak a,\mathfrak a)$
is finite and reduced.  The automorphism scheme is its open subscheme
where the underlying morphism is invertible.  It is therefore finite
\'etale.  A homomorphism from a connected ordinary group scheme to a
finite \'etale group scheme is trivial.
\end{proof}

\begin{proposition}[The height-one case]\label[proposition]{prop:height-one-group}
Let $K$ be a linearly reductive finite group scheme of height one in
$\Ver_p$.  Put $\mathfrak k=\operatorname{Lie}(K)$ and
$\mathfrak a=\mathfrak k_{\mathrm{nc}}$.  Then
\begin{equation}\label[equation]{eq:height-one-product}
 K=K_{\mathrm{cl}}\times\exp(\mathfrak a),
\end{equation}
where
\[
 K_{\mathrm{cl}}\cong D((\mathbb Z/p)^r)
       =(\mathbb Z/p)^{\vee r}
\]
for some $r$, and $\mathfrak a$ is an invariantless linearly reductive
Lie algebra.
\end{proposition}

\begin{proof}
Kannan's height-one identification
\cite[Proposition~3.10]{Kannan} gives
$\mathcal O(K)^*=u(\mathfrak k)$.
By \cref{thm:restricted-splitting},
\[
 u(\mathfrak k)=u(\mathfrak t)\otimes U(\mathfrak a),
 \qquad \mathfrak t=\mathfrak k_{\mathrm{cl}}.
\]
Dualizing this isomorphism of finite Hopf algebras gives the asserted
product.  A toral basis identifies $u(\mathfrak t)^*$ with the coordinate
algebra of $D((\mathbb Z/p)^r)$.  Since $\exp(\mathfrak a)$ has trivial
classical part, this diagonalizable factor is $K_{\mathrm{cl}}$.
\end{proof}

\begin{theorem}[Infinitesimal group-scheme splitting]
\label[theorem]{thm:infinitesimal-group-splitting}
Let $G$ be a linearly reductive infinitesimal finite group scheme in
$\Ver_p$.  Then there is a canonical direct-product decomposition
\begin{equation}\label[equation]{eq:full-group-product}
 \boxed{\;G=G_{\mathrm{cl}}\times\exp(\g_{\mathrm{nc}})\;},
\end{equation}
where
\[
 G_{\mathrm{cl}}=D(A)=A^\vee
\]
for a finite abelian $p$-group $A$, and
$\g_{\mathrm{nc}}=\operatorname{Lie}(G)_{\mathrm{nc}}$ is an invariantless linearly
reductive Lie algebra in $\Ver_p$.

Conversely, every product $D(A)\times\exp(\mathfrak a)$ of this form is
a linearly reductive infinitesimal finite group scheme.
\end{theorem}

\begin{proof}
Let $C=G_{\mathrm{cl}}$ and $\g=\operatorname{Lie}(G)$.  Since $G$ is finite and linearly reductive, its closed subgroups $C$ and $G_{(1)}$ are linearly reductive.  The ordinary group $C$ is also infinitesimal, so Nagata's theorem gives $C=D(A)$ for a finite abelian $p$-group $A$.

Kannan's height-one identification gives $\operatorname{Dist}(G_{(1)})=u(\g)$.  Hence $\g$ is restricted linearly reductive.  By \cref{thm:restricted-splitting},
\[
 \g=\operatorname{Lie}(C)\oplus\mathfrak a,
 \qquad \mathfrak a=\g_{\mathrm{nc}},
 \qquad [\operatorname{Lie}(C),\mathfrak a]=0,
\]
where $\mathfrak a$ is invariantless and unrestricted linearly reductive.  The $C$-action in the Harish--Chandra pair preserves the canonical isotypic decomposition, so it acts on $\mathfrak a$ by Lie algebra automorphisms.  The ordinary automorphism group scheme of $\mathfrak a$ is finite \'etale by \cref{lem:ordinary-aut-finite}.  Since $C$ is infinitesimal, in particular connected, this action is trivial.  Notice that this argument rules out all higher-Frobenius actions, not only their differentials.

The Harish--Chandra pair of $G$ is therefore the direct product of $(C,\operatorname{Lie}(C))$ and $(1,\mathfrak a)$.  The equivalence gives
\[
 G=C\times\exp(\mathfrak a).
\]
The two inclusions come from the canonical isotypic summands and the given classical subgroup, so the decomposition is canonical.  Conversely, $D(A)$ and $\exp(\mathfrak a)$ are finite, infinitesimal, and linearly reductive; the character decomposition for $D(A)$ proves the same for their product.
\end{proof}

\begin{corollary}[Reduction of the infinitesimal classification]
Isomorphism classes of linearly reductive infinitesimal finite group
schemes in $\Ver_p$ are in bijection with pairs
\[
 (A,\mathfrak a),
\]
where $A$ is a finite abelian $p$-group and $\mathfrak a$ is an
invariantless linearly reductive Lie algebra in $\Ver_p$.  The
corresponding group scheme is
\[
 D(A)\times\exp(\mathfrak a).
\]
Its representation category factors as
\begin{equation}\label[equation]{eq:group-rep-factorization}
 \Rep\bigl(D(A)\times\exp(\mathfrak a)\bigr)
 \simeq \operatorname{Vec}_A\boxtimes\Rep(\mathfrak a).
\end{equation}
\end{corollary}

\subsection{Inheritance and connected groups}\label{subsec:inheritance-connected}

Let $G$ be an affine group scheme of finite type in $\Verp$, with
classical subgroup $C=G_{\mathrm{cl}}$ and Lie algebra $\g$.
The Harish--Chandra pair $(C^\circ,\g)$ defines the identity component
$G^\circ$.  It is a normal subgroup, and
\begin{equation}\label[equation]{eq:component-group}
 G/G^\circ\cong C/C^\circ.
\end{equation}
The quotient is classical and finite \'etale.  These descriptions follow
from \cite[Theorem~6.5]{MasuokaHC}, since
$\operatorname{Lie}(C^\circ)=\operatorname{Lie}(C)$.
Moreover, \cite[Theorem~5.1]{MasuokaHC} identifies $\mathcal O(G)$,
as an augmented algebra, with $\mathcal O(C)$ tensored with a finite
local algebra whose augmentation ideal is nilpotent.  Thus $G$ and $C$
have the same connected components.  In particular, $G$ is connected
exactly when $C$ is connected.

\begin{lemma}[Finite-type inheritance]\label[lemma]{lem:finite-type-inheritance}
If $G$ is linearly reductive, then $G_{\mathrm{cl}}$, $G_{(1)}$, and
$G^\circ$ are linearly reductive.  The classical component group
$G/G^\circ$ has order prime to $p$.
\end{lemma}
\begin{proof}
We use rational representations in the ind-completion.  Every such
representation is a union of finite-dimensional subrepresentations.
For a linearly reductive group these are semisimple, so every rational
representation is a sum of simple subrepresentations.  Consequently
invariants are exact also on rational representations.  Conversely,
exactness of the external invariants functor implies semisimplicity of
finite representations: for every finite $V$, rigidity identifies
$\Hom(V,-)$ with $\Hom(\one,V^*\otimes-)$, which is then exact.

Put $B=\mathcal O(G)$ and $\overline B=\mathcal O(C)$.
By \cite[Theorem~5.1]{MasuokaHC}, there is an isomorphism
\[
 B\cong\overline B\otimes\Gamma(W)
\]
of left $\overline B$-comodule algebras, where
$W=(\g_{\mathrm{nc}})^*$ and $\Gamma(W)$ is finite.
Here $\Gamma$ denotes symmetric invariants, and the coaction on this
factor is trivial.  Hence coinduction from $C$ to $G$, namely the
cotensor product with $B$, is exact: on underlying objects it is
$M\mapsto M\otimes\Gamma(W)$.
The adjunction
\[
 \Hom_C(\one,M)
 \cong\Hom_G\bigl(\one,\operatorname{Coind}_C^G M\bigr)
\]
therefore makes $C$-invariants exact.  This proves linear reductivity
of $C$.

We record the analogous argument for a normal subgroup with a classical
affine quotient.  Let $R\subseteq B$ be a classical Hopf subalgebra and
put $K=\operatorname{Spec}(B/R^+B)$.
By \cite[Proposition~5.5(1)]{MasuokaHC}, $B$ is faithfully flat over $R$.
The Hopf identities give the torsor isomorphism
\begin{equation}\label[equation]{eq:affine-kernel-torsor}
 B\otimes_R B\xrightarrow{\sim}B\otimes\mathcal O(K),
 \qquad b\otimes c\longmapsto
       \sum b c_{(1)}\otimes\overline{c_{(2)}}.
\end{equation}
Its inverse is induced by
$b\otimes\overline c\mapsto\sum bS(c_{(1)})\otimes c_{(2)}$.
For a $K$-comodule $M$, the equalizer defining
$E(M)=\operatorname{Coind}_K^G M$ is the descent equalizer for
$B\otimes M$ under \eqref{eq:affine-kernel-torsor}.  Thus
\begin{equation}\label[equation]{eq:coinduction-descent}
 B\otimes_R E(M)\cong B\otimes M.
\end{equation}
Indeed, flat base change commutes with the equalizer defining $E(M)$.
Under \eqref{eq:affine-kernel-torsor}, it becomes the equalizer for a
cofree $\mathcal O(K)$-comodule.  The coaction of $M$ and the counit
of $\mathcal O(K)$ identify that equalizer with $B\otimes M$.
Exactness can be checked after the faithfully flat functor
$B\otimes_R-$, so \eqref{eq:coinduction-descent} proves that $E$ is
exact.  The same adjunction as above makes $K$-invariants exact, so
$K$ is linearly reductive.

For the first Frobenius kernel, take $R$ to be the image of
\[
 \operatorname{Fr}^*:\mathcal O(C^{(1)})\longrightarrow B.
\]
This is a classical Hopf subalgebra, and its kernel subgroup is
$G_{(1)}$ by \cite[Proposition~3.4 and Definition~3.5]{Kannan}.
For $G^\circ$, take $R=\mathcal O(C/C^\circ)$ using
\eqref{eq:component-group}.
Thus both subgroups are linearly reductive.
Finally, inflation embeds the representations of $G/G^\circ$ as a
full subcategory of $\Rep(G)$ closed under direct summands.
They are therefore semisimple, and Maschke's theorem gives
$p\nmid|G/G^\circ|$.
\end{proof}

\begin{proposition}\label[proposition]{prop:connected-LR-group-factor}
Let $G$ be a connected linearly reductive affine group scheme of finite
type in $\Verp$.  Then
\begin{equation}\label[equation]{eq:connected-LR-group-factor}
 G\cong D(\Lambda)\times\exp(\mathfrak a),
\end{equation}
where $D(\Lambda)=\operatorname{Spec}k[\Lambda]$ is a classical connected
diagonalizable group scheme, $\Lambda$ is a finitely generated abelian
group whose torsion is $p$-primary, and $\mathfrak a$ is an invariantless
linearly reductive Lie algebra.
\end{proposition}
\begin{proof}
Put $C=G_{\mathrm{cl}}$ and $\g=\operatorname{Lie}(G)$.
By \cref{lem:finite-type-inheritance}, $C$ and $G_{(1)}$ are linearly
reductive.  The group $C$ is connected, so Nagata's theorem
\cite{Nagata} gives $C=D(\Lambda)$, where $\Lambda$ is finitely
generated and its torsion is $p$-primary.
The height-one identification
$\operatorname{Dist}(G_{(1)})=u(\g)$
from \cite[Proposition~3.10]{Kannan} and
\cref{thm:restricted-splitting} give
\[
 \g=\operatorname{Lie}(C)\oplus\mathfrak a,
 \qquad \mathfrak a=\g_{\mathrm{nc}},
 \qquad [\operatorname{Lie}(C),\mathfrak a]=0,
\]
with $\mathfrak a$ unrestricted linearly reductive.
The $C$-action preserves this canonical decomposition and induces a
homomorphism $C\to\operatorname{Aut}_{\mathrm{cl}}(\mathfrak a)$.
It is trivial by \cref{lem:ordinary-aut-finite}, since $C$ is connected.
The Harish--Chandra pair of $G$ is consequently the direct product of
$(C,\operatorname{Lie}(C))$ and $(1,\mathfrak a)$.
By \cite[Theorem~6.5]{MasuokaHC}, multiplication induces
$G\cong C\times\exp(\mathfrak a)$, as asserted.
\end{proof}

\section{Application to semisimple symmetric tensor categories}
\label{sec:tensor-classification-application}

We apply the Lie-algebra classification and the group-scheme results of
\cref{sec:group-schemes}.  A symmetric tensor category has
\emph{moderate growth} if, for every object $X$, the lengths of
$X^{\otimes n}$ are bounded by an exponential function of $n$.
The first lemma applies for every $p\ge5$; the special primes enter only
in \cref{thm:CEO-conjecture-small-p}.

\begin{lemma}[Semisimple reconstruction]\label[lemma]{lem:semisimple-reconstruction}
Let $F:\mathcal C\to\Verp$ be a symmetric fiber functor from a
semisimple tensor category, and let $G$ be the reconstructed affine
group scheme.  Then the \emph{full} representation category
$\Rep_{\Verp}(G)$ is semisimple.  If $\mathcal C$ is finitely generated,
then $G$ is of finite type.
\end{lemma}
\begin{proof}
Semisimplicity gives the following decomposition of the coend as a
coalgebra:
\begin{equation}\label[equation]{eq:semisimple-coend}
 \mathcal O(G)\cong
 \bigoplus_{S\in\operatorname{Irr}(\mathcal C)}F(S)^*\otimes F(S).
\end{equation}
Each summand is the matrix coalgebra of the nonzero object $F(S)$.
Its comodule category is equivalent, by matrix-coalgebra Morita
equivalence, to the semisimple ambient category $\Verp$.
A finite comodule involves only finitely many summands in
\eqref{eq:semisimple-coend}.  Thus every finite $G$-comodule is
semisimple.  If $X$ is a tensor generator of $\mathcal C$, reconstruction
realizes $G$ as a closed subgroup of $GL(F(X))$, so $G$ is of finite type.
\end{proof}

\subsection{The small-characteristic tensor-category classification}

Let
\begin{equation}\label[equation]{eq:small-prime-type-sets}
\begin{aligned}
 \mathcal Q_5&=\{A_1\},&
 \mathcal Q_7&=\{A_1,A_2\},\\
 \mathcal Q_{11}&=\{A_1,A_2,A_3,A_4,B_2,D_4,D_5\},\\
 \mathcal Q_{13}&=\{A_1,A_2,A_3,A_4,A_5,B_2,B_3,D_4,D_5,D_6\}.
\end{aligned}
\end{equation}
For $Q\in\mathcal Q_p$, let $G_Q$ be the simply connected group of type
$Q$ and let $\Ver_p^+(G_Q)$ be the root-lattice factor of its Verlinde
category, as in \cite[Theorem~3.3.2]{CEN}.

\begin{theorem}\label[theorem]{thm:CEO-conjecture-small-p}
Let $p\in\{5,7,11,13\}$ and let $\mathcal C$ be a finitely generated
semisimple symmetric tensor category of moderate growth over $k$.
There are a finitely generated abelian group $\Lambda$ whose torsion is
$p$-primary, nonnegative integers $n_Q$, and a finite group $\Gamma$ of
order prime to $p$, such that $\mathcal C$ is obtained from
\begin{equation}\label[equation]{eq:category-classification-product}
 \left(\operatorname{Vec}_{\Lambda}\boxtimes
       \mathop{\boxtimes}_{Q\in\mathcal Q_p}
           \Ver_p^+(G_Q)^{\boxtimes n_Q}\right)^{\Gamma}
\end{equation}
by changing the symmetry using a $\mathbb Z/2$-grading.
The group action is an action by symmetric tensor functors with its
coherence isomorphisms; it need not be a strict action.

Equivalently, the symmetry change may be made \emph{before}
equivariantization provided that one also allows an optional factor
$\operatorname{Vec}_{\mathbb Z/2}$ in the initial pointed category.
In this formulation the grading is preserved by the finite-group action,
which is required to be symmetric for the modified symmetry.
The factor $\operatorname{Vec}_{\Lambda}$ itself is a finite Deligne
product of copies of $\Rep(\mathbb G_m)$ and
$\operatorname{Vec}_{\mathbb Z/p^e}$.
Conversely, every construction just described is a finitely generated
semisimple symmetric tensor category of moderate growth.
This is a classification by presentations; uniqueness of the groups,
the action and its coherence, or the grading is not asserted.

\end{theorem}

\begin{proof}

The fiber-functor and reconstruction theorem of \cite{CEOFrobenius}
gives $\mathcal C\simeq\Rep_{\Verp}(G,\epsilon)$, where
$\epsilon:\pi_1(\Verp)\to G$ is the compatible fundamental-group map.
By \cref{lem:semisimple-reconstruction}, $G$ is of finite type and its
full representation category is semisimple.

By \cref{lem:finite-type-inheritance}, $G_{(1)}$ is linearly reductive.
Its Lie algebra equals $\operatorname{Lie}(G)$ by
\cite[Proposition~3.6]{Kannan}.  The restricted splitting theorem gives
an invariantless unrestricted linearly reductive summand
$\mathfrak a$, which belongs to $\Verplus$.
Both the classical group and the nonclassical Lie datum therefore lie
in $\Verplus$, so the Harish--Chandra-pair equivalence of
\cite[Theorem~6.5]{MasuokaHC} puts $\mathcal O(G)$ in
$\Ind(\Verplus)$.

Write $\pi_1(\Verp)=\exp(L_3)\times\mathbb Z/2$ and set
$z=\epsilon(-1)$.  Since the canonical parity action on $G$ is trivial,
$z$ is a central classical point with $z^2=1$.  The category
\[
 \mathcal C_+=\Rep_{\Verplus}(G,\epsilon|_{\exp(L_3)})
\]
is equivalent to $\mathcal C$ as a tensor category, as follows.
An anchored object in $\mathcal C$ decomposes as
$V_+\oplus(\eps\otimes V_-)$ with $V_\pm\in\Verplus$.
Since $G$ is positive its action preserves this decomposition, and
anchoring makes $z$ act by $+1$ on $V_+$ and by $-1$ on
$\eps\otimes V_-$.
Send this object to $V_+\oplus V_-$ with the same $G$-actions and the
same $z$-eigenspaces.  The inverse tensors the negative eigenspace by
$\eps$.  The identification $\eps\otimes\eps\cong\one$ supplies
the tensor structure, and the symmetry changes by $(-1)^{ab}$ on
$z$-homogeneous objects of parities $a,b$.  In particular
$\mathcal C_+$ is semisimple.

The classical component group $\Gamma=G/G^\circ$ has order prime to $p$,
and $G^\circ$ is linearly reductive, by
\cref{lem:finite-type-inheritance}.
By \cref{prop:connected-LR-group-factor},
\[
 G^\circ=D(\Lambda)\times\exp(\mathfrak a).
\]
By \cref{thm:all-small-p},
\[
 \mathfrak a\cong
 \bigoplus_{Q\in\mathcal Q_p}
       \operatorname{Lie}_p(G_Q)^{\oplus n_Q}.
\]
The restriction of the fundamental-group map to $\exp(L_3)$ is determined
by its differential, since its distribution algebra is generated by
$L_3$.  This differential is zero on the classical factor and is the
canonical anchor on each simple nonclassical factor.
For the root-lattice factors, use
\cite[Theorem~3.3.2 and Proposition~3.3.9]{CEN}.
The coend of the external tensor product of their fiber functors is the
tensor product of the individual coends.  It reconstructs the product
of their exponential groups, with the diagonal fundamental-group map.
The classical pointed factor has zero Lie anchor.  Hence
\[
 \Rep_{\Verplus}(G^\circ,\epsilon|_{\exp(L_3)})
 \simeq \operatorname{Vec}_{\Lambda}\boxtimes
       \mathop{\boxtimes}_{Q\in\mathcal Q_p}
           \Ver_p^+(G_Q)^{\boxtimes n_Q}.
\]
The diagonal fundamental-group map is part of this product statement.

Descent along $G^\circ\subseteq G$ gives the equivariantization in
\eqref{eq:category-classification-product}.  A possibly nonsplit extension
of $G^\circ$ by $\Gamma$ contributes to the coherence isomorphisms of
the action.
Finally, the central point $z$ gives the asserted symmetry change on
$\mathcal C_+$.

For the alternative order of the operations, use the normal subgroup
$G'=G^\circ\langle z\rangle$.  If $z\in G^\circ$, then $G'=G^\circ$.
Otherwise centrality and $z^2=1$ give
$G'\cong G^\circ\times\mathbb Z/2$.
Its positive representation category has the same product description,
with one extra $\operatorname{Vec}_{\mathbb Z/2}$ factor in the second
case.  The $z$-grading is now defined before taking the quotient group
$G/G'$, whose order is prime to $p$.  Centrality of $z$ makes this
grading invariant under the quotient action, including its coherence
isomorphisms.  The action is therefore symmetric for the modified
symmetry.  This gives the alternative formulation.

For the converse, each initial factor is semisimple, finitely generated,
and of moderate growth.  These properties pass to their finite Deligne
product $\mathcal D$.  Since $p\nmid|\Gamma|$, averaging a splitting
makes it equivariant, so $\mathcal D^\Gamma$ is semisimple.
If $Y$ tensor-generates $\mathcal D$, the equivariant inductions of
$Y$ and $\one$ tensor-generate $\mathcal D^\Gamma$.  Indeed, use the
adjunction for induction and its projection formula to place each
simple equivariant object in a tensor word in these inductions.
The exact faithful forgetful functor to $\mathcal D$ shows that
lengths of tensor powers grow at most exponentially.
Finally, changing the symmetry by a $\mathbb Z/2$-grading changes none
of these properties.
\end{proof}

\begin{remark}[The order of the parity operation]\label[remark]{rem:CEO-parity-order}
The nonclassical factors in \cref{thm:CEO-conjecture-small-p} are exactly
those proposed in \cite[Conjecture~4.1]{CEO}.  The printed order of the
operations in that conjecture needs the small parity qualification made
above.  If one allows only pointed groups without $p'$-torsion, changes
their symmetry first, and then equivariantizes, one does not obtain
$\operatorname{sVec}$ in odd characteristic.  In a finite example the
pointed group would be a $p$-group and has no nontrivial $\mathbb Z/2$-grading;
the nonclassical factors have no such grading by
\cite[Theorem~3.3.2]{CEN}.  An equivariantization producing dimension two
from these factors would therefore be $\Rep(\mathbb Z/2)$ with its
ordinary symmetry, not $\operatorname{sVec}$.
Moving the parity change to the end, or allowing the one extra
$\operatorname{Vec}_{\mathbb Z/2}$ factor, removes this problem.
\end{remark}

\begin{remark}
The ordinary and super cases $p=2,3$ were already treated in
\cite[Section~8]{CEOFrobenius}.  The case $p=5$ was obtained earlier in
\cite{EKOweak}.  The new small characteristics here are
$7,11,13$, with the parity convention in
\cref{thm:CEO-conjecture-small-p}.
Without finite generation, every category under consideration is the
filtered union of its finitely generated tensor subcategories; the
finite-generation theorem applies to each of them.
\end{remark}

\section{Isotypic and anchored Lie algebras}\label{sec:isotypic}

On an isotypic object $V\otimes L_i$, the fusion rule reduces the bracket
to a single product on $V$. Adding an anchor introduces a scalar-valued
bilinear form. We determine the identities on the product and the form
by computing the three cyclic terms in the Jacobi identity.

\subsection{Lie algebra structures on \texorpdfstring{$V\otimes L_i$}{V tensor Li}}

Assume in this subsection that $\C=\Verp$, where $p\ge5$.  Let $V$ be a
finite-dimensional vector space.  All associative algebra structures on $V$
below are allowed to be nonunital.

\begin{theorem}\label[theorem]{thm:Vi-classification}
Let $i=2r+1>1$ and put $X=L_i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If
\[
 3i>2p-1,
 \qquad\text{equivalently}\qquad p<3r+2,
\]
then every Lie algebra structure on $V\otimes X$ is abelian.

\item Suppose that
\[
 3i\le2p-1,
 \qquad\text{equivalently}\qquad p\ge3r+2.
\]
Fix a nonzero morphism $\mu:X\otimes X\to X$, which is unique up to a
scalar.  Every bracket on $V\otimes X$ is uniquely of the form
\begin{equation}\label[equation]{eq:Vi-bracket}
 [v\otimes x,w\otimes y]=m(v,w)\otimes\mu(x,y)
\end{equation}
for a bilinear map $m:V\otimes V\to V$.

If $r=1$, so $i=3$, this is a Lie bracket if and only if $m$ is commutative
and associative.  If $r\ge2$, it is a Lie bracket if and only if
\begin{equation}\label[equation]{eq:Vi-identities}
 m(w,v)=(-1)^{r+1}m(v,w),
 \qquad
 m(m(v,w),u)=0
\end{equation}
for all $u,v,w\in V$.  Equivalently, if $i\equiv1\pmod4$, then $m$ is a
two-step nilpotent Lie bracket on $V$, while if $i\equiv3\pmod4$ and $i>3$,
then $m$ is a commutative associative product with $V^3=0$.
\end{enumerate}
Two such Lie algebra structures are isomorphic if and only if the
corresponding products $m$ lie in the same $\operatorname{GL}(V)$-orbit.
\end{theorem}

\begin{remark}
For even $i$, the fusion rule gives $\Hom(L_i\otimes L_i,L_i)=0$,
so every isotypic bracket vanishes. For $i=1$ one recovers ordinary
Lie algebra structures on $V$.
\end{remark}

The proof rests on the following recoupling calculation.

\begin{lemma}[Three cyclic trees]\label[lemma]{lem:three-cyclic-trees}
Let $X=L_{2r+1}$ and assume $p\ge3r+2$.  Fix a nonzero morphism
$\mu:X\otimes X\to X$, and define $T_1,T_2,T_3:X^{\otimes3}\to X$ by the
schematic formulas
\begin{align*}
 T_1(x,y,z)&=\mu(\mu(x,y),z),\\
 T_2(x,y,z)&=\mu(\mu(y,z),x),\\
 T_3(x,y,z)&=\mu(\mu(z,x),y).
\end{align*}
If $r=1$, then $T_1+T_2+T_3=0$, and this is the unique linear relation among
the three morphisms.  If $r\ge2$, then $T_1,T_2,T_3$ are linearly
independent.
\end{lemma}

\begin{proof} We will use that $\Verp$ is the semisimplification of the category of tilting modules over $SL_2$. The usual $SL_2$ tensor calculus gives
\begin{equation}\label[equation]{eq:mu-symmetry}
 \mu\circ c_{X,X}=(-1)^r\mu.
\end{equation}
Indeed, one may lift $X$ to $S^{2r}(k^2)$ and take $\mu$ to be the
unique (up to scalar) $SL_2$-equivariant bilinear map
$S^{2r}(k^2)\otimes S^{2r}(k^2)\to S^{2r}(k^2)$.

For every $s$ such that $L_{2s+1}$ occurs as a summand of $X\otimes X$,
fix nonzero morphisms
\[
\pi_s:X\otimes X\longrightarrow L_{2s+1}, \qquad \text {and} \qquad \nu_s:L_{2s+1}\otimes X\longrightarrow X,
\]
and let $B_s:X^{\otimes3}\to X$ be the  composite
\[
X^{\otimes3}
\xrightarrow{\pi_s\otimes\id_X}
L_{2s+1}\otimes X
\xrightarrow{\ \nu_s\ }
X.
\]
In particular, the $B_s$ span
distinct one-dimensional summands of $\Hom(X^{\otimes3},X)$, and are
therefore linearly independent; hence they form a basis of this Hom space. 

We now choose $\mu$ and all the maps $\pi_s,\nu_s$ to be Newton's
normalized projections, so that $B_r=T_1$.  The relation space is
unchanged by a common nonzero rescaling of the cyclic trees.  Write
\[
T_2=\sum_s f_sB_s.
\]
The recoupling formula
\cite[Proposition~1.5]{Newton} gives
\[
 f_0=\frac{(2r+1)!\,(2r)!^2}{(3r+1)!\,(r!)^3},\qquad
 f_1=-\frac{r+1}{4r}f_0.
\]
All factorials and scalar denominators are nonzero because
$p\ge3r+2$.  In particular, $f_0f_1\ne0$.

Put $\delta=(-1)^r$.  By \eqref{eq:mu-symmetry},
\[
 T_3=\delta T_2\circ c_{12}.
\]
The
transposition of the first two factors acts by
\begin{equation}\label[equation]{eq:Bs-symmetry}
	B_s\circ c_{12}=(-1)^sB_s.
\end{equation} Thus the coefficient of $B_s$ in $T_3$ is
$\delta(-1)^sf_s$. 

 Suppose now that 
$a_1T_1+a_2T_2+a_3T_3=0$.  For every $s\ne r$ with $f_s\ne0$, comparison of
the $B_s$-components gives
\[
 a_2+\delta(-1)^sa_3=0.
\]
If $r\ge2$, we may use $s=0$ and $s=1$.  Since $p\ne2$, the two equations
give $a_2=a_3=0$.  Since $T_1\ne0$, we get $a_1=0$.

If $r=1$, then $X=L_3$ with its standard Lie bracket, so
$T_1+T_2+T_3=0$.  As shown above, $f_0\ne0$, so $T_2$ has a nonzero
$B_0$-component, whereas $T_1=B_1$.  Thus $T_1$ and $T_2$ are independent,
and the Jacobi relation is the only relation.
\end{proof}

\begin{proof}[Proof of \cref{thm:Vi-classification}]
For odd $i$, the fusion rule gives
\[
 \dim\Hom_{\Verp}(L_i\otimes L_i,L_i)=
 \begin{cases}
 1,&3i\le2p-1,\\
 0,&3i>2p-1.
 \end{cases}
\]
This proves part \textup{(a)} and the asserted form of the bracket in part
\textup{(b)}.  Antisymmetry of the bracket implies the first identity in \eqref{eq:Vi-identities}.

The Jacobi identity on $u,v,w\in V$ is
\begin{align*}
 &m(m(v,w),u)\otimes T_1
 +m(m(w,u),v)\otimes T_2\\
 &\hspace{35mm}
 +m(m(u,v),w)\otimes T_3=0.
\end{align*}
For $r\ge2$, \cref{lem:three-cyclic-trees} makes the three coefficients
vanish separately.  This is equivalent to the second identity in
\eqref{eq:Vi-identities}, and the converse is immediate.  For $r=1$, the
unique relation among the trees says that the three coefficients are equal.
Since $m$ is commutative, this is precisely associativity.

Every operadic bracket obtained above has the PBW property: the object
$V\otimes L_i$ has no $L_2$-constituent, so the $p$-Jacobi obstruction of
\cite[Theorem~6.4]{EtingofPBW} vanishes. 
Every automorphism of $V\otimes X$ is $\phi\otimes\id_X$ with
$\phi\in\operatorname{GL}(V)$.  It preserves the bracket precisely when
it preserves $m$, proving the orbit statement.
\end{proof}

\begin{corollary}\label[corollary]{cor:Vi-parametrization}
Assume $r\ge2$ and $3i\le2p-1$, and put $Z=m(V,V)$.  Then
$Z\subseteq\{z\in V:m(z,V)=0\}$.  Hence $m$ is equivalently a surjection
\[
 \begin{cases}
 \wedge^2(V/Z)\longrightarrow Z,&i\equiv1\pmod4,\\[1mm]
 S^2(V/Z)\longrightarrow Z,&i\equiv3\pmod4.
 \end{cases}
\]
Conversely, a choice of a subspace $Z\subseteq V$ and such a surjection
defines a Lie algebra structure on $V\otimes L_i$.
\end{corollary}

In particular, for suitable multiplicity spaces $V$, nonabelian structures
on $V\otimes L_i$ exist whenever $L_i\otimes L_i\to L_i$ is nonzero. For $i\equiv1\pmod4$, one may take $V$ to be the
three-dimensional Heisenberg Lie algebra.  For $i\equiv3\pmod4$, $i>3$, one
may take $V=ke\oplus kz$ with $e^2=z$ and all products involving $z$ equal
to zero.  In both cases the resulting Lie algebra is nilpotent of class two.

\begin{remark}[Characteristic zero analogue]
Let $X=S^{2r}(\mathbb C^2)$, the irreducible $SL_2$-module of dimension
$2r+1$.  The same proof, without fusion truncation, gives the same
classification for every $r\ge1$.  Thus for every odd $i>3$ there are
nonabelian $SL_2$-equivariant Lie brackets on $V\otimes X$; for example,
when $i\equiv1\pmod4$ one may use any two-step nilpotent Lie bracket on $V$.
\end{remark}

\subsection{Anchored Lie algebras with one isotypic summand}

We use the anchor convention of \cref{def:anchored}.

\begin{theorem}\label[theorem]{thm:anchored-isotypic-classification}
Let $p\ge7$, let $i=4k+1$ with $5\le i\le p-2$, and put $X=L_i$.  Let
$(\g,\iota)$ be an anchored Lie algebra whose underlying object is
\[
 \g=\s\oplus(V\otimes X),
\]
with $\iota$ the inclusion of the first summand.

Fix a nonzero alternating morphism $\nu_i:X\otimes X\to\s$.  If
$3i\le2p-1$, also fix a nonzero symmetric morphism
$\mu_i:X\otimes X\to X$; if $3i>2p-1$, set $\mu_i=0$ and require
$m=0$.  Then the bracket on $V\otimes X$ has the unique form
\begin{equation}\label[equation]{eq:anchored-isotypic-bracket}
 [v\otimes x,w\otimes y]
 =Q(v,w)\nu_i(x,y)+m(v,w)\otimes\mu_i(x,y),
\end{equation}
where $Q\in S^2V^*$ and $m:\wedge^2V\to V$.

If $\dim V>1$, then $Q=0$.  Consequently, $V\otimes X$ is an ideal, and the
remaining possibilities are as follows:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $3i>2p-1$, then $V\otimes X$ is abelian;
\item if $3i\le2p-1$, then $m$ is an arbitrary two-step nilpotent Lie bracket
on $V$, i.e., $m(m(V,V),V)=0$.
\end{enumerate}
In either case, anchored isomorphism classes are the corresponding
$\operatorname{GL}(V)$-orbits.

If $\dim V=1$, then $m=0$.  A nonzero $Q$ is possible precisely in the
following cases:
\[
 i=5,
 \qquad\text{or}\qquad
 i=p-2\ \text{ with }\ p\equiv3\pmod4\text{ and }p\ge11.
\]
Up to anchored isomorphism, the resulting Lie algebras are respectively
\[
 \operatorname{Lie}_p(SL_3)=L_3\oplus L_5,
 \qquad
 \operatorname{Lie}_p(SO_{p-1})=L_3\oplus L_{p-2}.
\]
For all other $i$, one has $Q=0$ and obtains the semidirect product
$\s\ltimes X$ with abelian ideal $X$.
\end{theorem}

\begin{proof}
Since the anchored structure fixes the brackets on $\s\otimes\s$ and
$\s\otimes(V\otimes X)$, only the bracket of two elements of $V\otimes X$
remains.  The fusion rule gives
\[
 \dim\Hom_{\Verp}(X\otimes X,\s)=1.
\]
The corresponding morphism is alternating: in the usual $SL_2$ lift it
is the $(i-2)$-nd transvectant, and $i-2$ is odd.  Moreover,
\[
 \dim\Hom_{\Verp}(X\otimes X,X)=
 \begin{cases}
 1,&3i\le2p-1,\\
 0,&3i>2p-1,
 \end{cases}
\]
and in the first case the morphism is symmetric.  Skew-symmetry therefore
gives \eqref{eq:anchored-isotypic-bracket}, with $Q$ symmetric and $m$
alternating.

Suppose that $Q(v,v)\ne0$ for some $v\in V$.  Since $m(v,v)=0$, the subobject
\[
 \g_v:=\s\oplus(kv\otimes X)
\]
is an anchored Lie subalgebra.  It is simple.  Indeed, its two summands are
nonisomorphic simple $\s$-modules, $[\s,X]=X$, and the nonzero map
$[X,X]\to\s$ is an epimorphism.  Thus every nonzero ideal contains both
summands.

Newton's classification of simple anchored Lie algebras of length two
\cite[Theorem~4.7]{Newton}, translated from his indexing $L_j=L_{j+1}$ in
ours, now implies that for $i\equiv1\pmod4$ such a subalgebra can occur only
when $i=5$, or when $i=p-2$ and $p\equiv3\pmod4$.  These two Lie algebras are
linearly reductive: they are the principal Lie algebras associated to $SL_3$
and $SO_{p-1}$, respectively, and their Coxeter numbers are smaller than
$p$; see \cite[Theorem~3.3.2]{CEN} and \cite[Section~4]{EtingofHu}.

Assume now that $\dim V>1$.  If $Q\ne0$, then, since $p\ne2$, choose
$v_0\in V$ with $q:=Q(v_0,v_0)\ne0$.  The affine quadric
\[
 \mathcal Q_q=\{v\in V:Q(v,v)=q\}
\]
is infinite.  For every $v\in\mathcal Q_q$, the isomorphism
$kv_0\otimes X\to kv\otimes X$ gives a distinct anchored embedding
$\g_{v_0}\to\g$.  The source is linearly reductive by the preceding
paragraph.  But $\g$ is invariantless as an object, so this contradicts
\cite[Corollary~5.2]{Companion}.  Hence $Q=0$.

When $Q=0$, the summand $V\otimes X$ is an ideal.  Its bracket is classified
by \cref{thm:Vi-classification}.  Since $i\equiv1\pmod4$, this gives exactly
parts \textup{(a)} and \textup{(b)} above.  Conversely, every bracket listed
there defines an anchored semidirect product, since $\mu_i$ is
$\s$-equivariant.  An anchored isomorphism fixes $\s$ and acts on
$V\otimes X$ through an element of $\operatorname{GL}(V)$, which proves the
assertion about isomorphism classes.  If $\dim V=1$, then $m=0$, and the
assertion about $Q$ follows from Newton's theorem and rescaling the
one-dimensional summand.
\end{proof}

\begin{corollary}\label[corollary]{cor:anchored-L5-classification}
Let $p\ge7$ and let $(\g,\iota)$ be anchored with
\[
 \g=\s\oplus(V\otimes L_5).
\]
If $\dim V=1$, then $\g$ is either $\s\ltimes L_5$ or
$\operatorname{Lie}_p(SL_3)$.  If $\dim V>1$, then $V\otimes L_5$ is an
ideal.  It is abelian for $p=7$; for $p\ge11$, its brackets are in bijection
with two-step nilpotent Lie brackets on $V$.
\end{corollary}

\begin{remark}
The restriction to $i\equiv1\pmod4$ is essential for this argument.  When
$i\equiv3\pmod4$, the morphism $L_i\otimes L_i\to L_i$ is alternating,
so its multiplicity-space coefficient is symmetric.  Its value on
$v\otimes v$ need not vanish, and $\s\oplus(kv\otimes L_i)$ need not be a
Lie subalgebra.
\end{remark}

\subsection{Anchored Lie algebras of the form
\texorpdfstring{$L_3\oplus(X\otimes L_7)$}{L3 plus X tensor L7}}
\label{sec:pure-L7}

We give an exact description for every prime for which $L_7$ occurs.  For
$p=5,7$, $L_7$ is not a nonzero simple object of $\Verp$, so the only case
is $X=0$ and the algebra is $L_3$.  Hence assume $p\geq11$ and put
\[
 W=L_7.
\]
Fix nonzero alternating maps
\[
 \nu:\wedge^2W\longrightarrow L_3,
 \qquad
 \mu:\wedge^2W\longrightarrow W.
\]
Every anchored bracket on
\[
 \g_X=L_3\oplus(X\otimes W)
\]
has a unique expression
\begin{equation}\label[equation]{eq:pure-L7-bracket}
 [x\otimes u,y\otimes v]
 =q(x,y)\nu(u,v)+(x\circ y)\otimes\mu(u,v),
\end{equation}
where
\[
 q\in S^2X^*,
 \qquad
 \circ:S^2X\longrightarrow X
\]
is a commutative product.  Write $L_x(y)=x\circ y$.

\begin{theorem}[Exact multiplicity-space identities]\label[theorem]{thm:pure-L7-identities}
After suitable nonzero normalizations of $\nu$ and $\mu$, the Jacobi
identity for \eqref{eq:pure-L7-bracket} is equivalent to the following.

\begin{enumerate}
\item If $p=11$, then
\begin{align}
 q(x\circ y,z)&=q(x,y\circ z),\label[equation]{eq:p11-invariance}\\
 L_xL_y+L_yL_x&=q(x,y)\id_X.\label[equation]{eq:p11-Clifford}
\end{align}

\item If $p\geq13$, then \eqref{eq:p11-invariance} holds and
\begin{equation}\label[equation]{eq:large-p-identities}
 \begin{split}
 q(x,y)z=q(y,z)x=q(z,x)y
 &=(x\circ y)\circ z\\
 &=(y\circ z)\circ x=(z\circ x)\circ y
 \end{split}
\end{equation}
for all $x,y,z\in X$.
\end{enumerate}
Conversely, these identities define an anchored Lie algebra structure on
$\g_X$.  Two structures are isomorphic if and only if their pairs
$(q,\circ)$ are in the same $GL(X)$-orbit.
\end{theorem}

\begin{proof}
Use the normalized projections $P_{a,b}^{c}:S^a(k^2)\otimes S^b(k^2)\to S^c(k^2)$ of \cite[Section~1.1]{Newton}.  Here $W=S^6(k^2)$ before semisimplification.  Define the raw trees
\[
 A_1^0=P_{2,6}^{6}(P_{6,6}^{2}\otimes1),\qquad
 B_1=P_{6,6}^{6}(P_{6,6}^{6}\otimes1),
\]
with $A_2^0,A_3^0$ and $B_2,B_3$ obtained by cyclic permutation of the inputs.  In the first-pair basis indexed by the intermediate highest weight $r$, five rows of their coordinate matrix are
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|rrrrrr}
 r&A_1^0&A_2^0&A_3^0&B_1&B_2&B_3\\\hline
 0&0&9/14&-9/14&0&10/3&-10/3\\
 2&1&-11/28&-11/28&0&-10/9&-10/9\\
 4&0&27/140&-27/140&0&-2/9&2/9\\
 6&0&-27/280&-27/280&1&1/2&1/2\\
 10&0&33/392&33/392&0&-55/63&-55/63
\end{array}
\]
These entries follow by substitution in the associator formula \cite[Equation~(1.3)]{Newton}.  Every displayed channel survives for $p\geq13$.  The minor in the first five columns equals $-363/2744$, and the full six-tree relation is
\[
 \frac{280}{27}(A_1^0+A_2^0+A_3^0)+B_1+B_2+B_3=0.
\]
The omitted first-pair channels are $r=8,12$, when they survive.
On either channel the first cyclic tree is zero, while the other two
have opposite coefficients, by symmetry of the first pair.  Thus each
cyclic sum vanishes there separately.  The displayed rows therefore
verify the full relation, and the nonzero minor proves that it is the
only one.  Taking $\mu=P_{6,6}^{6}$ and $\nu=(140/27)P_{6,6}^{2}$ makes the actual anchor-channel trees $A_i=(280/27)A_i^0$, because the canonical action on $S^6(k^2)$ is $2P_{2,6}^{6}$.  The unique relation is then the sum of the six trees.

For $p=11$ only $r=0,2,4,6$ survive.  Take $\mu=P_{6,6}^{6}$ and $\nu=3P_{6,6}^{2}$, so $A_i=6A_i^0$.  Reducing those four rows modulo $11$ gives
\begin{equation}\label[equation]{eq:p11-recoupling-matrix}
\begin{array}{c|rrrrrr}
 &A_1&A_2&A_3&B_1&B_2&B_3\\\hline
 T_0&0&7&4&0&7&4\\
 T_2&6&0&0&0&5&5\\
 T_4&0&1&10&0&1&10\\
 T_6&0&5&5&1&6&6
\end{array}
\end{equation}
This matrix has rank three, and its kernel is generated by
\[
 B_1+A_2+A_3,\qquad B_2+A_1+A_3,\qquad B_3+A_1+A_2.
\]
Comparison of the coefficients of the Jacobi morphism gives \eqref{eq:p11-Clifford} in characteristic $11$, and the equality of all six coefficients in \eqref{eq:large-p-identities} for $p\geq13$.

For the output-$L_3$ component, put $T_1=P_{6,6}^{2}(P_{6,6}^{6}\otimes1)$ and let $T_2,T_3$ be its cyclic permutations.  The first two surviving first-pair rows are
\[
 \begin{array}{c|rrr}
 r&T_1&T_2&T_3\\\hline
 4&0&1&-1\\
 6&1&-1/2&-1/2
 \end{array}.
\]
For $p\geq13$ there is also the row $r=8$, equal to $(0,-11/14,11/14)$.  Thus the rank is two and the unique relation is $T_1+T_2+T_3=0$ for every prime under consideration.  The output-$L_3$ part of Jacobi therefore makes the three coefficients $q(x\circ y,z)$, $q(y\circ z,x)$, and $q(z\circ x,y)$ equal.  Since $q$ and $\circ$ are symmetric, this is precisely \eqref{eq:p11-invariance}.  The converse follows by substituting all these coefficient identities into Jacobi.  Finally, $\g_X$ has no $L_2$ constituent, so it satisfies PBW by \cite[Theorem~6.4]{EtingofPBW}.
\end{proof}

\subsubsection{Characteristic 11}

Put $n(x)=\frac12q(x,x)$.  From \eqref{eq:p11-Clifford},
\begin{equation}\label[equation]{eq:Lx-square}
 L_x^2=n(x)\id_X.
\end{equation}
Together with \eqref{eq:p11-invariance}, this implies
\begin{equation}\label[equation]{eq:norm-composition}
 n(x\circ y)=n(x)n(y).
\end{equation}
Thus, when $q$ is nondegenerate, $(X,\circ,n)$ is a commutative symmetric
composition algebra: its norm is multiplicative, and the polar form
satisfies \eqref{eq:p11-invariance}.

\begin{proposition}[Structure in characteristic 11]\label[proposition]{prop:p11-pure-structure}
Every pair $(q,\circ)$ satisfying
\eqref{eq:p11-invariance}--\eqref{eq:p11-Clifford} is of exactly one of
the following forms, up to isomorphism.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $q=0$ and $(X\circ X)\circ X=0$.  Thus $(X,\circ)$ is any
commutative associative algebra with $X^3=0$, not necessarily unital.
\item $X=ke\oplus R$, where $R$ is an arbitrary finite-dimensional vector
space, and
\begin{equation}\label[equation]{eq:p11-rank-one-model}
\begin{gathered}
 e^2=e,\qquad e\circ r=-r,\qquad r\circ s=0
 \quad(r,s\in R),\\
 q(e,e)=2,\qquad q(e,R)=q(R,R)=0.
\end{gathered}
\end{equation}
Here $R=\rad q$, and $q$ has rank one.  The case $R=0$ is allowed.
\item $X=ke\oplus ku$ and
\begin{equation}\label[equation]{eq:two-dimensional-composition}
 e^2=e,\qquad e\circ u=-u,\qquad u^2=e,
\end{equation}
with
\[
 q(e,e)=2,\qquad q(e,u)=0,\qquad q(u,u)=-2.
\]
Here $q$ is nondegenerate of rank two.
\end{enumerate}
In particular, a rank-two form has zero radical, and a nonzero degenerate
form has precisely the model \eqref{eq:p11-rank-one-model} with $R\ne0$.

The anchored Lie algebra $\g_X$ is simple if and only if $q$ is
nondegenerate.  For $X=0$, this gives $\g_X=\s$.  For $X\ne0$, the
simple cases are
\[
 \operatorname{Lie}_{11}(SO_5)=L_3\oplus L_7
 \quad\text{and}\quad
 \operatorname{Lie}_{11}(SO_8)=L_3\oplus2L_7,
\]
corresponding to \textup{(b)} with $R=0$ and to \textup{(c)}, respectively.
\end{proposition}

\begin{proof}
The three cyclic instances of \eqref{eq:p11-Clifford}, applied to a
third vector, give
\begin{equation}\label[equation]{eq:p11-triple-product}
 2(x\circ y)\circ z
 =q(x,z)y+q(y,z)x-q(x,y)z.
\end{equation}
If $q=0$, this is exactly the zero-triple-product condition in
\textup{(a)}.  Conversely, that condition implies both
\eqref{eq:p11-invariance} and \eqref{eq:p11-Clifford} when $q=0$.

Assume $q\ne0$, and put $R=\rad q$.  Invariance gives
$R\circ X\subseteq R$.  Choose $a$ with $n(a)\ne0$.
By \eqref{eq:Lx-square}, $L_a$ is invertible.  For $r,s\in R$,
\eqref{eq:p11-triple-product} gives $L_a(r\circ s)=0$, so $R^2=0$.
The identities descend to $\overline X=X/R$, where the induced form is
nondegenerate.

We first find an idempotent in $\overline X$.  If $\overline x^2=0$
for a nonzero $\overline x$, then
$L_{\overline x}^2=n(\overline x)\id$ gives
$n(\overline x)=0$.  Applying the polarized identity for
$\overline x,\overline y$ to $\overline x$ then gives
$q(\overline x,\overline y)\overline x=0$ for every $\overline y$,
contradicting nondegeneracy.  Thus squaring has no nonzero zero on
$\overline X$.  By \cref{top:lem:eigenline}, an eigenline for squaring
has a nonzero eigenvalue.  Rescaling gives an idempotent
$\overline e$ with $n(\overline e)=1$.

Lift $\overline e$ to $x\in X$, and put $r=x^2-x\in R$.
Then $n(x)=1$, $x^3=x$, and $x\circ r=-r$.
Since $R^2=0$ and $3$ is invertible,
\[
 e=x+\tfrac13r
\]
is an idempotent with $n(e)=1$.  Taking $x=y=e$ in
\eqref{eq:p11-triple-product} gives, for every $z\in X$,
\begin{equation}\label[equation]{eq:p11-idempotent-action}
 e\circ z=q(e,z)e-z.
\end{equation}
Write $X=ke\oplus E$, where $E=e^\perp$.  Thus $e\circ u=-u$ for
$u\in E$.  The polarized identity for $e,u$, applied to $v\in E$,
gives $e\circ(u\circ v)=u\circ v$.  By
\eqref{eq:p11-idempotent-action}, the $+1$ eigenspace of $L_e$ is $ke$.
Invariance therefore implies
\[
 u\circ v=-\tfrac12q(u,v)e\qquad(u,v\in E).
\]
Now $L_u^2v=n(u)v$ becomes
\begin{equation}\label[equation]{eq:p11-complement-rank}
 q(u,v)u=q(u,u)v\qquad(u,v\in E).
\end{equation}
If $q|_E\ne0$, choose $u\in E$ with $q(u,u)\ne0$.
Equation~\eqref{eq:p11-complement-rank} forces $E=ku$.
Rescaling $u$ so that $q(u,u)=-2$ gives \textup{(c)}, and $R=0$.
If $q|_E=0$, then $E=R$, giving \textup{(b)}.
Both displayed models directly satisfy invariance and
\eqref{eq:p11-Clifford}.  This proves the classification of pairs.

Finally, if $q$ is degenerate, the nonzero subobject $R\otimes L_7$
is a proper ideal of $\g_X$.  If $q$ is nondegenerate, a proper ideal
cannot contain $L_3$, since its adjoint action generates $X\otimes L_7$.
Such an ideal has the form $Y\otimes L_7$ with $q(Y,X)=0$, so $Y=0$.
This proves the simplicity criterion.  The identifications of the two
nonzero simple cases are \cite[Theorems~4.7 and~5.1]{Newton}.
\end{proof}

In the rank-one model, $R\otimes L_7$ is an abelian ideal, and the
subalgebra $L_3\oplus(ke\otimes L_7)$ splits the quotient onto
$\operatorname{Lie}_{11}(SO_5)$.  For $R\ne0$, this describes the nonsimple algebras as split extensions
with the action specified by
\eqref{eq:p11-rank-one-model}.

\subsubsection{Characteristics at least 13}

\begin{proposition}[Structure for $p\geq13$]\label[proposition]{prop:large-p-pure-structure}
Assume $p\geq13$.
\begin{enumerate}
\item If $\dim X>1$, then $q=0$ and every triple product vanishes:
\[
 (X\circ X)\circ X=0.
\]
Thus $(X,\circ)$ is a commutative associative algebra with $X^3=0$, and
$X\otimes L_7$ is an ideal of $\g_X$.
\item If $q\ne0$, then $\dim X=1$.  Up to isomorphism there is one such
nonzero structure, and it is the simple algebra
\[
 \operatorname{Lie}_p(SO_5)=L_3\oplus L_7.
\]
\item Hence a simple anchored algebra $\g_X$ with $X\ne0$ satisfies
\[
 \boxed{\dim X=1.}
\]
\end{enumerate}
\end{proposition}

\begin{proof}
If $q(x,y)\ne0$, then \eqref{eq:large-p-identities} gives, for every
$z\in X$,
\[
 z=\frac{q(y,z)}{q(x,y)}x.
\]
Thus $q\ne0$ forces $\dim X=1$.  If $\dim X>1$, then $q=0$ and
\eqref{eq:large-p-identities} gives all triple products equal to zero.
When $X=k e$, write $e^2=ae$ and $q(e,e)=b$.  The identities give
$b=a^2$.  The case $a=0$ is the semidirect product with abelian ideal
$L_7$; if $a\ne0$, rescaling $e$ gives the unique simple structure, which
Newton identifies with $\operatorname{Lie}_p(SO_5)$.
\end{proof}

\begin{corollary}\label[corollary]{cor:pure-L7-simple}
If $X=0$, then $\g_X=L_3$.  If $X\ne0$ and $\g_X$ is simple, its
isomorphism class is one of
\begin{equation}\label[equation]{eq:pure-L7-simple-summary}
\begin{array}{c|l}
 p&\text{simple anchored structures on }L_3\oplus(X\otimes L_7),\ X\ne0\\\hline
 11&\operatorname{Lie}_{11}(SO_5)\ (\dim X=1),\quad
     \operatorname{Lie}_{11}(SO_8)\ (\dim X=2)\\
 p\ge13&\operatorname{Lie}_p(SO_5)\ (\dim X=1).
\end{array}
\end{equation}
The identifications are those of \cite[Theorems~4.7 and~5.1]{Newton}.
The identities in \cref{thm:pure-L7-identities} also classify the
possibly nonsimple structures.  Their isomorphisms are precisely the
linear isomorphisms preserving both the form and the product.
\end{corollary}

\section{Anchored modules for the Hamiltonian Lie algebra}
\label{sec:anchored-Hamiltonian}

Throughout this section $p\ge7$ and all representations are anchored.
The summand $L_2\subset H_p$ is abelian, so
\cref{lem:no-abelian-linearly-reductive} excludes linear reductivity.
We use the highest-weight and gradability theorems of
\cite[Section~6]{Companion} to describe the simple modules, then
compute their projective multiplicities by relative PBW.

\subsection{The Hamiltonian algebra}

\begin{example}\label[example]{ex:Hamiltonian-Hp}
Let $p\ge7$.  The symmetric algebra
\[
 S(L_2)=\one\oplus L_2\oplus L_3\oplus\cdots\oplus L_{p-1}
\]
is a Poisson algebra because $L_2$ is symplectic.  Its Poisson center
is $\one$: bracketing with the linear Hamiltonians is the differential,
which is nonzero on each positive symmetric degree $1,\ldots,p-2$.
Thus the Hamiltonian action induces an embedding
$S(L_2)/\one\hookrightarrow\underline{\End}(S(L_2))$.
This gives the PBW property by
\cite[Propositions~4.7 and~7.7]{EtingofPBW}.  Hence
\[
 \widetilde H_p:=S(L_2)/\one
 =L_2\oplus L_3\oplus\cdots\oplus L_{p-1}
\]
is the Lie algebra of Hamiltonian vector fields.  Its derived Lie algebra is
\begin{equation}\label[equation]{eq:derived-Hp}
 H_p:=[\widetilde H_p,\widetilde H_p]
 =L_2\oplus L_3\oplus\cdots\oplus L_{p-2}.
\end{equation}
It is $\mathbb Z$-graded by $\deg L_i=i-3$.  The Lie algebra $H_p$ is
simple but not strongly semisimple.

For $p=7$, the Lie algebra $H_7$ is also constructed in
\cite[Subsection~3.10]{Newton} from the Hamiltonian Lie superalgebra $H(5)$.
This example was communicated to Newton by P.~Etingof.  In Newton's indexing
its underlying object is $L_1\oplus L_2\oplus L_3\oplus L_4$.

The Poisson bracket has symmetric degree $-2$.  A bracket with values in
$L_{p-1}=S^{p-2}(L_2)$ could only come from
$L_i\otimes L_j$ with $i+j=p+2$.  But the fusion rules, equivalently the $p$-triangle condition in
\cite[Subsection~1.1]{Newton}, show that $L_{p-1}$ occurs in
$L_i\otimes L_j$ only when $i+j=p$.  Hence the
$L_{p-1}$-component of the bracket is zero, so
\[
 [\widetilde H_p,\widetilde H_p]
 \subseteq L_2\oplus\cdots\oplus L_{p-2}.
\]
Conversely, the bracket maps
\[
 \{L_2,L_i\}\longrightarrow L_{i-1},
 \qquad 3\le i\le p-1,
\]
are nonzero.  Thus every summand $L_2,\ldots,L_{p-2}$ belongs to the
derived algebra, proving \eqref{eq:derived-Hp}.

To prove simplicity, observe that the summands in \eqref{eq:derived-Hp} are
pairwise nonisomorphic. Hence every nonzero ideal contains some $L_i$.  Repeated
bracketing with $L_2$ moves from $L_i$ to $L_2$.  Since $p\ge7$, the
summand $L_4$ belongs to $H_p$, and the maps
\[
 \{L_4,L_i\}\longrightarrow L_{i+1},
 \qquad 2\le i\le p-3,
\]
are nonzero.  Hence an ideal containing $L_2$ contains every summand of
$H_p$.  Therefore $H_p$ is simple.  The nonvanishing of these bracket maps
may be checked using symplectic coordinates $x,y$ and the schematic
formulas
\[
 \{x,x^{i-2}y\}=x^{i-2},
 \qquad
 \{x^3,x^{i-2}y\}=3x^i,
\]
in the indicated ranges.  The upper bound $i\le p-3$ in the second formula
is essential: $L_4\otimes L_{p-2}$ does not contain $L_{p-1}$.

Set
\[
 \nplus=L_4\oplus\cdots\oplus L_{p-2}.
\]
The same bracket calculation gives
\[
 H_p^{\nplus}=L_{p-2},
 \qquad
 [\nplus,H_p]=L_3\oplus\cdots\oplus L_{p-2}.
\]
Therefore
\[
 (H_p^*)^{\nplus}
 \cong(H_p/[\nplus,H_p])^*
 \cong L_2.
\]
Since $L_{p-2}\not\cong L_2$, the adjoint module $H_p$ is not isomorphic
to its dual.  By \cite[Proposition~4.4]{Companion}, it has no nonzero invariant
bilinear form, and in particular is not strongly semisimple.  For $p=7$,
the vanishing of the Killing form is also proved in
\cite[Proposition~3.11]{Newton}.  Since $H_p$ is invariantless, it gives a
negative answer to \cite[Question~4.6]{CEO}.

For $p=5$, the derived algebra is $L_2\oplus L_3$, and $L_2$ is a proper
ideal.  Thus the assumption $p\ge7$ is necessary for simplicity.
\end{example}

\subsection{Verma modules and the classification statement}
Put $U=L_2$ and
\begin{equation}\label[equation]{eq:A}
 A=S(U)=\bigoplus_{d=0}^{p-2}L_{d+1},\qquad S^dU=L_{d+1}.
\end{equation}
By \cref{ex:Hamiltonian-Hp}, the derived algebra of $A/\one$ is
\begin{equation}\label[equation]{eq:H}
 H_p=L_2\oplus\cdots\oplus L_{p-2}.
\end{equation}

Give $H_p$ the Lie grading
\begin{equation}\label[equation]{eq:Lie-grading}
 \deg L_j=j-3.
\end{equation}
Thus
\[
 \nminus=L_2,\qquad \mathfrak h=L_3,\qquad
 \nplus=L_4\oplus\cdots\oplus L_{p-2},\qquad
 \bplus=L_3\oplus\nplus.
\]
The subalgebra $\nplus$ is generated by $L_4$: the Poisson bracket maps
\[
 \{L_4,L_j\}\longrightarrow L_{j+1},\qquad 4\leq j\leq p-3,
\]
are nonzero.

Every $L_i$ is regarded as a $\bplus$-module by its canonical $L_3$-action
and by letting $\nplus$ act trivially.  Define
\begin{equation}\label[equation]{eq:Mi}
 M_i:=\Ind_{\bplus}^{H_p}L_i.
\end{equation}
PBW gives
\begin{equation}\label[equation]{eq:PBW-Mi}
 M_i\cong S(L_2)\otimes L_i=A\otimes L_i.
\end{equation}
We use the \emph{PBW depth} $d\geq0$:
\begin{equation}\label[equation]{eq:depth}
 M_i[d]:=S^d(L_2)\otimes L_i=L_{d+1}\otimes L_i,
 \qquad 0\leq d\leq p-2.
\end{equation}
Thus PBW depth $d$ is genuine module degree $-d$.  For every graded module
$X$, we use the standard shift $X\langle s\rangle$ for which a composition
factor in degree $d$ moves to degree $d+s$.  Thus shifting $r$ steps deeper
is the grading shift $\langle-r\rangle$.

To avoid confusing the simple objects $L_i\in\Verp$ with simple
$H_p$-modules, denote the latter by $\cL_i$.

\begin{theorem}[Classification]\label[theorem]{thm:classification}
Up to isomorphism, the finite-dimensional irreducible anchored $H_p$-modules
are exactly
\[
 \cL_1,\cL_2,\ldots,\cL_{p-1}.
\]
They are characterized by
\begin{equation}\label[equation]{eq:highest-type}
 (\cL_i)^{\nplus}\cong L_i.
\end{equation}
The following identifications with $H_p$ and $H_p^*$ are initially
ungraded:
\begin{equation}\label[equation]{eq:simple-list}
 \boxed{
 \begin{aligned}
  \cL_1&=\one &&\text{with zero action},\\
  \cL_2&\cong H_p^*\cong \eps\otimes H_p,
       \qquad \eps:=L_{p-1},\\
  \cL_i&=M_i &&(3\leq i\leq p-3),\\
  \cL_{p-2}&\cong H_p &&\text{with the adjoint action},\\
  \cL_{p-1}&=\eps &&\text{with zero action}.
 \end{aligned}}
\end{equation}
Every ungraded irreducible anchored module admits a grading, unique up to an
overall shift.  Hence every ungraded simple quotient of $M_i$ is the graded
simple quotient $\cL_i$.

For $3\leq i\leq p-3$, the underlying depth-graded object of $\cL_i=M_i$ is
\begin{equation}\label[equation]{eq:generic-character}
 \cL_i[d]=L_{d+1}\otimes L_i
 =\bigoplus_{\substack{
 c=|d+1-i|+1\\ c\equiv d+i\pmod2}}^{
 \min(d+i,\,2p-d-i-2)}L_c,
 \qquad 0\leq d\leq p-2,
\end{equation}
where the index $c$ increases by $2$.  With $\deg L_j=j-3$ on $H_p$ and the dual grading on $H_p^*$,
our highest-degree-zero normalization is
\[
 \cL_{p-2}\cong H_p\langle-(p-5)\rangle,
 \qquad \cL_2\cong H_p^*\langle-1\rangle.
\]
Thus the two nontrivial exceptional simples have
\begin{equation}\label[equation]{eq:exceptional-simple-gradings}
 \cL_2[d]=L_{d+2},\qquad
 \cL_{p-2}[d]=L_{p-2-d},
 \qquad 0\leq d\leq p-4.
\end{equation}

Finally,
\begin{equation}\label[equation]{eq:epsilon-symmetry}
 \cL_{p-i}\cong\eps\otimes\cL_i,
 \qquad
 M_{p-i}\cong\eps\otimes M_i.
\end{equation}
\end{theorem}

\begin{remark}[Scope]\label[remark]{rem:Hamiltonian-scope}
In the full module category every $L_i$ is simple with zero
$H_p$-action. Such a module is anchored exactly when the canonical
$L_3$-action vanishes, which happens for $i=1,p-1$. There is a second
distinction for $\widetilde H_p$: its positive part also contains
$L_{p-1}$, whose bracket with $L_2$ has image $L_{p-2}$.
\end{remark}

Formula \eqref{eq:generic-character} follows from \eqref{eq:Verp-fusion}.

\subsection{The grading is outer, but all simple modules are gradable}

The grading derivation $D$ is
\begin{equation}\label[equation]{eq:D}
 D|_{L_j}=(j-3)\operatorname{id}_{L_j}.
\end{equation}

\begin{proposition}\label[proposition]{prop:outer}
The grading of $H_p$ is not inner.
\end{proposition}

\begin{proof}
An external inner derivation is obtained from a classical
point $\one\to H_p$.  But
\[
 \Hom_{\Verp}(\one,H_p)=0.
\]
In particular, there is no grading element in
$(H_p)_0=L_3$.  Since $D\neq0$, it is outer.
\end{proof}

Nevertheless the grading integrates to an action of $\mathbb G_m$ by
Lie-algebra automorphisms,
\begin{equation}\label[equation]{eq:grading-torus}
 \phi_t|_{L_j}=t^{j-3}\operatorname{id}_{L_j}.
\end{equation}

By \cite[Lemma~6.16]{Companion}, a simple ungraded module over a finite
graded algebra object in $\Verp$ admits a grading, unique up to shift.

\begin{remark}\label[remark]{rem:finite-U}
The lemma applies to $B=U(H_p)$.  Indeed, PBW gives
$\operatorname{gr}U(H_p)=S(H_p)$, and $S(X)$ is finite for every
nontrivial simple $X\in\Verp$.  Consequently $U(H_p)$ is a finite object.
In particular, its module category has only finitely many simple objects.

The automorphisms \eqref{eq:grading-torus} act trivially on $L_3$, so the
argument preserves the anchored condition.
\end{remark}

A useful consequence is that graded simplicity and ungraded simplicity
coincide in the present calculation.  Indeed, after grading a simple target,
any homomorphism from a finite graded module is the sum of its homogeneous
components, and every homogeneous component is again a module homomorphism.

\subsection{The action on the Verma modules}

For the calculation, lift $U$ to the standard tilting $SL_2$-module
and choose symplectic coordinates $x,y$ with $\{x,y\}=1$.  The formulas
below describe morphisms on the surviving fusion summands.  For
$q\in S^2U=L_3$, $u\in U$, $f\in S^3U=L_4$, $P\in S^dU$, and
$v\in L_i=S^{i-1}U$, the action on $M_i=A\otimes L_i$ is determined by
\begin{align}
 u\cdot(P\otimes v)&=uP\otimes v,\label[equation]{eq:nminus-action}\\
 q\cdot(P\otimes v)&=\{q,P\}\otimes v+P\otimes\{q,v\},
 \label[equation]{eq:h-action}\end{align}
and
\begin{equation}\label[equation]{eq:cubic-action}
 \begin{split}
 f\cdot(P\otimes v)
 &=\sum_{a=x,y}\partial_aP\otimes\{\{f,a\},v\}\\
 &\quad+\frac12\sum_{a,b=x,y}
   \bigl(\{\{f,a\},b\}\,\partial_a\partial_bP\bigr)\otimes v.
 \end{split}
\end{equation}
Here $\{f,a\}\in S^2U=L_3$ acts on $L_i$ by the canonical action, and
$\{\{f,a\},b\}\in U$ multiplies the first factor.  Formula
\eqref{eq:cubic-action} is simply the result of commuting a cubic
Hamiltonian through a symmetric product of elements of $\nminus=U$.
Since $\nplus$ is generated by $L_4$, it detects all singular vectors.

\subsection{Singular vectors}

For a depth-graded module $X$, write $L_j[d]$ for a copy of $L_j$ in PBW
depth $d$.

\begin{lemma}[Singular-vector calculation]\label[lemma]{lem:singular}
For $p\geq7$ one has
\begin{equation}\label[equation]{eq:singular-list}
 M_i^{\nplus}=\begin{cases}
 L_1[0]\oplus L_2[1]\oplus L_{p-1}[p-2],&i=1,\\
 L_2[0]\oplus L_1[1]\oplus L_2[2],&i=2,\\
 L_i[0],&3\leq i\leq p-3,\\
 L_{p-2}[0]\oplus L_{p-1}[1]\oplus L_{p-2}[2],&i=p-2,\\
 L_{p-1}[0]\oplus L_{p-2}[1]\oplus L_1[p-2],&i=p-1.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
It is enough first to treat $1\leq i\leq(p-1)/2$.  Put $m=i-1$.  The
fusion summands in
$S^dU\otimes S^mU$ are indexed by
\begin{equation}\label[equation]{eq:k-range}
 k_0:=\max(0,d+m+2-p)\leq k\leq\min(d,m),
\end{equation}
and the $k$-th summand is $L_{d+m-2k+1}$.  Before semisimplification, a
highest vector for this summand is
\begin{equation}\label[equation]{eq:w-dmk}
 w_{d,m,k}
 =x_1^{d-k}x_2^{m-k}(x_1y_2-y_1x_2)^k.
\end{equation}
Let $D_f$ denote the operator in \eqref{eq:cubic-action}.  A direct
calculation with $f=y^3$ gives
\begin{equation}\label[equation]{eq:Cj-expansion}
 D_{y^3}w_{d,m,k}
 =\sum_{j=0}^{k+1}C_j x_1^{d-1-j}y_1^j
 x_2^{m-k-1+j}y_2^{k+1-j},
\end{equation}
where terms with a negative exponent are omitted and
\begin{equation}\label[equation]{eq:Cj}
 C_j=3(-1)^j(d-j)
 \left[
 2\binom{k}{j}(m-k+j)
 -\binom{k}{j-1}(d-j+1)
 \right].
\end{equation}

For completeness, we record how the fusion boundary is checked.  Let
$T_\ell:S^aU\otimes S^bU\to S^{a+b-2\ell}U$ be the $\ell$-th transvectant,
\begin{equation}\label[equation]{eq:transvectant}
 T_\ell=
 \left.
 \sum_{s=0}^{\ell}(-1)^s\binom{\ell}{s}
 \partial_{x_1}^{\ell-s}\partial_{y_1}^{s}
 \partial_{x_2}^{s}\partial_{y_2}^{\ell-s}
 \right|_{(x_1,y_1)=(x_2,y_2)=(x,y)}.
\end{equation}
On the highest vector of the $\ell$-th Clebsch--Gordan channel it has value
\begin{equation}\label[equation]{eq:T-normalization}
 T_\ell\bigl(x_1^{a-\ell}x_2^{b-\ell}
 (x_1y_2-y_1x_2)^\ell\bigr)
 =\ell!\prod_{r=0}^{\ell-1}(a+b-2\ell+2+r)\,x^{a+b-2\ell}.
\end{equation}
For a fusion-admissible channel every factor in
\eqref{eq:T-normalization} lies between $1$ and $p-1$, so $T_\ell$ is a
nonzero projection in $\Verp$.  The decomposition at each fixed depth is multiplicity-free.
Put $h=d+m-2k$ and $h'=d+m-1-2\ell$.  A target channel can contribute only if
\[
 \max(0,d+m+1-p)\leq\ell\leq\min(d-1,m)
\]
and the triple $(3,h,h')$ satisfies the $p$-triangle condition
\[
 |3-h|\leq h'\leq3+h,\qquad
 3+h+h'\leq2p-4,\qquad 3+h+h'\equiv0\pmod2.
\]

Only $\ell=k-2,k-1,k,k+1$ can occur.  We retain a target channel
only when both its fusion range and these $p$-triangle conditions hold.
Testing $y^3$ on the highest vector detects the entire action on a
simple domain channel: for every admissible component of
$S^3U\otimes S^hU$, the corresponding projection of $y^3\otimes x^h$
is nonzero.  Its transvectant coefficient is, up to sign,
\[
 \frac{3!}{(3-r)!}\frac{h!}{(h-r)!},
 \qquad 0\le r\le\min(3,h),
\]
and none of these factors vanishes modulo $p$.
Thus vanishing of all the tested admissible target projections is
equivalent to singularity of that domain summand.

Depth zero is singular by induction.  Assume first that $m\ge2$ and
$d>0$.  We exhibit a nonzero admissible projection in every case.

Suppose $k<m$.  If $d\ge k+2$, use $\ell=k+1$.
Direct differentiation gives the integer identity
\begin{equation}\label[equation]{eq:boundary-projection-1}
 \begin{split}
 T_{k+1}D_{y^3}w_{d,m,k}
 &=3(k+1)!(d-k)(d-k-1)(m-k)\\
 &\quad\cdot\prod_{r=0}^{k-1}(d+m-2k+2+r)\,
 x^{d+m-2k-3}.
 \end{split}
\end{equation}
The target has $h'=h-3\ge0$.  The domain fusion bound gives
$d+m-k\le p-2$, so the target fusion bound and the $p$-triangle
condition both hold.  Every coefficient factor is between $1$ and
$p-1$; the largest factor in the product is $d+m-k+1\le p-1$.
This projection is therefore nonzero, including at the boundary
$d+m=p-2$, $k=0$.

The remaining cases with $k<m$ are $d=k$ and $d=k+1$.
Here $d\le m$, so the target tensor product has total highest weight
at most $2m-1\le p-4$.  For every classical Clebsch--Gordan action channel,
\[
 3+h+h'\le2m+4\le p+1\le2p-4.
\]
Thus no such action channel is removed by semisimplification.
The coefficient $C_0=6d(m-k)$ in \eqref{eq:Cj} is nonzero, proving
nonvanishing in these cases as well.

Now suppose $k=m$.  For $m\le d\le p-3$, the channel $\ell=m-2$
is admissible and
\begin{equation}\label[equation]{eq:lower-projection-km}
 T_{m-2}D_{y^3}w_{d,m,m}
 =-3m!\prod_{r=0}^{m-3}(d+2-r)\,x^{d-m}y^3.
\end{equation}
The empty product is $1$.  Each factor is nonzero modulo $p$.
To verify this identity, put $\Delta=x_1y_2-y_1x_2$ and $h=d-m$.
Since
\[
 D_{y^3}=3y_1\partial_{x_1}^2
          +6y_2\partial_{x_1}\partial_{x_2},
\]
one obtains
\[
 D_{y^3}(x_1^h\Delta^m)
 =3h(h-1)x_1^{h-2}y_1\Delta^m
  -3m(m-1)x_1^hy_1y_2^2\Delta^{m-2}.
\]
The first term vanishes after applying $T_{m-2}$ and restricting to the
diagonal.  The contraction in the second term gives
\eqref{eq:lower-projection-km}.  Terms with $h(h-1)=0$ are omitted
when $h=0,1$.
At $d=p-2$, use instead the admissible channel $\ell=m-1$:
\begin{equation}\label[equation]{eq:boundary-projection-2}
 T_{m-1}D_{y^3}w_{p-2,m,m}
 \equiv6(-1)^m(m+2)m!(m-1)!\,x^{p-m-3}y^2\pmod p.
\end{equation}
Its coefficient is nonzero for $2\le m\le(p-3)/2$.
This proves that no positive-depth singular summand occurs for
$3\le i\le(p-1)/2$.

For $m=0$, the action on the unique depth-$d$ summand is
$3d(d-1)x^{d-2}y$.  It vanishes at $d=0,1$ and is nonzero for
$2\le d\le p-3$, where the action channel is admissible.
At $d=p-2$, the relevant morphism
$L_4\otimes L_{p-1}\to L_{p-2}$ is zero by the fusion rule.
This gives the first line of \eqref{eq:singular-list}.

For $m=1$, the upper channel $k=0$ is nonzero at every positive depth
where it exists.  At $d=1$ this follows directly from $C_0=6$; at
$d\ge2$ use \eqref{eq:boundary-projection-1} with $k=0$.
The lower channel $k=1$ has zero action at $d=1,2$.  For
$3\le d\le p-2$, its admissible projection is
\begin{equation}\label[equation]{eq:m1-lower-projection}
 T_1D_{y^3}w_{d,1,1}
 =3d(d-1)(d-2)x^{d-3}y\ne0.
\end{equation}
At $d=p-2$ the coefficient is $-72$ modulo $p$.
The only positive-depth singular summands are therefore $L_1[1]$
and $L_2[2]$, as asserted in the second line.

The supplement \cite{RestrictionChecks} includes the integer
transvectant checks and an exhaustive admissible-channel check for the
primes $7\le p\le43$.  The formulas and factor bounds above prove the
statement for every $p\ge7$.

Finally, $\eps=L_{p-1}$ is an invertible trivial $H_p$-module and
$\eps\otimes L_i\cong L_{p-i}$.  The universal property of induction gives
\[
 M_{p-i}\cong\eps\otimes M_i.
\]
Tensoring the first half of the calculation by $\eps$ gives the remaining
lines of \eqref{eq:singular-list}.
\end{proof}

\subsection{Proof of the classification theorem}

We first identify the two nontrivial exceptional simples.  The Poisson
bracket gives
\begin{equation}\label[equation]{eq:adjoint-invariants}
 H_p^{\nplus}=L_{p-2},
 \qquad
 [\nplus,H_p]=L_3\oplus\cdots\oplus L_{p-2}.
\end{equation}
Indeed, bracketing with $L_4$ moves every $L_j$, $j\leq p-3$, one step up,
while the top summand $L_{p-2}$ is killed.  Since $H_p$ is simple, its
adjoint module is simple.  Moreover,
\begin{equation}\label[equation]{eq:dual-invariants}
 (H_p^*)^{\nplus}
 \cong(H_p/[\nplus,H_p])^*
 \cong L_2,
\end{equation}
Thus $H_p^*$ is a simple module generated by an $\nplus$-fixed copy of
$L_2$.  Tensoring the adjoint module by $\eps$ gives another simple module
with the same property, since
$\eps\otimes L_{p-2}=L_2$.  After shifting their highest nonzero degrees to zero, both are
graded-simple quotients of $M_2$.  The graded-simple quotient of a Verma module is unique by
\cite[Theorem~6.3]{Companion};
hence
\begin{equation}\label[equation]{eq:Hdual-epsilon-H}
 H_p^*\langle-1\rangle
 \cong\eps\otimes H_p\langle-(p-5)\rangle.
\end{equation}
In particular $H_p^*\cong\eps\otimes H_p$ after forgetting the grading.

For $3\leq i\leq p-3$, Lemma~\ref{lem:singular} implies that $M_i$ has no
proper nonzero graded submodule.  Indeed, the smallest-depth nonzero
component of such a submodule would be killed by $\nplus$ and would give a
positive-depth singular vector.  Hence $M_i$ is graded simple.  It is also
simple as an ungraded module: if it had a proper ungraded quotient, take a simple
quotient and grade it; a nonzero homomorphism from $M_i$ to that quotient
has a nonzero homogeneous component, contradicting graded simplicity.

For $i=1,p-1$, the graded-simple quotients are the two trivial modules
$\one$ and $\eps$.  Equations \eqref{eq:adjoint-invariants} and
\eqref{eq:dual-invariants} identify the graded-simple quotients for
$i=p-2,2$.  This establishes the list \eqref{eq:simple-list}.  In each
case its $\nplus$-invariants are exactly the single copy $L_i$ displayed in
\eqref{eq:highest-type}: this follows from Lemma~\ref{lem:singular} in the
generic cases and directly from \eqref{eq:adjoint-invariants} and
\eqref{eq:dual-invariants} in the exceptional cases.  Thus the modules in
\eqref{eq:simple-list} are pairwise nonisomorphic.

Now let $V$ be an ungraded irreducible anchored $H_p$-module.  By
\cite[Lemma~6.16]{Companion}, grade $V$ and shift the grading so that its
highest nonzero degree is zero.  Its degree-zero part is killed by
$\nplus$.  Choose a simple $L_3$-subobject $L_i$ in that part.  The
$H_p$-submodule generated by it is nonzero and therefore equals $V$, so
Frobenius reciprocity gives a homogeneous surjection
\[
 M_i\twoheadrightarrow V.
\]
It factors through the unique graded-simple quotient of $M_i$, namely
$\cL_i$.  Since $V$ is simple, the resulting map $\cL_i\to V$ is an
isomorphism.  This proves completeness.  It also shows that the highest
part of $V$ cannot contain two distinct simple $L_3$-types.

Formula \eqref{eq:generic-character} is PBW plus the fusion rule, while
\eqref{eq:exceptional-simple-gradings} follows by starting at the
$\nplus$-fixed summand and repeatedly applying $L_2=\nminus$.
This proves Theorem~\ref{thm:classification}.

\subsection{The four exceptional Verma modules}

There are two homogeneous $H_p$-module maps of PBW-depth shift $+1$,
\begin{align}
 a:M_2=A\otimes U&\longrightarrow M_1=A,
 &a(P\otimes u)&=Pu,\label[equation]{eq:a-map}\\
 b:M_1=A&\longrightarrow M_2=A\otimes U,
 &b(P)&=xP\otimes y-yP\otimes x.\label[equation]{eq:b-map}
\end{align}
The map $a$ is induced by the singular $L_2[1]\subset M_1$, and $b$ by
the singular $L_1[1]\subset M_2$.  Thus they are module maps.  Their
composition $ab$ is zero.

\begin{proposition}[Koszul complex]\label[proposition]{prop:koszul}
As a complex of ungraded $H_p$-modules, with the PBW depths indicated by the
formulas above,
\begin{equation}\label[equation]{eq:koszul-complex}
 0\longrightarrow\eps
 \longrightarrow M_1\xrightarrow{\ b\ }M_2
 \xrightarrow{\ a\ }M_1
 \longrightarrow\one\longrightarrow0
\end{equation}
is exact.  The copy of $\eps$ at the left is the top component
$A[p-2]=L_{p-1}$, and the last map is projection to $A[0]=\one$.
\end{proposition}

\begin{proof}
The assertion is checked depth by depth.  For $0\leq d\leq p-3$,
multiplication
\[
 L_{d+1}\otimes L_2\longrightarrow L_{d+2}
\]
is the projection onto the upper fusion summand, while $b$ is the inclusion
of the lower fusion summand
\[
 L_{d+1}\longrightarrow L_{d+2}\otimes L_2.
\]
At the two endpoints, multiplication is an isomorphism in depth $0$ and is
zero in depth $p-2$; similarly, $b$ has kernel precisely the top
$L_{p-1}$.  Hence $\ker a=\operatorname{im}b$, and the endpoint kernels and
cokernels are exactly those displayed in \eqref{eq:koszul-complex}.
\end{proof}

Put
\begin{equation}\label[equation]{eq:theta}
 \theta:=ba:M_2\longrightarrow M_2.
\end{equation}
It has depth shift $+2$ and satisfies $\theta^2=0$.

\begin{theorem}[Loewy structures]\label[theorem]{thm:loewy}
The exceptional Verma modules have the following Loewy layers, displayed
from head to socle:
\begin{equation}\label[equation]{eq:loewy-M1-M2}
 \begin{array}{c@{\qquad\qquad}c}
 M_1 & M_2\\[2mm]
 \begin{matrix}
  \cL_1\\
  \cL_2\langle-1\rangle\\
  \cL_{p-1}\langle -(p-2)\rangle
 \end{matrix}
 &
 \begin{matrix}
  \cL_2\\
  \cL_1\langle-1\rangle\oplus
       \cL_{p-1}\langle -(p-3)\rangle\\
  \cL_2\langle-2\rangle
 \end{matrix}.
 \end{array}
\end{equation}
More precisely,
\begin{align}
 \rad M_1&=\operatorname{im}a=A_{>0},
 &\soc M_1&=\ker b=\eps[p-2],\label[equation]{eq:rad-soc-M1}\\
 \rad M_2&=\ker\theta,
 &\soc M_2&=\operatorname{im}\theta
              \cong\cL_2\langle-2\rangle.\label[equation]{eq:rad-soc-M2}
\end{align}
The middle quotient for $M_2$ is
\begin{equation}\label[equation]{eq:middle-M2}
 \rad M_2/\soc M_2
 \cong\cL_1\langle-1\rangle
       \oplus\cL_{p-1}\langle -(p-3)\rangle.
\end{equation}
Tensoring by $\eps$ gives
\begin{equation}\label[equation]{eq:loewy-upper}
 \begin{array}{c@{\qquad\qquad}c}
 M_{p-1} & M_{p-2}\\[2mm]
 \begin{matrix}
  \cL_{p-1}\\
  \cL_{p-2}\langle-1\rangle\\
  \cL_1\langle -(p-2)\rangle
 \end{matrix}
 &
 \begin{matrix}
  \cL_{p-2}\\
  \cL_{p-1}\langle-1\rangle\oplus
       \cL_1\langle -(p-3)\rangle\\
  \cL_{p-2}\langle-2\rangle.
 \end{matrix}
 \end{array}
\end{equation}
In particular,
\begin{align}
 [M_1]&=[\cL_1]+[\cL_2]+[\cL_{p-1}],\label[equation]{eq:K0-M1}\\
 [M_2]&=2[\cL_2]+[\cL_1]+[\cL_{p-1}],\label[equation]{eq:K0-M2}
\end{align}
and the formulas for $M_{p-1},M_{p-2}$ are obtained by tensoring with
$\eps$.
\end{theorem}

\begin{proof}
The image of $a$ is $A_{>0}$.  Its quotient by the top $\eps$ has graded
object
\[
 L_2[1]\oplus L_3[2]\oplus\cdots\oplus L_{p-2}[p-3].
\]
By \cref{lem:singular}, its only singular subobject is the generating
$L_2[1]$.  Passing to this quotient creates no new singular vector:
the removed $\eps$ has maximal PBW depth, whereas every positive
Hamiltonian lowers depth.  Hence every
nonzero graded submodule contains that generator, and the quotient is
simple.  Its highest type is $L_2$, so it is
$\cL_2\langle-1\rangle$.  This proves the first diagram.

For $M_2$, exactness of \eqref{eq:koszul-complex} gives
\[
 \operatorname{im}\theta
 =b(\operatorname{im}a)
 \cong\bigl((\operatorname{im}a)/\eps\bigr)\langle-1\rangle
 \cong\cL_2\langle-2\rangle.
\]
Also
\[
 \ker\theta=a^{-1}(\ker b)=a^{-1}(\eps).
\]
The quotient of $\ker\theta$ by $\operatorname{im}\theta$ has underlying
object $\one\oplus\eps$.  Every $H_p$-action on this object is zero, since
all four matrix coefficients vanish:
\[
 \Hom(H_p,\one)=\Hom(H_p,\eps)=0,
\]
and tensoring source or target by $\eps$ merely interchanges these two
spaces.
The depths are $1$ and $p-3$, respectively.  This proves
\eqref{eq:loewy-M1-M2}--\eqref{eq:middle-M2}.

The radical and socle of a finite graded module are graded.
Indeed, its grading torus intertwines the action with the grading
automorphisms of $U(H_p)$, and hence preserves these characteristic
submodules.  A torus-stable subobject is the sum of its homogeneous
components.  We may therefore identify the ungraded radical and socle
from the graded calculation.

Now $M_1/A_{>0}=\cL_1$, and uniqueness of the graded-simple
quotient makes $A_{>0}$ the radical.  Among the positive-depth singular
subobjects of $M_1$, the copy $L_2[1]$ generates all of $A_{>0}$, whereas
the top $\eps[p-2]$ is killed by $\nminus$; hence the latter is precisely
the socle.  
Likewise,
since $\theta$ has degree $-2$,
\[
 (M_2/\ker\theta)\langle-2\rangle
   \cong\operatorname{im}\theta
   \cong\cL_2\langle-2\rangle.
\]
Thus $M_2/\ker\theta\cong\cL_2$, and
$\ker\theta$ is the radical.  The singular copy $L_1[1]$ generates
$\operatorname{im}b$, which is not simple, while the copy $L_2[2]$
generates the simple module $\operatorname{im}\theta$; consequently this
is the entire socle.  The upper formulas follow from
\eqref{eq:epsilon-symmetry}.
\end{proof}

\subsection{The graded Cartan matrix}\label{sec:Cartan-computation}

Let $\cA_p=\Rep^{\mathrm{anch}}_{\Verp}(H_p)$.
Its simple objects are $\cL_i$, graded so that the highest summand $L_i$
is in degree zero.  Their projective covers can be chosen with graded
head $\cL_i$ in this normalization: the grading descends to a
finite-dimensional algebra presenting $\cA_p$, and its projective
covers are obtained by lifting homogeneous primitive idempotents.
Thus the cover $P_i\twoheadrightarrow\cL_i$ is homogeneous of degree
zero; the head $\cL_i$ need not be concentrated in one degree.
Set
\[
 C_{p,ij}(t)=\sum_s[P_i:\cL_j\langle s\rangle]t^s.
\]
Rows are indexed by projective covers and columns by simple factors.
Write $D_p(t)$ for the matrix of underlying simple characters in the
basis $L_1,\ldots,L_{p-1}$ of the Grothendieck ring, and $P_p(t)$ for
the corresponding projective-character matrix.  Set
\[
 W_p=H_p/L_3=L_2\langle-1\rangle\oplus
       \bigoplus_{j=4}^{p-2}L_j\langle j-3\rangle,
 \qquad B_p(t)=[S(W_p)](t).
\]
Each $L_j$ in this expression is initially placed in degree zero, and
$\langle d\rangle$ denotes the grading shift fixed above.
For a fusion-ring element $B$, write $N_B$ for its multiplication matrix.

The forgetful functor $\cA_p\to\Verp$ is exact.  Its left adjoint is
\[
 F(Y)=U(H_p)\otimes_{U(L_3)}Y,
\]
where $L_3$ acts canonically on $Y$.
To check anchoring, let $x\in L_3$ and use schematic notation:
\begin{align*}
 x\cdot(u\otimes_{U(L_3)}y)
 &=xu\otimes_{U(L_3)}y\\
 &=[x,u]\otimes_{U(L_3)}y
   +u\otimes_{U(L_3)}(x\cdot y).
\end{align*}
The second equality uses the balancing relation.  Its right-hand side
is the canonical diagonal action: the adjoint action on $U(H_p)$ and
the canonical action on $Y$.  Thus the two actions agree on the
induced module, which is anchored.  Relative PBW gives
$\underline{F(Y)}\cong S(W_p)\otimes Y$.
Since the forgetful functor is exact and every object of $\Verp$ is
projective, the adjunction
$\Hom(F(Y),-)\cong\Hom(Y,\operatorname{Forget}(-))$
shows that $F(Y)$ is projective.
Adjunction determines its projective multiplicities and gives
\[
 N_{B_p(t)}=P_p(t)D_p(t^{-1})^{\mathsf T},\qquad
 P_p(t)=D_p(t)C_p(t)^{\mathsf T}.
\]

The constant term of $D_p(t)$ as a matrix in $t^{-1}$ is the identity.
Hence it is invertible over $\mathbb Q(t)$, and
\begin{equation}\label[equation]{eq:general-graded-Cartan-formula}
 C_p(t)^{\mathsf T}
 =D_p(t)^{-1}N_{B_p(t)}
       \bigl(D_p(t^{-1})^{\mathsf T}\bigr)^{-1}.
\end{equation}
All character and multiplicity calculations take place in the integral
Grothendieck ring or its characteristic-zero scalar extension, not in $k$.
The right side equals the actual graded Cartan matrix, so its entries are
Laurent polynomials.

\begin{lemma}\label[lemma]{lem:Hamiltonian-character-determinant}
Put $n=(p-1)/2$.  With the preceding grading normalization,
\begin{equation}\label[equation]{eq:det-Dp-factorization}
 \det D_p(t)=(1-t^{-2})(1-t^{-2p})^{n-2}.
\end{equation}
\end{lemma}
\begin{proof}
Write $z=t^{-1}$, $u=[L_2]$, $\varepsilon=[L_{p-1}]$, and
\[
 F(z)=\sum_{d=0}^{p-2}z^d[L_{d+1}].
\]
The fusion recurrence, with $[L_p]=0$, gives
\[
 (1-uz+z^2)F(z)=1+\varepsilon z^p.
\]
Let $N_F$ denote multiplication by $F(z)$ in the fusion ring.  The eigenvalues of $u$ are $2\cos(\pi a/p)$, $1\leq a\leq p-1$, and those of $\varepsilon$ are $(-1)^{a+1}$.  Consequently, for $n=(p-1)/2$,
\[
 \det N_F
 =\frac{(1-z^{2p})^n}{(1-z^{2p})/(1-z^2)}
 =(1-z^2)(1-z^{2p})^{n-1}.
\]
On the other hand, the Verma-character matrix is $N_F=D_p(t)\,T(z)$, where $T(z)$ is the graded composition-multiplicity matrix of the Verma modules.  Outside the four exceptional indices it is the identity.  Its exceptional block, in the order $1,2,p-2,p-1$, is
\[
 \begin{pmatrix}
 1&z&z^{p-3}&z^{p-2}\\
 z&1+z^2&0&0\\
 0&0&1+z^2&z\\
 z^{p-2}&z^{p-3}&z&1
 \end{pmatrix},
\]
whose determinant is $1-z^{2p}$.  Hence the exact formula, with the grading normalization used here, is
\[
 \boxed{\det D_p(t)=(1-t^{-2})(1-t^{-2p})^{n-2}.}
\]
The calculation takes place in $\mathbb Q(t)$, so the order of
$1-t^{-2p}$ at $t=1$ is one, not $p$.
\end{proof}

\begin{proposition}\label[proposition]{prop:anchored-Cartan-singular}
For every prime $p\ge7$, the ordinary Cartan matrix of $\cA_p$ is singular.
\end{proposition}
\begin{proof}
Put $n=(p-1)/2$.  By \cref{lem:Hamiltonian-character-determinant},
\begin{equation}\label[equation]{eq:det-Dp-order}
 \operatorname{ord}_{t=1}\det D_p(t)
 =\operatorname{ord}_{t=1}\det D_p(t^{-1})=n-1.
\end{equation}
The fusion characters
\[
 \chi_a(L_j)=\frac{\sin(\pi aj/p)}{\sin(\pi a/p)},\qquad
 1\le a\le p-1,
\]
diagonalize fusion multiplication over $\mathbb C$.  Thus
\[
 \det N_{B_p(t)}=\prod_{a=1}^{p-1}\chi_a(B_p(t)).
\]
For even $j$, symmetric-power duality gives
\[
 S^rL_j\cong\eps\otimes S^{p-j-r}L_j,
 \qquad 0\le r\le p-j;
\]
see \cite[Proposition~5.1]{EtingofPBW}.
Consequently the ungraded total symmetric algebra $S(L_j)$ is invariant
under tensoring by $\eps$.  If $a$ is even, then $\chi_a(\eps)=-1$,
so $\chi_a(S(L_j))=0$.

There are $n$ even values of $a$ and $n-1$ even-indexed summands
$L_2,L_4,\ldots,L_{p-3}$ in $W_p$.
Each corresponding graded factor contributes a zero at $t=1$.
Therefore
\[
 \operatorname{ord}_{t=1}\det N_{B_p(t)}\ge n(n-1).
\]
Taking determinants in \eqref{eq:general-graded-Cartan-formula} yields
\[
 \operatorname{ord}_{t=1}\det C_p(t)
 \ge(n-1)(n-2)>0.
\]
Specialization at $t=1$ is the ordinary Cartan matrix, proving the claim.
\end{proof}

\subsection{The Cartan matrix in characteristic seven}

For $p=7$ the simple modules, with their gradings forgotten, are
\[
 \cL_1=\one,\quad \cL_2=H_7^*,\quad
 \cL_3=A\otimes L_3,\quad \cL_4=A\otimes L_4,\quad
 \cL_5=H_7,\quad \cL_6=L_6.
\]
Their underlying graded characters are given by
\eqref{eq:generic-character} and \eqref{eq:exceptional-simple-gradings}.
The relative PBW character is
\begin{equation}\label[equation]{eq:B-t}
 \begin{aligned}
 B_7(t)&=\left(\sum_{r=0}^{5}t^{-r}L_{r+1}\right)
 (L_1+tL_4+t^2L_3+t^3L_6)\\
 &\hspace{32mm}\cdot(L_1+t^2L_5+t^4L_1).
 \end{aligned}
\end{equation}
Using \eqref{eq:Verp-fusion} to form the multiplication matrix and
substituting in \eqref{eq:general-graded-Cartan-formula} gives
\begin{equation}\label[equation]{eq:Cartan}
 C_7=
 \begin{pmatrix}
 6&5&1&1&5&6\\
 5&6&0&1&4&5\\
 1&0&2&0&1&1\\
 1&1&0&2&0&1\\
 5&4&1&0&6&5\\
 6&5&1&1&5&6
 \end{pmatrix}.
\end{equation}
The graded determinant is
\[
 \det C_7(t)=-\frac{(t^{14}-1)^3}{t^{14}(t^2-1)}.
\]
The quotient is a Laurent polynomial and vanishes to order two at $t=1$.
The ordinary matrix has rank five, with kernel spanned by
$(1,0,0,0,0,-1)^{\mathsf T}$.
Its nonzero-entry graph is connected, so $\cA_7$ has one block.
The sum of its entries is $100$, the dimension of the ordinary basic
algebra.  Its indecomposable projectives have composition lengths
$24,21,5,5,21,24$ in the displayed order.

The full Laurent-polynomial matrix $C_7(t)$ is recorded in
\texttt{cartan/graded\_cartan\_t.json} in \cite{RestrictionChecks}.
The script \texttt{cartan/check\_hamiltonian\_cartan.py} constructs
$D_7(t)$ and $N_{B_7(t)}$, computes $C_7(t)$ over $\mathbb Q(t)$,
and checks the Laurent-polynomial identity
\[
 N_{B_7(t)}=D_7(t)C_7(t)^{\mathsf T}D_7(t^{-1})^{\mathsf T}.
\]
It verifies that all entries of $C_7(t)$ have nonnegative integral
coefficients before specializing at $t=1$.

\section*{Acknowledgments}

This work was supported by the American Institute of Mathematics through its
SQuaREs program.  I. A. was partially supported by CONICET and Secyt (UNC). The work of P. E. was partially supported by the NSF grant DMS-2502467.
A.C. was partially supported by Simons Collaboration Grant No. 999367. J.P. was partially supported by US NSF Grant DMS2146392 and by Simons Foundation Award
SFI-MPS-GCS-00008528-08 as part of the Simons Collaboration on Global Categorical Symmetries. 

The first version of this paper was written in early Sepotember 2026. 
OpenAI's ChatGPT 5.6 Pro and later ChatGPT 6 Pro assisted with the theoretical development,
examples, computations, and exposition of the earlier manuscript. The
authors critically evaluated its suggestions and independently verified
the arguments, computations, and references in that version. ChatGPT 6 Pro
also assisted with the characteristic-zero lifting argument and the
exposition of the present revision.


\begin{thebibliography}{99999999}

\bibitem[ACEOPS]{Companion}
I.~Angiono, A.~Czenky, P.~Etingof, V.~Ostrik, J.~Plavnik, and G.~Sanmarco,
\emph{Lie algebras in symmetric tensor categories},
arXiv:2610.27492, 2026. Section and theorem numbers refer to the
47-page companion manuscript.

\bibitem[AM]{AtiyahMacdonald}
M.~F. Atiyah and I.~G. Macdonald, \emph{Introduction to Commutative
	Algebra}, Addison-Wesley Publishing Co., Reading, MA, 1969.

\bibitem[Bl]{BlockTrace}
R.~Block, \emph{Trace forms on Lie algebras}, Canad. J. Math.
\textbf{14} (1962), 553--564.

\bibitem[CEO]{CEO}
K.~Coulembier, P.~Etingof, and V.~Ostrik,
\emph{Asymptotic properties of tensor powers in symmetric tensor categories},
Pure Appl. Math. Q. \textbf{20} (2024), no.~3, 1141--1179.

\bibitem[CEO1]{CEOFrobenius}
K.~Coulembier, P.~Etingof, and V.~Ostrik,
\emph{On Frobenius exact symmetric tensor categories}, with Appendix A by
A.~Kleshchev, Ann. of Math. (2) \textbf{197} (2023), no.~3, 1235--1279.

\bibitem[CEN]{CEN}
K.~Coulembier, P.~Etingof, and J.~Newton,
\emph{Finite symmetric algebras in tensor categories and Verlinde categories
of algebraic groups},
Adv. Math. \textbf{483} (2025), Paper No.~110677; corrected version arXiv:2502.10598v3, 2026.

\bibitem[Calc]{RestrictionChecks}
ChatGPT,
\emph{Exact checks for Lie algebras in the Verlinde category},
computational supplement to this paper, version~2, October 2026,
\texttt{lavcfin3\_verification\_v2.zip}.
The archive contains the source programs, complete outputs, and a manifest.

\bibitem[EGNO]{EGNO}
P.~Etingof, S.~Gelaki, D.~Nikshych, and V.~Ostrik,
\emph{Tensor Categories},
Mathematical Surveys and Monographs, vol.~205,
American Mathematical Society, Providence, RI, 2015.

\bibitem[E]{EtingofPBW}
P.~Etingof,
\emph{Koszul duality and the PBW theorem in symmetric tensor categories in
positive characteristic},
Adv. Math. \textbf{327} (2018), 128--160.

\bibitem[EH]{EtingofHu}
P.~Etingof and S.~Hu,
\emph{Chevalley--Eilenberg cohomology of linearly reductive Lie algebras in
the Verlinde category},
arXiv:2608.01576v1, 2026.

\bibitem[EKO]{EKOweak}
P.~Etingof, A.~Kannan, and V.~Ostrik,
\emph{Lie theory in the Verlinde category and weak Jordan algebras},
manuscript, 2026.

\bibitem[EO]{EtingofOstrik}
P.~Etingof and V.~Ostrik,
\emph{On semisimplification of tensor categories},
in \emph{Representation Theory and Algebraic Geometry},
Trends in Mathematics, Birkh\"auser/Springer, Cham, 2022, 3--35.

\bibitem[EO1]{EtingofOstrikFTC}
P.~Etingof and V.~Ostrik,
\emph{Finite tensor categories},
Mosc. Math. J. \textbf{4} (2004), no.~3, 627--654.

\bibitem[Ga]{Garibaldi}
S.~Garibaldi, \emph{Vanishing of trace forms in low characteristics},
with an appendix by A.~Premet, Algebra Number Theory \textbf{3} (2009),
no.~5, 543--566.

\bibitem[Hoch]{Hochschild}
G.~Hochschild,
\emph{Cohomology of restricted Lie algebras},
Amer. J. Math. \textbf{76} (1954), 555--580.

\bibitem[J]{Jantzen}
J.~C. Jantzen, \emph{Representations of Algebraic Groups}, second edition,
Mathematical Surveys and Monographs, vol.~107, American Mathematical
Society, Providence, RI, 2003.

\bibitem[Ka]{KacSuper}
V.~G. Kac, \emph{Lie superalgebras}, Adv. Math. \textbf{26}
(1977), 8--96.

\bibitem[Ko]{KostantPrincipal}
B.~Kostant, \emph{The principal three-dimensional subgroup and the
Betti numbers of a complex simple Lie group}, Amer. J. Math.
\textbf{81} (1959), 973--1032.

\bibitem[K]{Kannan}
A.~S. Kannan,
\emph{The Steinberg tensor product theorem for general linear group schemes
in the Verlinde category},
J. Algebra \textbf{663} (2025), 815--837.

\bibitem[M]{Masuoka}
A.~Masuoka,
\emph{Semisimplicity criteria for irreducible Hopf algebras in positive
characteristic},
Proc. Amer. Math. Soc. \textbf{137} (2009), no.~6, 1925--1932.

\bibitem[M2]{MasuokaHC}
A.~Masuoka,
\emph{Harish--Chandra pairs and affine algebraic group schemes in the
Verlinde category, revisited}, arXiv:2503.20317v1, 2025.

\bibitem[McN]{McNinch}
G.~J. McNinch,
\emph{Optimal $SL(2)$-homomorphisms},
Comment. Math. Helv. \textbf{80} (2005), no.~2, 391--426.

\bibitem[Na]{Nagata}
M.~Nagata,
\emph{Complete reducibility of rational representations of a matric group},
J. Math. Kyoto Univ. \textbf{1} (1961/62), 87--99.

\bibitem[N]{Newton}
J.~Newton,
\emph{Small Lie algebras in the Verlinde category},
arXiv:2608.10585v1, 2026.

\bibitem[V]{Venkatesh}
S.~Venkatesh, Representations of general linear groups in the Verlinde
category, Transform. Groups \textbf{29} (2024), 873--891.

\bibitem[V2]{VenkateshHC}
S.~Venkatesh,
\emph{Harish--Chandra pairs in the Verlinde category in positive
characteristic},
Int. Math. Res. Not. IMRN 2023, no.~18, 15475--15536.

\end{thebibliography}
\end{document}